\documentclass[12pt]{article}
\usepackage[letterpaper,margin=1in,headheight=15pt,headsep=19pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,booktabs,array,tabularx,microtype,fancyhdr,xcolor,tikz}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{HTML}{122F41}
\definecolor{sea}{HTML}{006B63}
\definecolor{rust}{HTML}{A1421B}
\definecolor{slate}{HTML}{465D6C}
\definecolor{line}{HTML}{BBCFD0}
\definecolor{wash}{HTML}{E2F1EC}
\usepackage[unicode,colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksopen=true,
 bookmarksopenlevel=1,bookmarksnumbered=true,
 pdfauthor={Zhongpai Gao},
 pdftitle={Tensor Geometry of Resource Allocation: Interactions, Uncertainty, and Optimal Decisions},
 pdfsubject={Decisions from partial measurements},
 pdfkeywords={minimax regret, projections, joint realizability, interactions}]{hyperref}
\usepackage{bookmark}
\bookmarksetup{open,openlevel=1,numbered}
\renewcommand{\headrulewidth}{.35pt}
\fancypagestyle{opening}{\fancyhead{}\fancyfoot[L]{}\renewcommand{\headrulewidth}{0pt}}
\newcommand{\partpage}[2]{\ifnum\value{section}>0\clearpage\fi\section[#1]{\color{ink}#2}}
\newcommand{\room}[1]{\par\begingroup
 \vskip0pt plus #1\penalty-100\vskip0pt plus -#1%
 \vskip#1\penalty9999\vskip-#1\vskip0pt\endgroup}
\newcommand{\topic}[2]{\room{9\baselineskip}\subsection[#1]{\color{ink}#2}}
\newcommand{\stephead}[1]{\room{5\baselineskip}\par\smallskip
 {\bfseries\color{ink}#1\par}\nobreak}
\newcommand{\aside}[1]{\par\smallskip\noindent{\color{slate}#1\par}}
\newcommand{\lead}[1]{\par\smallskip{\color{sea}\bfseries #1}\enspace}
\newcommand{\captionline}[2]{\par\nobreak{\small\color{slate}\textbf{\color{ink}#1.} #2\par}}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\A}{\mathcal A}

\newcommand{\ind}{\mathbf 1}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\newcommand{\proofdone}{\unskip\nobreak\hfill$\square$\par}
\newcounter{claim}
\newcommand{\result}[3]{\room{8\baselineskip}\par\smallskip
 \refstepcounter{claim}\label{#1}%
 \ifnum\value{subsection}>0
  \bookmark[level=3,dest=claim.\arabic{claim}]{#2 \theclaim. #3}%
 \else
  \bookmark[level=2,dest=claim.\arabic{claim}]{#2 \theclaim. #3}%
 \fi
 {\bfseries\color{sea}#2 \theclaim.\enspace\color{ink}#3\par}\nobreak}

\begin{document}
\fancypagestyle{seriesfirst}{\fancyhf{}
\fancyhead[L]{\footnotesize\sffamily\bfseries\color{sea}T6\quad / \quad RESOURCE ALLOCATION}
\fancyhead[R]{\footnotesize\sffamily\bfseries\color{sea}6 OF 8}
\fancyfoot[R]{\small\sffamily\bfseries\color{ink}\thepage}
\renewcommand{\headrulewidth}{.35pt}}
\thispagestyle{seriesfirst}
{\LARGE\bfseries\color{ink}Tensor Geometry of Resource Allocation:\par}
{\Large\bfseries\color{ink}Interactions, Uncertainty, and Optimal Decisions\par}
\medskip
\noindent{\large\color{ink}Zhongpai Gao\hfill\small\sffamily\href{https://gaozhongpai.github.io/TensorGeometry/}{gaozhongpai.github.io/TensorGeometry/}\par}
\bigskip
\lead{Abstract.}
Which upgrade should we buy when small experiments cannot identify the best one?
For known linear restrictions, suppose we know the squared target norm $M$,
the least squares loss on each subset of at most $h$ restrictions and the target
quadratic forms of all projection products through length $h$. Assume that
each option's sum of projections has positive spectrum in $[1-c,1+c]$,
with $0<c<1$.
The sharp loss uncertainty over designs is
$D_h=2M/(1+T_h(1/c))$, where $T_h$ is the Chebyshev polynomial.
For $k\ge2$ choices with this common bound, the sharp regret is $D_h$
for a fixed choice and $(1-1/k)D_h$ for a randomized choice.
The key step is simultaneous attainment. One record for a single system
of equations permits every corner of the loss box with one output
column and the entire box with two. We also solve the decision with
unequal uncertainties and bound the dimension needed to approach all corners.

\stephead{Which features should we keep?}
Two ways to compress a linear model each rule out certain feature directions. Suppose tests on one or two restrictions at a time give identical results for two possible targets. The full losses are $(3/4,1)$ for one target and $(1,3/4)$ for the other. Either fixed choice can cost $1/4$ more than the better model. A fair coin cuts the worst expected regret to $1/8$.
\par Can the same tests really hide both rankings? Theorem~\ref{th:box} constructs them with $M=1$, $h=2$ and $c=1/2$. If the two losses always move together and agree, the same individual intervals give zero regret.
\stephead{Main argument \enspace / \enspace Sections 1--7}
The example on the next page shows what a measurement can miss.
Theorem~\ref{th:cheb} bounds that uncertainty. Theorem~\ref{th:purchase}
turns it into a decision between two upgrades.
For many options the central question is whether their separate worst
cases can coexist. Start with Theorem~\ref{th:box} on page~\pageref{th:box}
and Theorem~\ref{th:many} on page~\pageref{th:many}.

\stephead{Extensions to actual budgets}
For constraints shared across experiments, start on page~\pageref{sec:joint}.
The worked purchases on pages~\pageref{sec:twelve} and~\pageref{sec:foursteps}
compare investments in sensing and training. For one noisy score per option,
see Theorem~\ref{th:noisychoice}. For the distinction between an average
budget and a hard cap see page~\pageref{sec:resourceprices}.
Page~\pageref{sec:stopping} compares buying features with buying more steps.

\clearpage
\partpage{The question}{What can small experiments tell us?}\label{sec:unified}
Suppose we can afford either to save another video frame or to
train longer. The value of the extra frame depends on how well
the trained model can use it. To decide where to spend the budget
we need the effect of changing one limit \emph{while the others
remain in place}.

\lead{A difference that pairwise experiments miss.}
Consider two targets of squared norm one. A model is fitted
again for each column of the table. Restrictions 1 and 2 apply
within tasks. The restriction $\star$ makes two tasks agree on
one number. Each entry is the least squared error with exactly
the indicated restrictions.
\begin{center}\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
Active constraints & $\star$ & 1 & 2 & $\star,1$ & $1,2$ & $\star,2$ & all\\
\midrule
Target $+$ & $3/8$ & 0 & $3/8$ & $3/7$ & $3/7$ & $3/4$ & $1$\\
Target $-$ & $3/8$ & 0 & $3/8$ & $3/7$ & $3/7$ & $3/4$ & $3/4$\\
\bottomrule
\end{tabular}
\end{center}
Every single restriction and every pair give identical losses
for the two targets. With all three, the losses differ by $1/4$.
The private baseline is $3/7$ for each, so the cost of sharing is
$4/7$ for one target and $9/28$ for the other. The missing
information matters even if all the observed numbers are exact.

\stephead{Why the intervals alone do not decide}
Two upgrades may have the same loss interval. If their losses move
together and agree, either is safe. If they exchange first place,
the very same intervals can force positive regret. T7 measures how
far two compatible answers can lie apart. Here we ask which
combinations of answers one common record permits.

Theorems~\ref{th:box} and~\ref{th:many} give the construction and
the decision. Read the next sections for the measurements behind
them, or go directly to Section~\ref{sec:menu} for the choice.
\clearpage
\topic{Private and joint losses}{Which loss are we dividing?}\label{sec:risk}
An action $a$ has a finite vector $R(a)$ of nonnegative task risks.
A fixed real function $\rho$ is nondecreasing in every coordinate.
Given a nonempty feasible set $\A$, suppose the following values
are finite. Define $r_v=\inf_{a\in\A}R_v(a)$ and
\begin{equation}\label{eq:price}
 E=\inf_{a\in\A}\rho(R(a)),\qquad I=\rho(r),\qquad \Gamma=E-I.
\end{equation}
Each private risk may use a different action. The joint optimum
must use the same action for every task. Since $R(a)\ge r$
coordinatewise, $\Gamma\ge0$. For example, if the available
risk vectors are $(0,1)$ and $(1,0)$, the average risk has
$I=0$ and $E=1/2$. Adding $(0,0)$ removes the gap. Keeping just
$(0,1)$ also removes it, this time by raising the private baseline.
Thus tightening a restriction can increase or decrease $\Gamma$.

\topic{Decomposing the loss}{The loss of a fitted model}\label{sec:accounts}
Take a finite list $N$ of restrictions. For $S\subseteq N$ let
$\A_S$ be the choices allowed when only $S$ applies. Require
$\varnothing\ne\A_T\subseteq\A_S$ whenever $S\subseteq T$.
Thus an extra restriction can only remove choices. A learner
allowed more samples can always ignore them. Two architectures
that cannot imitate one another may fail this condition.
Write $E(S),I(S),\Gamma(S)$ for the quantities in~\eqref{eq:price}.

For a quantity $f$ and $i\notin S$, write
$\partial_i f(S)=f(S\cup\{i\})-f(S)$. Adding limits in different
orders may give different changes. Average over all orders of
$N$, taking $S$ to be the restrictions before $i$. The resulting
average $\phi_i(f)$ is the Shapley value \cite{setgame,owen}.
Each measurement allows a fresh optimization.

\clearpage
\result{th:account}{Proposition}{An order-independent decomposition}
For every $\hat a\in\A_N$,
\begin{equation}\label{eq:unified}
\boxed{\rho(R(\hat a))=
 I(\varnothing)+\sum_{i\in N}\phi_i(I)
 +\Gamma(N)+\big[\rho(R(\hat a))-E(N)\big].}
\end{equation}
All terms after the baseline are nonnegative. The baseline is
nonnegative too if $\rho(0)\ge0$. Also,
$\phi_i(E)=\phi_i(I)+\phi_i(\Gamma)$, with the last term signed.

\lead{Proof.}
Each private infimum increases weakly as restrictions are added.
Monotonicity of $\rho$ gives the same property for $I$ and $E$.
In each order the private increments telescope to $I(N)-I(\varnothing)$.
Average, add $\Gamma(N)$ and then the excess of the fitted rule.
Linearity gives the second identity. The example on the preceding
page gives both signs for changes in the cost of sharing.\proofdone

\lead{Reading the four terms.}
The first is the loss the tasks would still incur on their own
before we impose the listed limits. It equals the full-information
Bayes risk when those separate choices include the best possible
predictors given all the data. The sum that follows assigns the
increase in this private baseline to the restrictions. Next comes
the cost of requiring one common choice. The final term measures
how far the fitted rule falls short of the best common choice.

For instance, with limits on input $K$, width $W$, memory $B$
and training $T$, the joint optimum is $E(N)=E_\rho^*(K,W,B,T)$.
One can include numerical precision or a distribution constraint
as another restriction. If the action is a learning rule, average
\emph{both} losses in the final term over training on the same
population. Selecting a favorable run on one side would change
the comparison.

Averaging increments in the joint optimum gives a different
account, $E(N)=E(\varnothing)+\sum_i\phi_i(E)$. This already
includes the cost of sharing. Adding $\Gamma(N)$ again would
count it twice.

\lead{Interaction among constraints.}
For two constraints, the interaction is the change from imposing
both after subtracting the changes each causes alone. For a
nonempty set $T$ the corresponding inclusion-exclusion formula is
\[
 J_f(T)=\sum_{S\subseteq T}(-1)^{|T|-|S|}f(S),\qquad
 \phi_i(f)=\sum_{T\ni i} J_f(T)/|T|.
\]
Summing the first expression over $T\subseteq S$ with
$J_f(\varnothing)=f(\varnothing)$ cancels all but $f(S)$.
Each interaction contributes to the last member of $T$ to
arrive. Every member is equally likely to be last, proving
the second formula \cite{setgame}.

For the two targets on page~\pageref{sec:unified} the three-way
interactions are $1-6/7=1/7$ and $3/4-6/7=-3/28$. Even their
signs differ. We next identify the geometric information missing
from the smaller experiments.

\clearpage
\partpage{Linear restrictions}{Expressing a shared choice as an equation}\label{sec:indices}
For two numbers $z_1,z_2$, sharing means $z_1-z_2=0$. The
direction $(1,-1)/\sqrt2$ measures their disagreement. A fit
that obeys the equation must remove the component along this
direction. With several equations the directions need not be
perpendicular, so removing them together can cost more or less
than the sum of the separate losses.

Use weighted squared error. Stack the tasks in disjoint groups of
rows, multiplying by the square roots of their weights. Arrange
the target tensor as a matrix $Y$ with $p$ output columns and write
$M=\norm{Y}_F^2$. After subtracting a common irreducible loss $r_0$,
assume the cost of fitting $Z$ is $\norm{Y-Z}_F^2$. Coefficients
in an orthonormal set of input features have exactly this property.

A restriction $i$ imposes a group of equations $U_i^\top Z=0$.
Forbidding a feature sets its coefficient to zero. Sharing two
coefficients sets their difference to zero. Take an orthonormal
basis for the directions of these equations as columns of $U_i$.
We call this group a \emph{block}. For a set $S$ concatenate its
blocks into $U_S$ and write
\[
 P_S=\operatorname{proj}(\operatorname{ran} U_S),\qquad
 F(S)=\norm{P_SY}_F^2,\qquad P_\varnothing=0 .
\]
Here $P_S$ is the orthogonal projection onto the span of all
forbidden directions. The best fit is $(I-P_S)Y$, so $F(S)$ is
exactly the error the equations force us to incur. Let $G_{ij}=
U_i^\top U_j$ and $B_i=U_i^\top Y$. Stacking the $B_i$ into
$B_S$ and writing $G_S=U_S^\top U_S$ gives
\begin{equation}\label{eq:normal}
 F(S)=\tr(B_S^\top G_S^\dagger B_S).
\end{equation}
The dagger denotes the inverse on nonzero eigenvalues and zero
on the kernel. A singular value decomposition of $U_S$ gives
$P_S=U_SG_S^\dagger U_S^\top$, proving~\eqref{eq:normal}.
A related projection measures explained variance in regression
\cite{commonality,submodular}. Here the projection measures lost
accuracy.

\lead{When the difference is exactly the cost of sharing.}
Suppose all ordinary blocks act within tasks and $\star$ is a
block of equations tying them together. For every set of ordinary
restrictions considered, assume that \emph{each} task's feasible
fit can be extended to some joint fit satisfying the ties.
The extension may depend on the task. Write $S^+=S\cup\{\star\}$.
Then
\begin{equation}\label{eq:tie}
 I(S)=r_0+F(S),\quad E(S)=r_0+F(S^+),\quad
 \Gamma(S)=F(S^+)-F(S).
\end{equation}
Indeed, an extension preserves the chosen task's loss. Without
the ties the separate tasks can be optimized independently. Thus
$J_\Gamma(T)=J_F(T^+)$ for nonempty $T$. Extension matters.
If $z_1=z_2$ and $z_2=0$, the first task must also report zero.
Dropping the tie would change its private optimum.

\clearpage
\topic{Angles and interactions}{Interactions and angles between constraints}\label{sec:walks}
Draw a graph with one vertex for each block. Join $i$ and $j$
if $i\ne j$ and $G_{ij}\ne0$. Some directions from the two blocks
are then nonorthogonal. Two blocks with no edge between them
can still affect each other through a chain of intermediate blocks.

The singular values $c_{ij,k}$ of $G_{ij}$ are the cosines of
the principal angles between the two subspaces \cite{angles}.
Values near one indicate nearly parallel directions. Set
$c_{ii,k}=0$, $C_k=(c_{ij,k})$ and let $s_{i,k}$ be the singular
values of $B_i$. Order the values decreasingly and append zeros
as needed. Only the first $p$ positions contribute.

For a tensor product basis $U_i=\bigotimes_\ell U_{i\ell}$, the
matrix $G_{ij}$ is itself a tensor product. Its singular values
are products of the singular values for individual factors.
Orthogonality in just one factor removes the edge.

\result{th:walks}{Theorem}{A sharp simultaneous bound for all interactions}
Suppose $c=\norm{C_1}_{\rm op}<1$. Write $s_k=(s_{i,k})_i$ and
define a scalar function
\[
 W(S)=\sum_{k=1}^p s_{k,S}^\top (I-C_{k,S})^{-1}s_{k,S},
 \qquad W(\varnothing)=0 .
\]
For every nonempty $T$ and integer $h\ge0$,
\begin{equation}\label{eq:walkbound}
 |J_F(T)|\le J_W(T),\qquad
 \sum_{|T|>h}|J_F(T)|\le
 \sum_{k=1}^p s_k^\top C_k^h(I-C_k)^{-1}s_k
 \le \frac{c^h}{1-c}\sum_i\norm{B_i}_F^2 .
\end{equation}
Fix the singular values of each $B_i$ and the angle cosines.
One construction gives $J_F(T)=J_W(T)$ for every $T$ at once. We allow any ambient dimension
and enough target energy for $W(N')$, where $N'$ includes every
block, even $\star$ if present. This conclusion concerns arbitrary
blocks. Specific equations tying tasks together may restrict which
angles can occur.

\lead{Proof.}
Put $H=I-G$. Apply the triangle inequality within each output
block. The vector of block norms is bounded entrywise by $C_1$
times the vector of input block norms. Hence $\norm H_{\rm op}\le c$
and $(I-H_S)^{-1}=\sum_{\ell\ge0}H_S^\ell$.
Each product in this expansion follows a walk in the graph, a
sequence $i_0,\ldots,i_\ell$ of adjacent vertices in $S$ with
repetitions allowed. In~\eqref{eq:normal} its contribution is
\[
 \tr(B_{i_0}^\top H_{i_0i_1}\cdots H_{i_{\ell-1}i_\ell}B_{i_\ell}).
\]
Its sign depends on the intermediate directions. We claim its
absolute value is at most
$\sum_k s_{i_0,k}s_{i_\ell,k}\prod_{j=1}^{\ell}c_{i_{j-1}i_j,k}$.

\clearpage
\lead{Bounding one product of matrices.}
Pad the rectangular factors with zeros to give square matrices
$A_j$. By singular value decomposition, the absolute trace of
their product is bounded by the sum of its singular values. To
bound that sum, first bound the product of the largest $r$
singular values. It equals the greatest factor by which the
matrix stretches $r$-dimensional volume, the operator norm of
its $r$th exterior power. For a product of matrices this is at
most the product of the separate volume factors,
$\prod_{k\le r}\prod_j\sigma_k(A_j)$.
To pass from products to sums let $x_k$ and $y_k$ be the logarithms
of the two decreasing lists. Taking a maximum over prefix lengths
gives $\sum_k(x_k-t)_+\le\sum_k(y_k-t)_+$ for every real $t$.
Integrate against $e^t\,dt$ to obtain the asserted sum inequality.
Zeros contribute zero, with $\log 0=-\infty$.

\lead{Why only walks visiting every vertex of $T$ remain.}
The bounds on all walks in $S$ sum to $W(S)$ because
$\norm{C_k}_{\rm op}\le c$ by entrywise comparison. The expansion
is absolutely convergent \cite{walksum}. A walk visiting exactly
the vertices $D\subseteq T$ enters $J_F(T)$ with coefficient
\[
 \sum_{D\subseteq S\subseteq T}(-1)^{|T|-|S|}
 =\begin{cases}1&D=T,\\0&D\ne T.\end{cases}
\]
Visiting more than $h$ vertices takes at least $h$ steps. Summing
the nonnegative bounds for those lengths gives~\eqref{eq:walkbound}.
Disconnected sets have zero interaction even without $c<1$,
since projection energies add across orthogonal components.
\lead{One target attaining the bounds for every set.}
Choose $G_{ii}=I$ and $G_{ij}=-\diag(c_{ij,k})$ in the prescribed
rectangular sizes. After reordering coordinates, the Gram matrix
splits into positive definite blocks of $I-C_k$. Factor it as
$U^\top U$. Choose rectangular $B_i=\diag(s_{i,k})$ and
$Y=UG^{-1}B$. Then $U^\top Y=B$ and $\norm{Y}_F^2=W(N')$.
Every walk now contributes exactly its upper bound.
Additional energy can be placed orthogonally to $U$.\proofdone

\lead{Approximating the average contribution.}
The second inequality in~\eqref{eq:walkbound} controls the
interactions omitted after order $h$ without listing all subsets.
Each omitted interaction is divided among at least $h+1$ members.
Thus truncating $\phi_i(F)$ costs at most the displayed tail bound
divided by $h+1$. For $\Gamma$ only interactions containing the
shared block survive subtraction.

\lead{Two equations.}
For unit normals with inner product $-a$, $0<a<1$, and scalar
projections $s,t\ge0$, the interaction is
$(2ast+a^2(s^2+t^2))/(1-a^2)$. Reverse the sign of $t$.
The separate losses are unchanged, but the cross term changes
sign. For $s=t=1$ the interactions are $2a/(1-a)$ and
$-2a/(1+a)$. The construction above realizes both targets
when enough energy is available.

\clearpage
\partpage{Identification}{The range of losses consistent with the data}\label{sec:recover}
Suppose we know the equations and the total target energy
$M=\norm Y_F^2$, but cannot inspect $Y$. We observe only the
optimal losses for a few combinations of restrictions. For the
three-constraint example these are the first six columns of the
table. What can the last column contain?

The key is to use \emph{one} unknown matrix for all observations.
Subtract the common irreducible loss $r_0$. Since
$F(S)=\tr(P_SYY^\top)$, every measured loss is a linear function
of the same matrix $YY^\top$.

\result{th:interval}{Proposition}{Exact bounds from incomplete measurements}
Let $X=YY^\top$ in ambient row dimension $d_0$. Suppose the
observations give closed intervals $[l_j,u_j]$ for $\tr(A_jX)$,
with known symmetric matrices $A_j$. Assume consistency. For
any symmetric $D$, the tight endpoints for $\tr(DX)$ are its
minimum and maximum over
\begin{equation}\label{eq:psd}
 X\succeq0,\quad\tr X=M,\quad l_j\le\tr(A_jX)\le u_j,
 \qquad\operatorname{rank}X\le p .
\end{equation}
The rank constraint drops out for $p\ge d_0$. In this case let
$\mathcal L=\operatorname{span}(I,A_1,\ldots,A_k)$. For exact
readings the largest possible interval width over all consistent
data is
\[
 2M\min_{A\in\mathcal L}\norm{D-A}_{\rm op}.
\]
In particular, take $A_j=P_{S_j}$, and use $D=P_{S^+}-P_S$ for
sharing or the alternating sum of projectors for an interaction.

\lead{Proof.}
A matrix $X\succeq0$ has no negative eigenvalues. If its rank
is at most $p$, an eigenvalue decomposition gives $X=YY^\top$
with $p$ columns after padding by zeros. The feasible set is compact,
so both endpoints are attained.

Now let $p\ge d_0$. For two targets giving the same observations,
$Z=X_1-X_2$ satisfies $\tr(AZ)=0$ for all $A\in\mathcal L$.
Its nuclear norm (the sum of its singular values) is at most $2M$.
Conversely any such symmetric $Z$ is traceless, so its positive
and negative parts have equal trace at most $M$. Add the same
positive semidefinite matrix to each part to bring both traces
to $M$. The two targets have identical readings.
It remains to maximize $\tr(DZ)$ over these differences.
For any $A\in\mathcal L$,
$\tr(DZ)=\tr((D-A)Z)\le2M\norm{D-A}_{\rm op}$.
For the reverse bound, separate $\mathcal L$ from the open
operator-norm ball about $D$ of radius equal to its distance to
$\mathcal L$, assuming the distance is positive. The separating
functional vanishes on $\mathcal L$. Normalize its nuclear norm
to one. Its value at $D$ is then the distance, by duality of the
two norms (the matrix of eigenvalue signs attains the dual norm).
Multiply by $2M$. Distance zero is immediate.\proofdone

Without a rank restriction,~\eqref{eq:psd} is a semidefinite
program, a linear optimization over positive semidefinite matrices.
Dropping a binding rank limit can widen the interval. Bounding
$E$ and $I$ separately can also lose information, since both
come from the same $X$.

\clearpage
\topic{One equation per restriction}{Which measurements determine all losses}\label{sec:localfits}
Suppose each restriction is a single equation on each output
column. Write its unit normal as $u_i$. For $n$ equations let
\[
 U=(u_1,\ldots,u_n),\qquad G=U^\top U,\qquad A=U^\top YY^\top U.
\]
The known matrix $G$ describes the angles between the equations.
The unknown entry $A_{ij}$ is the inner product of the two rows
$u_i^\top Y$ and $u_j^\top Y$. Join $i$ and $j$ by an edge when
$i\ne j$ and $G_{ij}\ne0$. Use a fixed choice of signs for the
normals. Reversing a normal changes the corresponding signs in
both $G$ and $A$.

\result{th:localfits}{Theorem}{Recovering inner products along shortest paths}
Suppose $G$ is positive definite and $h\ge1$ is an integer.
Knowing all losses $F(S)$ with
$|S|\le h$ is equivalent to knowing exactly
\[
 A_{ij}\quad\text{for graph distance }\operatorname{dist}(i,j)<h .
\]
It suffices to measure the loss for each single vertex and for
the vertices on one shortest path between each eligible pair.
In particular, if all distances within each connected component
are less than $h$, these measurements determine every loss.

\lead{Proof.}
A singleton gives $A_{ii}$. Query the vertices of a shortest path
from $i$ to $j$ of length $r<h$, ordered along the path. There are
no chords. Its Gram matrix $G_S$ is tridiagonal, and the corner of
its inverse is $(-1)^r$ times the product of the successive off-diagonal
entries divided by $\det G_S$, by cofactor expansion. This is nonzero.
In $F(S)=\tr(G_S^{-1}A_S)$ every other unordered pair has smaller
distance. Subtract the known terms and divide by twice the corner.
Induction recovers the stated entries. Conversely, $G_S^{-1}$ is
block diagonal across components, and any two vertices in one
component have distance below $h$ when $|S|\le h$.\proofdone

\lead{Computing the remaining uncertainty.}
For positive definite $G$, minimize or maximize $\tr(G_S^{-1}A_S)$ over positive
semidefinite completions of the recovered entries with
$\tr(G^{-1}A)\le M$. This is exact with $p\ge n$ and one spare
ambient direction. Indeed, factor $A=BB^\top$, start with
$Y=UG^{-1}B$ and put unused energy in that direction.
Small path products can amplify measurement noise. For inexact
fits use~\eqref{eq:psd} on the original observations instead.

\lead{One missing measurement.}
Put $h=n-1$, so we have every loss except the one for all
restrictions together. If the graph is disconnected, the full
loss is the sum of the measured component losses. In a connected
graph a missing pair would have to be at distance $n-1$. A
shortest path of that length already contains every vertex,
and any additional edge would shorten it. Thus only the two
endpoints of a path can hide the last interaction.

\clearpage
\topic{Number of outputs}{The effect of the number of output columns}\label{sec:ambiguity}
The previous theorem identifies the missing inner products. The
number of output columns determines which of them can vary
together. With one column, for example, the diagonal of $A$
fixes the absolute values of all the coordinates. Only signs can
change. With several columns the directions can rotate as well.

\result{th:ambiguity}{Theorem}{The largest difference at a given output rank}
Keep the scalar equations of Theorem~\ref{th:localfits}, put
$H=G^{-1}$ and allow $p\ge1$ columns and at least one direction
orthogonal to all the normals.
Let $Z$ range over nonzero symmetric matrices vanishing on pairs
of distance less than $h$, with at most $p$ positive and at most $p$
negative eigenvalues. Set
\[
 \lambda_p=\max_Z
 \frac{|\tr(HZ)|}{\norm{H^{1/2}ZH^{1/2}}_*}.
\]
Here $\norm\cdot_*$ is the nuclear norm and the maximum over an
empty class is defined as zero. For fixed $G,M$, consider targets
that agree on the optimal losses for every set of at most $h$
equations. The largest possible difference in their full losses is
$2M\lambda_p/(1+\lambda_p)$. For $p=1$,
\[
 \lambda_1=
 \max_{\operatorname{dist}(I,J)\ge h}
 \norm{H_{II}^{-1/2}H_{IJ}H_{JJ}^{-1/2}}_{\rm op}
\]
over nonempty vertex sets, with distance the minimum over pairs.
For $p\ge n$ the first maximum is a semidefinite program after
replacing the denominator by a unit nuclear-norm constraint.

\lead{Proof.}
For two compatible matrices set $Z=A-A'$ and $V=H^{1/2}ZH^{1/2}$.
Theorem~\ref{th:localfits} says exactly where $Z$ must vanish.
On the kernel of $A$ the quadratic form of $Z$ is nonpositive,
so $Z$ has at most $p$ positive eigenvalues. Exchanging $A,A'$
bounds the number of negative eigenvalues. The invertible change
of variables preserves both counts.

Restricting to the positive and negative eigenspaces of $V$ shows
that each of its two parts has trace at most $M$. Thus
$\norm V_*+|\tr V|\le2M$. Since $|\tr V|\le\lambda_p\norm V_*$,
we get $|\tr V|\le2M\lambda_p/(1+\lambda_p)$.

Conversely, require $\norm V_*=1$ in the maximization. The set
is now compact when nonempty. Scale a maximizer until the larger
trace of its two parts equals $M$. Multiplication on both sides
by $H^{-1/2}$ gives two admissible matrices. Factor each with $p$
columns and construct the targets as in Section~\ref{sec:localfits}.
Their loss difference attains the bound.
With no rank limit, write $V=V_+-V_-$ with both parts
positive semidefinite and $\tr(V_++V_-)\le1$, and maximize
$\tr V$ by sign symmetry.

\clearpage
\lead{One response.}
With a single output, write $A=bb^\top$ and $A'=b'b'^\top$.
Since the diagonals coincide, we can split the nonzero coordinates
into two sets. On $I$ the signs agree, and on $J$ they are
reversed. No pair across these sets can be at distance less than
$h$ since its inner product would change sign. Conversely, for
any such split, $b=x+y$ and $b'=x-y$ with $x,y$ supported
on $I,J$ give the same measured entries.
If both are nonzero, the eigenvalues of
$V=2H^{1/2}(xy^\top+yx^\top)H^{1/2}$ on its range are
\[
 2\big(x^\top H y\ \pm\sqrt{(x^\top Hx)(y^\top Hy)}\big).
\]
The ratio is the absolute cosine of the angle between
$H^{1/2}x$ and $H^{1/2}y$.
To maximize it, use the changes of variables $H_{II}^{1/2}x_I$
and $H_{JJ}^{1/2}y_J$ in the two quadratic forms. The result is
the stated operator norm. The preceding construction realizes
each extreme ratio with actual output columns.\proofdone

\lead{Three equations.}
Let $G$ have diagonal 1 and all other entries $-1/3$. Then
$H=3(I+\ind\ind^\top)/4$. With $h=1$ and $M=1$, the largest
one-column cosine is $1/\sqrt3$, obtained by grouping one vertex
against two. The interval width is $\sqrt3-1$.

Two output columns increase it to $3/4$. The individual losses
fix $\tr A$. Since the extreme eigenvalues of $H$ are $3/4$
and $3$, two positive costs can differ by a factor at most four.
Neither exceeds one. To attain both extremes, take three identical
row vectors of length $1/3$ for the first target and three planar
vectors of that length at angles $120^\circ$ for the second.
Their losses are $1$ and $1/4$. Add a component orthogonal to all
the normals to bring both target energies to one.

\lead{Recovering a loss without recovering the target.}
Inferring missing inner products is related to low-rank matrix
completion \cite{gram}. The role of connected sets of known
signs also appears in phase retrieval \cite{phase}. Here it is
enough to determine $\tr(HA)$. This number can be known even
if many matrices $A$ remain possible.

The formula for a single column may require searching many pairs
of sets. If only one measurement is missing, the path argument
eliminates that search. We then derive a bound for any number
of missing measurements using an interval of eigenvalues.

\clearpage
\topic{The endpoints of a path}{The last unknown loss on a path}\label{sec:pathconstant}
\result{th:pathconstant}{Corollary}{An exact bound from the two endpoints}
Let $n\ge2$, let the scalar graph be a path from 1 to $n$, and let
$G>0$. Write $H=G^{-1}$ and
\[
 \zeta=\frac{|H_{1n}|}{\sqrt{H_{11}H_{nn}}}.
\]
For this fixed design with a spare ambient direction, the largest
possible difference in $F(N')$ at energy $M$ between two targets
agreeing on all proper-subset costs is
\begin{equation}\label{eq:endpoints}
 \frac{2\zeta}{1+\zeta}\,M .
\end{equation}
The same difference is possible for $J_F(N')$. One output column
attains the bound, which holds for any number of columns. If one
vertex imposes a shared equation satisfying the extension condition
in~\eqref{eq:tie}, the entire uncertainty passes to $\Gamma$
because the private loss is known.

\lead{Proof.}
In Theorem~\ref{th:ambiguity} take $h=n-1$.
The only possible nonzero entries of $Z$ are the two corners.
The index bound is therefore inactive for every $p\ge1$ and the
one-response cosine is $\zeta$. For equality take the two columns
\[
 b_\pm=\sqrt{\frac{M}{2(1+\zeta)}}
 \left(\frac{e_1}{\sqrt{H_{11}}}
 \ \pm\ \operatorname{sign}(H_{1n})\frac{e_n}{\sqrt{H_{nn}}}\right).
\]
Lift them as $y_\pm=UHb_\pm$ and pad the shorter target
orthogonally to energy $M$. The costs are $M$ and
$M(1-\zeta)/(1+\zeta)$. The recovered entries of $b_\pm b_\pm^\top$
agree, proving indistinguishability. In the alternating sum only
the full term changes.\proofdone

\lead{Sharper bounds for given observations.}
If $p\ge n$, group the interior vertices together and let $A_0$ be
their observed Gram matrix. Let $a,b$ list their inner products
with the two endpoint rows. The only missing entry $x=A_{1n}$
ranges over
\[
 a^\top A_0^\dagger b\ \pm\
 \sqrt{(A_{11}-a^\top A_0^\dagger a)
       (A_{nn}-b^\top A_0^\dagger b)} .
\]
Here $\pm$ denotes both endpoints. Intersect this interval with
$\tr(HA)\le M$ and evaluate the affine cost at the surviving
ends. Indeed, projection onto the middle rows fixes the first
term. The two residuals can realize any cosine in $[-1,1]$ in
two spare response dimensions. Empty middle blocks contribute
zero. Consistency guarantees that $a,b$ are in the range of $A_0$.

\clearpage
\partpage{The sharp interval}{Bounding the loss from short products}\label{sec:cheb}
Return to blocks of equations. Set $P_i=U_iU_i^\top$ and
$L_S=\sum_{i\in S}P_i$. The projection $P_S$ keeps every direction
where $L_S$ has positive eigenvalue and discards the rest. If we
can only compute products of length $h$, we can approximate this
rule by a polynomial of degree $h$.

Suppose the positive eigenvalues lie in $[1-c,1+c]$, $0<c<1$.
Theorem~\ref{th:walks} gives such bounds since $L_S$ and $G_S$
have the same nonzero eigenvalues. For a known interval $[a,b]$,
$0<a<b$, multiply $L_S$ by $2/(a+b)$ and take $c=(b-a)/(b+a)$.
If $a=b$, then $P_S=L_S/a$.

\result{th:cheb}{Theorem}{The smallest possible worst-case interval}
For an integer $h\ge1$ let $C=T_h(1/c)>1$, where
$T_h(\cos t)=\cos(ht)$, and let
\[
 p_h(x)=1-T_h((1-x)/c)/C,\quad
 Q_h(S)=\ip{Y}{p_h(L_S)Y}_F,\quad D_h=\frac{2M}{C+1}.
\]
Knowledge of $M$ and the first $h$ moments
$\ip{Y}{L_S^kY}_F$ gives the interval
\begin{equation}\label{eq:cheb}
 \boxed{\quad\frac{Q_h(S)}{1+1/C}\le F(S)\le
 \min\left\{M,\frac{Q_h(S)}{1-1/C}\right\}.\quad}
\end{equation}
The interval has width at most $D_h$. No smaller bound holds
uniformly, even given the blocks and every product measurement
$\ip{Y}{P_{i_1}\cdots P_{i_k}Y}_F$ for $k\le h$. If each block consists of one equation and the normals are
linearly independent, it suffices to know $M$, the normals and
the losses on sets of at most $h$ equations. The bound remains
sharp for the cost of sharing even if we also know the private
optimum.

\lead{Proof.}
In an eigenbasis of $L_S$, $F(S)$ adds the squared components
of $Y$ at positive eigenvalues. The estimate $Q_h(S)$ weights
each component by $p_h(x)$ at its eigenvalue $x$. We chose
$p_h$ to vanish at zero. For positive eigenvalues, $(1-x)/c$
lies in $[-1,1]$, where the Chebyshev polynomial $T_h$ has
absolute value at most one. Thus every nonzero weight lies
between $1-1/C$ and $1+1/C$. This proves~\eqref{eq:cheb}.

Both endpoints grow linearly in $Q_h$ until the upper one
reaches $M$ at $Q_h=M(1-1/C)$. Here the interval is widest
and has width $M-M(C-1)/(C+1)=D_h$.
For single equations a product measurement equals $A_{i_1i_k}\prod_{r<k}G_{i_ri_{r+1}}$, so
Theorem~\ref{th:localfits} gives all required moments. To bound
$\Gamma$, add $r_0$, subtract the known private optimum and
intersect with $[0,\infty)$. We now prove sharpness.

\clearpage
\lead{A path attaining the bound.}
Take a path on $n=h+1$ vertices numbered $0,\ldots,h$.
Let $P$ be the transition matrix of the simple random walk on the
path, with a forced inward step at the endpoints. Let $D$ be its
degree matrix and $J=D^{1/2}PD^{-1/2}$. Set $G=I-cJ$. This is
a Gram matrix of unit vectors with the required spectrum.
Indeed, $P$ has eigenvectors $(\cos(\pi j i/h))_{i=0}^h$
for $j=0,\ldots,h$ with distinct eigenvalues $\cos(\pi j/h)$,
as follows from the cosine addition formula including both
endpoints. Reversal acts by $(-1)^j$ on each. Since $D$ is
reversal invariant, $T_h(J)$ is exactly reversal.

Only the relative sign of the endpoint observations will differ.
Choose targets with $U^\top y_\pm=b_\pm=t(e_0\pm e_h)$ as in
Corollary~\ref{th:pathconstant}. A product of $h$ projections
can traverse only $h-1$ edges. It cannot compare the endpoints,
so every measured product agrees. On the span of $U$, the
orthonormal basis $UG^{-1/2}$ gives $L=UU^\top$ the matrix $G$.
The two targets have coordinates $G^{-1/2}b_\pm$ there. Reversal
preserves the first and negates the second, giving
\[
 (1-1/C) F_+ = Q_h = (1+1/C) F_- .
\]
Choose $t$ so $F_+=M>0$. Add an orthogonal component to $y_-$
to give it squared norm $M$. The losses agree on every proper
subset, yet $F_+-F_-=D_h$. Even prescribing the target singular
values leaves this gap possible. For each squared singular value
use an orthogonal copy in a separate output column with that
energy. Group the copies at each vertex into one block.

\begin{center}
\begin{tikzpicture}[x=1.1cm,y=.82cm,font=\small\sffamily]
\foreach \row/\name/\endvalue in {1/{Target $+$}/{+t},0/{Target $-$}/{-t}}{
 \node[anchor=east,text=ink] at (-.55,\row) {\name};
 \foreach \i in {0,...,3}{
  \draw[slate,thick] (\i,\row)--(\i+1,\row);
 }
 \foreach \i in {1,2,3}{
  \node[draw=line,fill=wash,circle,inner sep=0pt,minimum size=16pt,text=ink] at (\i,\row) {$0$};
 }
 \node[draw=sea,fill=sea,circle,inner sep=0pt,minimum size=19pt,text=white] at (0,\row) {$+t$};
 \node[draw=rust,fill=rust,circle,inner sep=0pt,minimum size=19pt,text=white] at (4,\row) {$\endvalue$};
}
\end{tikzpicture}
\end{center}
\captionline{Figure 1}{The observations $U^\top y$ for $h=4$.
Only a product visiting all five vertices can detect the sign change.
A disconnected component can change sign without changing its loss.}

\lead{Making the first equation enforce sharing.}
In the single-output example, $d=y_+-y_-$ has a component outside
the span of the normals. Project $u_0$ off
$\operatorname{span}(u_1,\ldots,u_h,d)$ and normalize the nonzero
remainder to $w$. Add a fresh orthogonal unit vector $e$.
Give task B the line $(w+e)/\sqrt2$ and task A its orthogonal
complement. All private normals lie in A. The normal $u_0$ has
nonzero components along both $(w+e)/\sqrt2$ and $(w-e)/\sqrt2$.
The latter direction remains free in A under all private
restrictions. Given a fit on A, we solve the equation at vertex 0
by choosing the coefficient on B. Given B, we can instead vary
that free direction in A without affecting any private equation.
This proves the extension condition in~\eqref{eq:tie}.
The full gap persists in $\Gamma$.\proofdone

\clearpage
\topic{The three equations}{What the measurements determine}\label{sec:readingbound}
\lead{The two targets from page~\pageref{sec:unified}.}
Set $h=2$, $c=1/2$, $M=1$. Ordering the equations as $\star,1,2$
gives
\[
 G=\begin{pmatrix}
 1&-1/(2\sqrt2)&0\\
 -1/(2\sqrt2)&1&-1/(2\sqrt2)\\
 0&-1/(2\sqrt2)&1
 \end{pmatrix},\qquad
 b_\pm=\sqrt{3/8}\,(1,0,\pm1)^\top .
\]
For either adjacent pair the loss is $(3/8)/(1-1/8)=3/7$.
For the endpoints it is $3/4$ since their normals are orthogonal.
The endpoint diagonals of $G^{-1}$ are $7/6$ and the corner entry
is $1/6$. Thus $b_\pm^\top G^{-1}b_\pm$ equals $1$ or $3/4$.
Both bounds, from $\zeta=1/7$ and from $T_2(2)=7$, predict
exactly this difference of $1/4$.

\lead{What changes with several equations per block.}
Block losses alone need not determine the moments. Take two
orthonormal bases $(u_0,u_1,u_2)$ and $(v_0,v_1,v_2)$ for their
respective blocks with $(u_i^\top v_j)_{ij}=\diag(0,c,c)$,
$0<c<1$. Compare
\[
 y=\frac{u_0+v_0}{\sqrt2},\qquad
 y'=\frac{1}{\sqrt2}
 \left(\frac{u_1+v_1}{\sqrt{2(1+c)}}+
       \frac{u_2-v_2}{\sqrt{2(1-c)}}\right).
\]
Both targets have squared norm one. Each loses one half to
either block and one to both. Yet $y$ lies in the eigenspace
of $L$ at $1$, while $y'$ divides its energy equally between
$1+c$ and $1-c$. Their second moments are $1$ and $1+c^2$.
Thus the recovery argument for single equations cannot apply
to blocks without further information.

\lead{Accuracy as the product length grows.}
Put $\theta=\operatorname{arcosh}(1/c)$. Then $C=\cosh(h\theta)$
and $D_h=M/\cosh^2(h\theta/2)\le4Me^{-h\theta}$.
For fixed $h$, however, $D_h$ tends to $M$ as $c$ tends to one.
If $|Q_h-\widehat Q|\le\delta$, use $\widehat Q-\delta$ below
and $\widehat Q+\delta$ above in~\eqref{eq:cheb}. A known cap
$M_+\ge M$ can replace $M$. Theorem~\ref{th:noisychoice} gives
sharp regret when only these reports and the design are supplied.

\clearpage
\topic{Contributions to loss}{Estimating each constraint's contribution}\label{sec:charges}
We can now bound the average change in loss attributed to each
constraint in Proposition~\ref{th:account}. First let all $n$
constraints vary. Then hold the sharing equation fixed.

\result{th:charges}{Corollary}{Accuracy of the estimated contributions}
Suppose Theorem~\ref{th:cheb} applies to every subset with the
same scaling and $c$. Define
\[
 \bar Q(S)=\frac{M+C Q_h(S)}{1+C},\qquad e=\frac{M}{1+C}.
\]
Then $|\phi_i(F)-\phi_i(\bar Q)|\le 2e$. Each polynomial term
can be allocated by dividing it equally among the distinct indices
in its product. No enumeration of orders is required.

If exact values of $F(S)$ are also known for $|S|\le h<n$, set
$\tilde Q(S)=F(S)$ there and $\tilde Q(S)=\bar Q(S)$ elsewhere.
Then
\[
 |\phi_i(F)-\phi_i(\tilde Q)|\le \frac{2(n-h)-1}{n}\,e .
\]
For $n=h+1$ the sharp worst-case interval width for each $\phi_i(F)$
is $D_h/n$. If one constraint always enforces sharing and the
extension condition of~\eqref{eq:tie} holds, the corresponding
width for each of the $h$ values $\phi_i(\Gamma)$ is $D_h/h$.
The sharp statements allow all the shorter contractions as well.

\lead{Proof.}
At eigenvalue zero $\bar Q$ weights the squared component by
$1/(1+C)$. At positive eigenvalues its weight differs from one by
at most that amount. Thus $|\bar Q-F|\le e$. Each change uses two
values. Each product in $Q_h$ enters when its last distinct index
appears, so Proposition~\ref{th:account} divides it equally.
For $\tilde Q$ the position of $i$ is uniform on $1,\ldots,n$.
The loss after adding $i$ is uncertain in $n-h$ positions and
the loss before it in $n-h-1$ positions, giving the stated bound.

When $n=h+1$, the full cost is the only missing value.
Its coefficient in each $\phi_i(F)$ is $1/n$. For $\Gamma$ on the
$h$ ordinary indices,~\eqref{eq:tie} leaves that same missing
cost with coefficient $1/h$. Apply the interval and the two
attaining targets of Theorem~\ref{th:cheb}. In the three-line
example the two widths are $1/12$ and $1/8$.\proofdone

\clearpage
\topic{Contributions on a path}{A quadratic-time calculation on a path}\label{sec:pathcharges}
On a path, connected sets are intervals. Write
$f(l,r)=F(\{l,l+1,\ldots,r\})$, with value zero for empty intervals.
Given these $n(n+1)/2$ losses, we can compute every $\phi_i(F)$
in quadratic time. Only the following interactions can be nonzero.
\[
 J_F([l,r])=f(l,r)-f(l+1,r)-f(l,r-1)+f(l+1,r-1).
\]
Indeed, the loss of a consecutive run is the sum of the
interactions it contains. The four terms cancel every interval
missing an endpoint. Add $J_F([l,r])/(r-l+1)$ at position $l$
and subtract it at $r+1$. A running sum gives $\phi_i(F)$ at
each position $i$.

\lead{When only short runs have been measured.}
Use exact losses through length $h$. For longer runs use the
midpoint of~\eqref{eq:cheb}, with error at most $e$ per run.
Add the estimates over disconnected runs. The resulting estimate
of $\phi_i(F)$ has error at most
\[
                     \frac{4e}{h+2}.
\]
Indeed, inserting $i$ joins a left run of length $L$ and a right
run of length $R$ into one of length $L+1+R$. Generate the order
by independent uniform priorities. Given $i$'s priority $t$, the
two lengths are bounded by the numbers of successes before a
failure in two independent Bernoulli sequences of probability $t$.
Each old run exceeds $h$ with probability at most
$\int_0^1 t^{h+1}\,dt=1/(h+2)$. The joined run exceeds $h$ with
probability at most
$\int_0^1 t^h(h+1-ht)\,dt=2/(h+2)$, by summing the probabilities
of a total of at least $h$ successes. Only those three runs change.
The bound follows by averaging their possible errors.

\lead{A sharing equation at the left endpoint.}
Give this equation index 0 and the remaining ones $1,\ldots,m$.
Put $\gamma_k=f(0,k)-f(1,k)$ for $0\le k\le m$.
If the initial run of ordinary vertices present has length $k$,
then $\Gamma=\gamma_k$ since every other component cancels.
Thus for $1\le i\le m$,
\[
 \phi_i(\Gamma)=\sum_{k=i}^m(\gamma_k-\gamma_{k-1})/k .
\]
The $k$th increment appears only when the first $k$ vertices
are all present. Its sign may be negative. We need two lists of
losses on initial segments and one sum taken from right to left.

\clearpage
\partpage{Budget decisions}{The cost of choosing the wrong constraint to relax}\label{sec:buy}
Suppose a budget allows a choice among finitely many sets $S$
of constraints. For example, we may keep a shared coefficient
but restore a feature in either of two tasks. We must choose
using partial measurements. Once we choose, we fit the model
as well as possible under the remaining constraints. The extra
loss relative to choosing with full knowledge of $Y$ is called
\emph{regret}. The baseline $r_0$ is the same for all options.

\result{th:purchase}{Theorem}{Sharp regret for a budget choice}
Suppose every option satisfies the spectral bound of
Theorem~\ref{th:cheb} with the same $c$ and energy $M$.
Let $q=\min_S Q_h(S)$. Formula~\eqref{eq:cheb} with $q$ in
place of $Q_h(S)$ encloses $\min_S F(S)$.
A minimizer $\hat S$ of $Q_h$ satisfies
\[
 F(\hat S)-\min_S F(S)\le D_h,\qquad
 F(\hat S)\le \frac{C+1}{C-1}\min_S F(S).
\]
Both bounds are sharp for deterministic choices using the blocks,
$M$ and all product measurements through order $h$, even with
only two options. For two options, randomizing reduces the sharp
worst-case expected regret to $D_h/2$. The examples proving these
limits agree on every loss for sets of at most $h$ constraints.

\lead{Proof.}
Both endpoints are nondecreasing in $Q_h$. The minimum loss
and the chosen loss therefore lie in the interval for $q$. Its
width and endpoint ratio give both bounds. When $q=0$ both
losses vanish.

For two options with loss intervals $[l_i,u_i]$, set
$a=(u_1-l_2)_+$ and $b=(u_2-l_1)_+$. If either vanishes, one
option is guaranteed to be optimal. Otherwise $a$ is the largest
loss from choosing option 1 over option 2 that the intervals
allow. The reverse loss is at most $b$. Choose the first with
probability $b/(a+b)$ to equalize these two risks. For a target
fixed before the draw, only one choice can incur positive regret,
so the worst expected regret is at most
\[
 \frac{ab}{a+b}\le\frac{a+b}{4}
   =\frac{(u_1-l_1)+(u_2-l_2)}4\le D_h/2 .
\]
To prove sharpness we need two targets on the same design that
interchange the better option while giving identical measurements.

\clearpage
\lead{One design, two indistinguishable targets.}
Use the path and the padded unit-energy targets of
Theorem~\ref{th:cheb}, scaling both by $\sqrt M$ if needed.
Let $R$ be reflection across $(y_+-y_-)^\perp$.
It interchanges the targets since they have the same norm.
It fixes $u_0,\ldots,u_{h-1}$ since their observations agree.
Suppose we can remove either the final equation with normal
$u_h$ or the alternative with normal $Ru_h$. The two remaining
systems have identical Gram matrices. Their losses are
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
 & Keep $u_h$ & Keep $Ru_h$\\
\midrule
$y_+$ & $M$ & $M-D_h$\\
$y_-$ & $M-D_h$ & $M$\\
\bottomrule
\end{tabular}
\end{center}
Even measuring products across both options cannot distinguish
the targets at order $h$. The observations at the two possible
endpoints change sign together. For a product to detect this
change, its other endpoint must be vertex 0, at least $h$ edges
away. A set of at most $h$ vertices cannot connect them. On each
connected component the observations are unchanged or all reverse
sign. The loss is unchanged even for dependent equations.
The reflection fixes $w$ and $e$ in the two-task realization.
Both last restrictions therefore remain private to task A, and
the free completion direction still works.

Any deterministic rule chooses the worse option for one target.
Any randomized rule does so with probability at least $1/2$ for
one target. This proves both sharpness claims.\proofdone

\lead{The numerical example.}
For three equations the wrong choice costs $1$ instead of $3/4$.
A fair coin gives expected regret $1/8$ for either target.
The private optimum is always $3/7$. Knowing it does not help
distinguish the options.

\lead{When to stop measuring.}
Refine the intervals separately. Discard an option if its lower
bound exceeds a feasible upper bound. A remaining option with
upper bound $u$ has regret at most $u-\min_S l_S$. We can stop
once this difference falls below the desired tolerance.

\clearpage
\topic{Computing a budget choice}{Choosing which constraints to remove}\label{sec:dynamic}
A budget can allow exponentially many choices. We can compare
them without listing them all when each constraint interacts
with only a few nearby ones. Let $d_i\ge0$ be the integer cost
of removing constraint $i$ and $B$ the budget. Set $x_i=1$ to
keep equation block $i$ and $x_i=0$ to remove it. Some blocks
may be compulsory. Use the same spectral interval and scaling
of $L_S$ for all feasible choices.

\result{th:allocate}{Proposition}{Minimizing the polynomial under a budget}
Write $p_h(z)=\sum_{k=1}^h a_kz^k$, absorbing any rescaling.
With maximum graph degree $\Delta$, the polynomial objective is a
sum of at most $n\sum_{k=1}^h(1+\Delta)^{k-1}$ local terms. If the
interaction graph can be ordered so the endpoints of each edge
are at most $b$ positions apart, an exact minimizer of $Q_h$
can be found using a table of at most
$(B+1)2^{b(h-1)}$ states per position.
Suppose the true optimum for each option is within $\epsilon$
of $r_0+F(S)$ and we can estimate every $Q_h(S)$ within $\delta$.
Minimizing these estimates gives regret at most
\[
 D_h+2\epsilon+\frac{2\delta}{1-1/C}.
\]

\lead{Proof.}
With $x_i$ fixed, expand $Q_h=\ip{Y}{p_h(\sum_i x_iP_i)Y}_F$.
For each list of $k$ indices the term is
\[
  a_k\ip{Y}{P_{i_1}\cdots P_{i_k}Y}_F
  \prod_{i\in\{i_1,\ldots,i_k\}}x_i .
\]
Repeated indices need only one factor of $x_i$ since $x_i^2=x_i$.
Consecutive indices must coincide or be adjacent for a nonzero
term. This gives the count.

Process the vertices in order. Add a term when its last variable
is set. Its first variable lies at most $b(h-1)$ places back.
Starting with zero spending and no history, try each allowed
choice of $x_i$. Increase spending by $d_i(1-x_i)$ and discard
choices over budget. For each spending level and pattern of the
last $b(h-1)$ bits, keep only the smallest sum so far. All future
choices and their additional terms depend only on this state.
Induction proves exactness. Given the product measurements,
evaluating the terms takes at most their count times
$O(h(B+1)2^{b(h-1)})$ operations beyond updating the table.

The selected $Q_h$ is at most $q+2\delta$. The upper bound
in~\eqref{eq:cheb} grows at rate at most $(1-1/C)^{-1}$. Apply
Theorem~\ref{th:purchase} and allow $\epsilon$ at both optima.\proofdone

\clearpage
\topic{A budget calculation}{Why the best first choice may have to change}\label{sec:buyexample}
Take five unit normals on a path numbered $0,\ldots,4$. Adjacent
inner products are $-1/4$ and all others zero. Keep equation 0
as a sharing constraint, splitting its residual between tasks
as in Theorem~\ref{th:cheb}. Each other equation costs one unit
to remove. Set $M=1$, $U^\top y=\ind/3$. Such a target exists
since $\ind^\top G^{-1}\ind/9=37/39$ and we allow a spare direction.

\begin{center}
\begin{tikzpicture}[x=1.08cm,y=.84cm,font=\small\sffamily]
\foreach \row/\name/\cost in {2/{Remove one}/{16/27},1/{Remove two in sequence}/{11/27},0/{Choose both together}/{1/3}}{
 \node[anchor=east,text=ink] at (-.45,\row) {\name};
 \draw[line,line width=1pt] (0,\row) -- (4,\row);
 \node[anchor=west,text=ink] at (4.45,\row) {$\cost$};
 \foreach \i in {0,...,4}{
   \node[fill=sea,draw=sea,text=white,circle,inner sep=0pt,minimum size=16pt] at (\i,\row) {\i};
 }
}
\foreach \i/\row in {2/2,1/1,2/1,1/0,3/0}{
 \node[fill=white,draw=rust,line width=.9pt,text=rust,circle,inner sep=0pt,minimum size=16pt] at (\i,\row) {\i};
 \draw[rust,line width=.8pt] (\i-.2,\row-.23)--(\i+.2,\row+.23);
}
\end{tikzpicture}
\end{center}
\captionline{Figure 2}{Crosses mark the equations removed. The numbers
on the right give the loss after fitting again. Once we remove 2, we can
no longer reach the best pair with one further change.}

\lead{The exact optimum on a path.}
Use the interval decomposition for tridiagonal
selection~\cite{sestok,wei}. On a path with $n$ vertices add
two artificial endpoints $-1,n$, both removed for free. Write
$f(i,j)=F(\{i+1,\ldots,j-1\})$. Let $V(j,b)$ be the minimum loss
through $j$ when we remove $j$ and spend exactly $b$ in total.
Start at $V(-1,0)=0$ and assign infinity to invalid states.
For each removable $j$, including $n$,
\[
 V(j,b)=\min_{i<j}\{V(i,b-d_j)+f(i,j)\}.
\]
Removing $i$ separates the final run from all earlier ones.
Minimize $V(n,b)$ over $b\le B$. This takes $O(n^2(B+1))$ comparisons
given the interval costs. Here the losses for lengths 1 through 5
are $1/9,8/27,32/63,8/11,37/39$. Removing 2 is best for one unit.
For two, removing 1 and 3 leaves three isolated vertices.

\lead{Verifying the choice from smaller experiments.}
The off-diagonal absolute row sums are at most $1/2$. Set
$c=1/2$, $h=3$. By Theorem~\ref{th:localfits}, five individual
losses, four adjacent pairs and three consecutive triples suffice.
The polynomial is $(45x-48x^2+16x^3)/13$. Keeping the two smallest
values per state gives $1/3$ and $49/117$. By~\eqref{eq:cheb}, the
first option's upper bound $26/75$ is below every other lower
bound, at least $98/243$. No larger experiment is needed.

\lead{Average effects and immediate gains.}
With all equations present, $I=8/11$ and $\Gamma=37/39-8/11=95/429$.
The initial cost of sharing is $1/9$. The formula on
page~\pageref{sec:pathcharges} assigns about $.09039,.01632,.00309,.00053$
to equations 1 through 4. Equation 1 contributes the most to
sharing on average, but removing 2 reduces the current loss most.

\clearpage
\topic{From data to angles}{How the data determine the angles}\label{sec:physical}
A row of $X$ might list the weights of colors along one camera
ray, or the features of a video clip used for a linear prediction.
Two columns that never appear together can still affect each
other through the remaining fitted coefficients. We bound this
indirect effect by counting how many steps connect the columns.

If the columns are dependent and the model includes a penalty
$\lambda\norm\beta_F^2$ with $\lambda>0$, append $\sqrt{\lambda}I$
to $X$ and zero rows to $Y_{\rm obs}$. The result then concerns
the penalized loss. The optimum without the penalty may differ.

\result{th:physical}{Theorem}{A bound from the distance between columns}
Fit $\norm{X\beta-Y_{\rm obs}}_F^2$. Suppose $H=X^\top X$ has
spectrum in $[a,b]$, $0<a<b$. Let $\hat\beta$ be the unrestricted
least-squares solution. Each block $i$ requires $D_i^\top\beta=0$.
For integer $m\ge1$ put
\[
 e_m=\frac{1}{T_m((b+a)/(b-a))},\qquad
 q_{m-1}(x)=\frac{1-e_mT_m((a+b-2x)/(b-a))}{x}.
\]
Set $Q=q_{m-1}(H)$. Let $D_S$ concatenate active blocks, $b_S=D_S^\top\hat\beta$,
$K_S=D_S^\top H^{-1}D_S$ and $\widetilde K_S=D_S^\top QD_S$.
Then the increase $F(S)$ over the unrestricted loss satisfies
\[
 F(S)=\tr(b_S^\top K_S^\dagger b_S),\qquad
 (1-e_m)\widetilde F(S)\le F(S)\le(1+e_m)\widetilde F(S),
\]
where $\widetilde F$ uses $\widetilde K_S$ in the trace.
Join two distinct columns when their entry in $H$ is nonzero.
If the nonzero rows of $D_i,D_j$ are at graph distance at least
$m$ from each other, then $D_i^\top QD_j=0$. The largest cosine
between the true normal spaces of the two constraints is at most
$e_m$. This bound is sharp at every distance.

\lead{Proof.}
The normal equations give excess loss
$\norm{H^{1/2}(\beta-\hat\beta)}_F^2$. In these coordinates the
normal blocks are $H^{-1/2}D_i$, giving the trace by orthogonal
projection as in~\eqref{eq:normal}. The numerator of $q_{m-1}$
vanishes at zero, so $Q$ is a polynomial of degree at most $m-1$.
On the spectral interval, $|1-xq_{m-1}(x)|\le e_m<1$. Hence
\[
 (1-e_m)K_S\preceq\widetilde K_S\preceq(1+e_m)K_S .
\]
The matrices have kernel $\ker D_S$ and every column of $b_S$
is orthogonal to it. Invert on the common range to obtain the
two inequalities, including redundant equations.

\clearpage
\lead{Why distance matters.}
The $(u,v)$ entry of $H^\ell$ vanishes when the distance exceeds
$\ell$, so $D_i^\top QD_j=0$ for the stated supports. A unit
normal $z=H^{-1/2}D_i v$ and a unit normal $w=H^{-1/2}D_j u$ then
satisfy
\[
 |z^\top w|=|z^\top(I-H^{1/2}QH^{1/2})w|\le e_m .
\]
For equality take $H=(a+b)(I-cJ)/2$ on the path of
Theorem~\ref{th:cheb} with $m$ edges, $c=(b-a)/(b+a)$, and
restrict the two endpoint coordinates. Their cosine is the
normalized inverse corner in Corollary~\ref{th:pathconstant}.
Here $T_m(J)$ is reversal and $Q=H^{-1}(I-e_mT_m(J))$. Thus
$0=Q_{0m}=(H^{-1})_{0m}-e_m(H^{-1})_{00}$. Reversal makes both
endpoint diagonals equal.\proofdone

\lead{Using the approximate angles.}
Orthonormalize $Q^{1/2}D_i$ within each block and use target
$Q^{-1/2}\hat\beta$. The inner products needed for this calculation
depend only on $\widetilde K$ and $b_S$. With
$M=\norm{H^{1/2}\hat\beta}_F^2$, choosing an option within $r$ of
the minimum of $\widetilde F$ gives true regret at most
\[
 \frac{2e_m M}{1+e_m}+(1-e_m)r .
\]
Indeed, if the chosen increase is $f$, the best increase is at
least $(1-e_m)(f/(1+e_m)-r)$ and $f\le M$. This assumes $\hat\beta$
is known. Errors in estimating it require a separate bound.

\lead{Selecting features directly.}
Let $S$ now denote the chosen columns, $H_S=X_S^\top X_S$ and
$g_S=X_S^\top Y_{\rm obs}$. The gain over predicting zero is
$A(S)=\tr(g_S^\top H_S^{-1}g_S)$. Replace the inverse by
$q_{m-1}(H_S)$ to get $R(S)$. By the same spectral argument,
$(1-e_m)A(S)\le R(S)\le(1+e_m)A(S)$. Each monomial uses at most
$m$ adjacent or repeated indices in the graph. Maximize $R$
with the table in Proposition~\ref{th:allocate}, counting the
cost of included columns. The gain is at least $(1-e_m)/(1+e_m)$
times optimal, so the additive loss is at most $2e_m M/(1+e_m)$.
The calculation uses only $H$ and $X^\top Y_{\rm obs}$. A small
relative error in gain can still be large compared with the
remaining loss.

\lead{Size of the calculation.}
If adjacent columns are at most $w$ positions apart, use at most
$(B+1)2^{w(m-1)}$ states per position. To retain a fraction
$1-\eta$ of the best gain, $0<\eta<1$, take
\[
 m=\left\lceil
 \frac{\operatorname{arcosh}(2/\eta-1)}
      {\operatorname{arcosh}((b+a)/(b-a))}\right\rceil ,
\]
by solving $2e_m/(1+e_m)\le\eta$. Dense video features or nearly
dependent columns can make the table large.

\clearpage
\partpage{General losses}{Bounds without a linear model}\label{sec:coexist}
Changing a budget may change the features or even the training
rule. We now assume only that losses are bounded and that we
know which settings allow all the choices of other settings.

Write $s\preceq t$ when $t$ is at least as restrictive as $s$,
so $\A_t\subseteq\A_s$. Consider a finite list of such experiments.
Some pairs may be incomparable. Task risks lie in $[0,1]$ and
the same positive weights $w_v$ sum to one throughout. Write
$I_s,E_s$ for the private and joint optima on page~\pageref{sec:risk}.
We ask which measured values can arise together in \emph{some}
family of choices satisfying these inclusions.

\result{th:coexist}{Theorem}{Which tables of optimal errors are possible}
The two tables are attainable together if and only if both are
nondecreasing in $\preceq$ and at each $s$
\begin{equation}\label{eq:coexist}
 0\le E_s\le1,\qquad
 L(E_s)\le I_s\le E_s,\qquad
 L(z)=1-\sum_v\min\{w_v,1-z\}.
\end{equation}
In particular for $m$ equally weighted tasks,
$0\le\Gamma_s\le (1-1/m)(1-I_s)$, with equality at either end
possible across the entire list for any nondecreasing private table.

\lead{Proof.}
Both optima are nondecreasing and $I_s\le E_s$ by definition.
Let $r_{vs}$ be task $v$'s private infimum. Choosing an action
within $\delta$ of that value gives $E_s\le w_v(r_{vs}+\delta)+1-w_v$.
Let $\delta$ decrease to zero. Then
$w_v(1-r_{vs})\le \min\{w_v,1-E_s\}$. Sum over $v$.

Conversely, choose the least $\tau_s\in[0,1]$ satisfying
$\sum_v\min(w_v,\tau_s)=1-I_s$. Existence follows by continuity.
By~\eqref{eq:coexist}, $\tau_s\le1-E_s$. Put
\[
 r_{vs}=1-\min(w_v,\tau_s)/w_v .
\]
These numbers are nondecreasing in $s$ because $\tau_s$ is
nonincreasing. They have weighted average $I_s$. This simultaneous
choice of individual infima is essential. Separate choices at
different experiments might contradict an inclusion.

\clearpage
\lead{Constructing actions with the required losses.}
For each $s$ and $v$, keep coordinate $v$ of $r_s$ fixed and
move every other coordinate linearly toward one. The weighted
average runs from $I_s$ to $1-w_v(1-r_{vs})\ge E_s$. Choose a
point $x_{sv}$ with average $E_s$, allowing a constant segment.
Use one action with that risk vector and label it by $s$. At
experiment $s$ admit exactly the actions with labels $t\succeq s$.
All their coordinates are at least $r_s$, and their averages at
least $E_s$. The actions labelled $s$ attain all the required
infima. These are genuine squared-loss tasks with zero targets
and outputs $\sqrt{(x_{sv})_j}$ for task $j$. Random mixtures
cannot improve either optimum. For equal weights,
$L(z)=\max(0,mz-m+1)$, giving the asserted extremes.\proofdone

\lead{Other ways to combine task risks.}
For continuous monotone $\rho$ on the unit cube and a
specified nondecreasing table of private vectors $r_s$, the
corresponding test for nondecreasing $E_s$ is
\[
 \rho(r_s)\le E_s\le\min_v\rho(1,\ldots,1,r_{vs},1,\ldots,1).
\]
The same limiting argument gives necessity. The same segments
and continuity give sufficiency when a decision is one listed
action. Closing the list under mixtures can change a nonlinear
aggregate. For example, the maximum loss of either $(1,0)$ or
$(0,1)$ is one but their equal mixture has maximum loss $1/2$.

\lead{The limits of partial measurements.}
Consider two equally weighted tasks and any nonempty list of
constraints. For every proper subset let $I=E=0$. With all
constraints in place let $I=0$ as well. Both $E=0$ and $E=1/2$
are consistent with~\eqref{eq:coexist}. Thus even observing all
but the final experiment leaves the largest possible uncertainty.
The decrease in uncertainty in Theorem~\ref{th:cheb} depends on
geometry.

\lead{Scope of the construction.}
A fixed network may impose additional conditions on the table.
It must still pass this test, so the bounds remain valid for
that network. Attaining the endpoints within the network would
require a separate construction.

\clearpage
\topic{Incomplete data}{Choosing a budget from intervals of possible losses}\label{sec:robust}
Suppose we know intervals $[a_s,b_s]$ for $I_s$ and $[c_s,d_s]$
for $E_s$. Use $[0,1]$ for missing observations. Since both losses
can only increase with restrictions, replace each lower bound
by the maximum over $t\preceq s$ and each upper bound by the
minimum over $t\succeq s$. Keep the same letters for these bounds.
Put $U(x)=\max\{z\in[0,1]:L(z)\le x\}$ and
\[
 l_s=\max(c_s,a_s),\qquad u_s=\min(d_s,U(b_s)).
\]

\result{th:robust}{Corollary}{Sharp intervals and an optimal randomized choice}
The data are consistent exactly when $a_s\le b_s$ and $l_s\le u_s$
everywhere. The joint tables are precisely the nondecreasing
choices $l_s\le E_s\le u_s$. For any nonempty set of options
$\mathcal B$, the best joint error among them has sharp bounds
$\min_{\mathcal B}l_s$ and $\min_{\mathcal B}u_s$. The sharp
bounds on $\Gamma_s$ are
\[
 (l_s-b_s)_+,\qquad
 \max_{l_s\le z\le u_s}\big[z-\max\{a_s,L(z)\}\big] .
\]
Choose among the options in $\mathcal B$ with probabilities $\pi_s$.
The worst expected regret for a table fixed before the draw is
\[
 \max_{t\in\mathcal B}\sum_{s\in\mathcal B}\pi_s(v_{st}-l_t),
 \quad v_{st}=
 \begin{cases}\min(u_s,l_t)&s\preceq t,\\ u_s&\text{otherwise.}\end{cases}
\]
Minimizing this expression is a linear program with one constraint
per option. Choosing a single option with certainty is also allowed.

\lead{Proof.}
All four propagated ends are nondecreasing. By
Theorem~\ref{th:coexist}, once $E$ is chosen as stated the smallest
and largest private tables are $\max(a,L(E))$ and $\min(b,E)$
coordinatewise. Both are feasible. The joint envelopes $l,u$ are
themselves feasible. Any intermediate value $z$ at $s$ extends by
raising $l$ to at least $z$ on its successors. This proves the
interval claims. The scalar maximum uses only piecewise linear
functions.

Compare the draw with option $t$ at $E_t=x$. The largest possible
loss for $s\preceq t$ is $\min(u_s,x)$ and for all others it is
$u_s$. These maxima form a feasible table. Its expected loss
minus $x$ is nonincreasing in $x$, so take $x=l_t$. Maximizing
over $t$ and over tables in either order gives the formula.\proofdone

For $k$ incomparable options with $I=0$ and no other data, choose
uniformly. A worst table assigns zero to a least probable option
and $1-\max_v w_v$ to all others. The uniform choice minimizes
this regret, giving $(1-1/k)(1-\max_v w_v)$.

\clearpage
\topic{Choosing the probabilities}{Computing the optimal probabilities}\label{sec:mixture}
Discard every option that has a strictly less restrictive
alternative. Substituting that alternative can only reduce the
loss, and the best achievable loss is unchanged. Among the
remaining $k$ options none precedes another. The regret in
Corollary~\ref{th:robust} becomes
\[
 \sum_s\pi_s u_s-\min_t\{l_t+\pi_t\Delta_t\},
 \qquad \Delta_t=u_t-l_t .
\]
This is the single-choice version of randomized interval
regret~\cite{regret}. The reduction explains when that interval
calculation is exact for a family of shared tasks.

\lead{Choosing a threshold.}
To make the minimum at least $y\ge0$, give option $t$ at least
$r_t(y)=(y-l_t)_+/\Delta_t$ probability if $\Delta_t>0$.
If $\Delta_t=0$, set $r_t(y)=0$ and require $y\le l_t$.
We also need $\sum_t r_t(y)\le1$.
Put the remaining probability on an option with smallest upper
bound $u_*=\min_s u_s$. This minimizes the first term at fixed
$y$. The smallest possible regret therefore equals
\[
 \min_{y\ {\rm feasible}}\left\{
 u_*-y+\sum_t(u_t-u_*)r_t(y)\right\}.
\]
Indeed, raising $y$ up to the minimum can only help. The sum of
the required probabilities and the objective are piecewise linear.
Sort the $l_t$ and update the two slopes at each value until the
required probabilities exceed one or a zero-width interval limits
$y$. Include the last feasible point. The calculation takes
$O(k\log k)$ operations, including the sort, after removing
dominated options.

\lead{Three changes at the same cost.}
Suppose the budget allows more observations, a wider model or
longer training. Take two equally weighted tasks, private optima
zero and three incomparable options with joint losses in
\[
 [0,1/2],\qquad [1/8,3/8],\qquad [1/5,1/2].
\]
Every combination in this box is possible by Theorem~\ref{th:coexist}.
Always choosing the second option gives the best deterministic
guarantee, $3/8$. The threshold objective decreases throughout,
since even its final slope is $-1+1/4+5/12<0$. The required
probabilities sum to one at $y=13/56$. Drawing one option with
probabilities $(13,12,3)/28$ reduces worst-case expected regret
to $3/14$. Each draw uses the entire budget for one change.

\clearpage
\topic{Learned models}{Applying the bounds to a trained model}\label{sec:transferbudget}
For a known linear target, equation~\eqref{eq:normal} already
gives the loss for a single choice. The difficulty is comparing
many choices, or comparing them when experiments report only a
few losses or products of projections. For fixed $h,b,\Delta$
the table in Proposition~\ref{th:allocate} grows linearly with
the numerical budget $B$. Dense overlap or a wide range of
eigenvalues can make the calculation expensive.

\lead{An approximation for nonlinear predictors.}
To use Proposition~\ref{th:allocate}, we must bound the difference
between the two optimal losses for \emph{every} budget option.
Suppose each feasible prediction in either model is within $r$
of a feasible prediction in the other. If the residual norms
at the two optima are at most $L$, the triangle inequality gives
a difference of at most $\epsilon=2Lr+r^2$. It suffices to
approximate predictions approaching each optimum and bound the
limiting residual norms.

For example, compare a differentiable predictor on a parameter
ball of radius $s$ with its linear approximation at the center.
If its Jacobian varies at most $\beta$ times the parameter
distance, integration gives $r=\beta s^2/2$. The linear model
must use the same ball. A projection onto the entire linear span
may require parameters outside it. In that case we must bound
the further loss of restricting the parameters.

\lead{Examples.}
In a scene, a fixed camera projection and visibility order let
us fit colors linearly. Moving an object in front of another can
change that order. In a video, the argument applies directly to
squared error for a linear predictor on fixed features. A rule
that chooses which clips to reveal changes the features. Its
log loss still obeys~\eqref{eq:unified}. In predictive learning,
exact Gaussian matching implies passing a relaxed population
test. Changing a penalty weight alone need not make one set of
choices a subset of another.

\lead{Using bounds directly.}
If a model gives a lower and an upper risk at each budget, minimize
the two endpoints separately. Choosing a budget with the smallest
upper bound costs at most the difference of those two minima in
regret. This calculation needs no linear structure.

\partpage{Many options}{Many decisions from one set of measurements}\label{sec:menu}
Theorem~\ref{th:purchase} settles a choice between two upgrades.
What if there are three? Three separate examples for pairs of options
would allow three different sets of measurements. A decision maker
could compare the examples. We need one experiment in which the
losses of all three upgrades can vary together.

\lead{The experiment.}
Fix $k\ge2$, $h\ge1$, $M>0$. Each option $j$ retains a specified
subset of the equations. The decision maker knows all the blocks,
the squared target norm $M$, every ordered projection product
of lengths $1$ through $h$ evaluated against the target, and the
optimal losses of all refits using at most $h$ blocks. These
measurements may combine different options. We do not observe $Y$
or the signed vectors $U_i^\top Y$. The positive spectrum for
option $j$ lies in $[1-c_j,1+c_j]$, with $0<c_j<1$. Write
\[
 C_j=T_h(1/c_j),\qquad D_j=2M/(1+C_j),\qquad F_j=F(S_j).
\]
Given the measurements, select a distribution on the options.
The target is fixed before the draw. We ask for the smallest
worst-case expected excess over the best option for that target.
A uniform guarantee ranges over all admissible designs and
targets, with no cap on the ambient dimension.

\lead{Which information survives?}
For example, an evaluation service can release cross moments
and small refit scores while withholding target vectors. Theorem~\ref{th:many}
uses this full record, including mixed products between blocks.
A device retaining only one scalar $Q_h$ per option loses these
cross checks. Theorem~\ref{th:noisychoice} treats that device at
tolerance zero and at positive adversarial tolerance. Its lower
bound does not cover an arbitrary fixed rounding rule.

\lead{What needs proof.}
For equal $c_j=c$, each loss lies in an interval of length at
most $D_h$. Treating the intervals independently suggests regret
$(1-1/k)D_h$. But the losses come from the \emph{same} target.
The key question is whether all the adverse combinations are
possible. We first give a way to place the two ends of the path
from Theorem~\ref{th:cheb} at designated coordinates. Then we fit
many paths together and check every mixed measurement.

\lead{Example.}
For $h=2$, $c=1/2$ and $M=1$, three choices give worst expected
regret $1/6$. A choice made without randomization can cost $1/4$.
The same measurements allow any one of the three choices to be
the unique best one.

\clearpage
\topic{One path}{A path with prescribed endpoints}
\result{th:edge}{Lemma}{A loss depending only on the two end rows}
For each $c$ as above there are $h+1$ unit normals on $h+2$
coordinates. Normal $i$ uses only sites $i,i+1$ for $0\le i\le h$.
Their Gram matrix is $G=I-cJ$ from Theorem~\ref{th:cheb}.
If the only nonzero target rows are at the ends, with values $v,w$,
the loss for all equations on the path is
\begin{equation}\label{eq:link}
 \frac{C(\norm v^2+\norm w^2)-2\ip vw}{C+1},
 \qquad C=T_h(1/c).
\end{equation}
\lead{Proof.}
The corner submatrix of $G^{-1}$ has diagonals $a$ and
off-diagonals $b$. Both numbers are positive by the series for
$(I-cJ)^{-1}$ and connectivity. The identity $T_h(J)=$ reversal
and the bandwidth of $J$ imply $a=Cb$. Indeed
$(C-T_h(x))/(1-cx)$ is a polynomial of degree $h-1$,
so the $(0,h)$ entry of $(CI-T_h(J))G^{-1}$ vanishes.

Put $E=[e_0,e_h]$ and $t=(a+b)^{-1/2}$. Then
$G-t^2EE^\top$ is positive semidefinite of rank $h$.
Conjugating by $G^{-1/2}$ reduces this to the two eigenvalues
$a+b,a-b$ of $E^\top G^{-1}E$. Its null vector in the original
coordinates is $G^{-1}(e_0+e_h)$, strictly positive. Hence the
leading $h$ by $h$ submatrix is positive definite. Cholesky
elimination of the tridiagonal matrix has $h$ positive pivots
and a final zero. Dropping the zero column gives a lower
bidiagonal factor $H$ with $HH^\top=G-t^2EE^\top$.

Use the rows of $[t e_0\mid H\mid -t e_h]$ as normals. Their
Gram matrix is $G$, and their observations are $tv,-tw$ at
the ends and zero elsewhere. Substitution in~\eqref{eq:normal}
gives~\eqref{eq:link}.\proofdone

For equal end norms, opposite rows lose all their energy.
Identical rows save a fraction $2/(C+1)$. This sign convention
will be convenient for counting decisions.

\clearpage
\topic{Joint uncertainty}{All combinations on a fixed design}\label{sec:box}
\result{th:box}{Theorem}{Simultaneous realization of the loss intervals}
There is a fixed family of scalar equations in dimension
$d=(h+2)2^{k-1}$ and a single record of measurements such that
\begin{enumerate}
\item one real output column realizes all $2^k$ corners of
$\prod_j[M-D_j,M]$;
\item with two real columns the set of compatible loss vectors
is exactly that entire box.
\end{enumerate}
The same design and measurements work for both statements. With
one column, no finite family of scalar equations can realize an
entire nondegenerate interval at fixed singleton measurements.

\lead{Proof.}
Use the vertices $x$ of the binary $k$-cube as target coordinates.
Option $j$ pairs vertices that differ only in bit $j$.
These edges form a perfect matching. For each pair use
Lemma~\ref{th:edge} with $c_j$, going from the vertex of even
parity to the vertex of odd parity. We need $h$ interior sites per
pair. To reuse them across matchings, give every vertex its own
chain of $r=\lfloor h/2\rfloor$ new sites, extending outwards
from that vertex. A chain of length zero ends at its vertex.

\begin{itemize}
\item If $h=2r$, join the two chain tips directly.
\item If $h=2r+1$, give each even vertex one extra site.
Connect its tip to this site, then this site to the tip of its
matched odd vertex. Reuse the extra site for that same even
vertex in every matching.
\end{itemize}
For a single option the paths are disjoint and cover all $d$
sites. Thus its spectrum is the required one. In the union of
all paths, two distinct cube vertices have distance at least
$h+1$. One must traverse two private chains and either one edge
or at least two edges between tips. The assertion also holds
for $h=1$. Repeated equations can be given distinct labels.

\clearpage
\lead{Why even mixed experiments agree.}
Set all interior target rows to zero. Give every cube vertex a
row of squared norm $M/2^k$. A collection of at most $h$
equations uses at most $h$ edges of the union graph. Each
connected component therefore contains at most one cube vertex.
Different components use orthogonal coordinate spaces. On each
component the refit loss is a fixed multiple of the squared
norm of that one row, or zero if there is none. The same reasoning
applies to a product of the projections. Its matrix is block
diagonal on the components, even with repetitions or mixed
options. Its quadratic measurement consequently depends only
on those squared norms. This proves the common record assertion.

\lead{Realizing every corner.}
For $s\in\{0,1\}^k$, put
$y_x=\sqrt{M/2^k}\,(-1)^{s\cdot x}$. On every pair for option $j$
the signs disagree precisely when $s_j=1$. Adding~\eqref{eq:link}
over that matching gives $F_j=M-D_j+D_js_j$.

\lead{Filling the box.}
For arbitrary real angles $\theta_1,\ldots,\theta_k$, put
\[
 Y_x=\sqrt{M/2^k}\,(\cos(x\cdot\theta),\sin(x\cdot\theta)).
\]
The angle difference on a matched pair is $\pm\theta_j$, giving
\[
 F_j=M-\tfrac12 D_j(1+\cos\theta_j).
\]
The cosines can be set independently. Conversely the record
fixes $Q_h(S_j)$ for each option. By Theorem~\ref{th:cheb}
no compatible interval is longer than $D_j$. Its two endpoints
are already attained, so no coordinate can leave the box.

With one column, singleton losses determine the absolute inner
products with each unit normal. Each choice of signs fixes the
projection onto their span. The orthogonal complement has no
effect on any option. A finite number of signs therefore yields
only finitely many loss vectors.\proofdone

\clearpage
\topic{The optimal decision}{How much randomization saves}
\result{th:many}{Theorem}{Sharp regret for any finite number of options}
If all $c_j=c$, the optimal uniform guarantees for deterministic
and randomized decisions, respectively, are
\[
 \boxed{\quad D_h,\qquad (1-1/k)D_h.\quad}
\]
They hold even if the only measurements supplied beyond the design
and $M$ are the $k$ values of $Q_h$. The lower bounds hold with
the full record, one output column and scalar equations.

\lead{Proof.}
The upper bound uses the interval game of Section~\ref{sec:mixture}
\cite{regret}. Theorem~\ref{th:box} supplies the matching common design.
The deterministic case follows from Theorem~\ref{th:purchase}.
For the randomized bound write $[l_i,u_i]$ for the intervals
in~\eqref{eq:cheb} and $d_i=u_i-l_i$. If the decision uses
probabilities $x_i$, its expected regret for a given loss vector
$f$ equals $\max_j(\sum_i x_i f_i-f_j)$. The worst case over the
box is the largest column payoff in the matrix
\[
 A_{ij}=u_i-l_j\quad(i\ne j),\qquad A_{jj}=0.
\]
Indeed, to compare with $j$ put that loss at its lower end and
the rest at their upper ends. The decision maker minimizes.
Against any distribution $p$ on columns, playing the same
distribution on rows gives
\[
 p^\top A p=\sum_j d_j p_j(1-p_j)
 \le D_h(1-\norm p^2)\le D_h(1-1/k).
\]
Finite minimax, or duality for $\min_{x\ge0,\sum x_i=1}
\max_j(x^\top A)_j$, gives a single strategy with this guarantee.

On the design of Theorem~\ref{th:box}, make the least probable
option the only one with loss $M-D_h$. It receives probability
at most $1/k$, or zero for a deterministic decision. This proves
both lower bounds.\proofdone

One should solve the small linear program for general intervals.
Uniform sampling is optimal for the symmetric example. For
intervals with a clearly best choice it can waste the entire
advantage of having measured the losses.

\clearpage
\topic{Different costs}{Different spectra and known prices}
\result{th:prices}{Theorem}{The exact price of unequal uncertainties}
Allow each option to add a known nonnegative price to its loss.
Over all designs, prices and records with the specified $c_j$,
the sharp randomized guarantee is
\begin{equation}\label{eq:prices}
 V=\max_{p\ge0,\ \sum p_j=1}\sum_j D_j p_j(1-p_j).
\end{equation}
The unique maximizer has $p_j=(1-\lambda/D_j)_+/2$, where
$\lambda\ge0$ makes the probabilities sum to one.

\lead{Proof.}
Shift each interval by its price. The proof of
Theorem~\ref{th:many} gives the upper bound because the lengths
are at most $D_j$. To attain it take the design in
Theorem~\ref{th:box} and choose prices $D_jp_j$ for the maximizing
$p$. Mix the $k$ corners that make just option $j$ cheap with
probabilities $p_j$. Each fixed row $i$ has expected priced loss
$M+D_ip_i-D_ip_i=M$. The designated comparator has expected
priced loss $M-\sum_j p_jD_j(1-p_j)=M-V$. Using the best
comparator can only increase regret. Some single target thus
gives at least $V$ against any randomized rule.

The objective is strictly concave. Equating derivatives
$D_j(1-2p_j)$ on the positive coordinates, with the derivatives
on unused coordinates at most this common value, gives the
formula. The sum of the proposed probabilities decreases
continuously from $k/2$ to zero as $\lambda$ grows from zero
to $\max_jD_j$, strictly until it reaches zero.\proofdone

For $D_1=D_2=D$ and $D_3=D/4$ the formula gives
$\lambda=D/6$ and probabilities $(5/12,5/12,1/6)$.
These are probabilities in the \emph{adversary's} construction.
For fixed prices the linear program gives the decision rule.
The worst case over prices need not be attained at zero prices.

\clearpage
\topic{Dimension}{How many coordinates does ambiguity require?}
\result{th:dimension}{Theorem}{Dimension required by nearly extreme losses}
Suppose all $2^k$ corners of Theorem~\ref{th:box} can be
approached on one design with one common record. Precisely, for
each $s$ there is a target $Y_s$ with
$|F_j(Y_s)-(M-D_j+D_js_j)|\le\epsilon_j$ for every $j$.
No particular value of the common moments is required.
Put $\delta=\max_j (C_j+1)\epsilon_j/M$. For $\delta<1/2$ the
number of target rows obeys
\[
 d\ge 2^{k(1-H_2(\delta))},\qquad
 H_2(t)=-t\log_2 t-(1-t)\log_2(1-t)
\]
with $0\log 0=0$, regardless of the number of output columns.
At zero error the column spaces for distinct corners are
orthogonal. Thus for fixed $h$ the construction has the right
order in $k$ for exact simultaneous ambiguity.

\lead{Proof.}
Fix $j$. Write $C=C_j$, $\epsilon=\epsilon_j$, $a=1-1/C$,
$b=1+1/C$, $B=p_h(L_{S_j})$ using $c_j$, and let $P$ be its
range projection. Then $aP\le B\le bP$. The common reading
$Q$ obeys $a(M-\epsilon)\le Q\le b(M-D_j+\epsilon)$ by
the presence of both a high and a low target. Since
$b(M-D_j)=aM$, put
\[
 u=Q-aM+a\epsilon\ge0,\qquad v=aM+b\epsilon-Q\ge0 .
\]
If $\epsilon>0$, split $[a,b]$ at
$\tau=a+(b-a)u/(u+v)$. Let $R_j$ project onto eigenvalues of
$B$ in $[a,\tau]$, excluding $\tau$ only if $v=0$.

For a high target the mass outside $P$ is at most $\epsilon$.
Within $P$, the excess $\ip{Y_s}{(B-aP)Y_s}_F\le u$ bounds
the mass missed by $R_j$ by $u/(\tau-a)=C\epsilon$ if $u>0$.
If $u=0$ all positive mass lies at $a$ and is counted.
For a low target $\ip{Y_s}{(bP-B)Y_s}_F\le v$ bounds the
mass on $R_j$ by $v/(b-\tau)=C\epsilon$ if $v>0$. If $v=0$,
its positive spectral mass lies at $b$ and is excluded.
For $\epsilon=0$ the same equalities separate $a$ from $b$
exactly. Use the projector at $a$ in that case. Thus distinct
exact corners have orthogonal column spaces.
\clearpage
\lead{A trace proof for nonzero errors.}
Put $A_j=2R_j-I$ and $\rho_s=Y_sY_s^\top/M$. This is a positive
matrix of trace one. For $\sigma_j=2s_j-1$,
\[
 \lambda_{\max}\Big(\sum_j\sigma_jA_j\Big)
 \ge \tr\Big(\rho_s\sum_j\sigma_jA_j\Big)\ge k(1-2\delta).
\]
Average over uniform independent signs. For $t>0$ the last display
and the exponential series give
\[
 e^{tk(1-2\delta)}
 \le \E\tr\exp\Big(t\sum_j\sigma_jA_j\Big)
 \le d\,(\cosh t)^k.
\]
For the upper bound only words in which every letter occurs an
even number of times survive averaging. Each matrix word has
operator norm at most one and hence trace at most $d$. Replacing
every surviving trace by $d$ leaves exactly $d$ times the scalar
expectation $\E\exp(t\sum_j\sigma_j)$. Absolute convergence follows
from the norm bound $k$ on the sum. No commutativity is required.
For $0<\delta<1/2$ choose $t=\tfrac12\log((1-\delta)/\delta)$.
Taking logarithms gives $\log d\ge k\log 2\,(1-H_2(\delta))$,
as claimed.\proofdone

\lead{What the dimension result measures.}
This argument converts near equality in a polynomial estimate
into a test for each bit. The entropy cost of recovering individual
bits is classical~\cite{nayak}. Matrix series for random signs are
also well studied~\cite{tropp}. Here the tests are forced by
the geometry of the equations.

The hypothesis about all corners matters. The regret lower bound
used just $k$ of them. The theorem does not imply that achieving
sharp regret requires exponential dimension. Nor does it apply
to arbitrary shifted intervals without controlling the common
moments. The question of the smallest dimension needed for
regret alone is different.

\clearpage
\pdfbookmark[0]{Extensions and worked decisions}{extensions}
\fancyhead[L]{\small\sffamily\color{slate}Resource Allocation \enspace / \enspace Extensions}
\partpage{Choosing a shared budget}{What can different error bounds certify together?}\label{sec:joint}
A camera team can buy measurements, decoder channels or more
precision. One proposed purchase improves both tasks moderately.
Another makes the second task almost perfect. How much is lost by
having to make the same purchase for both? Subtracting unrelated
endpoints can exaggerate this loss even when every interval is sharp.

Use $m$ tasks, a positive weight vector $w$ of sum one and finitely
many configurations $s$. The nonempty menu $A$ contains those
affordable at the current total budget. Keep more expensive options
in the analysis if measurements there constrain the menu. For a
nonempty compact set of attainable risks $R_s\subset[0,1]^m$ write
\[
 z_{sv}=\min_{x\in R_s}v^\top x,\quad
 E^*=\min_{s\in A}z_{sw},\quad
 I^*=\sum_i w_i\min_{s\in A}z_{s e_i},\qquad \Gamma=E^*-I^* .
\]
Every private task receives the full budget. This is~\eqref{eq:price}
on a union of actions. At a joint winner $s$, the price splits into
\[
 \underbrace{z_{sw}-\sum_i w_i z_{s e_i}}_{\text{one fit at a fixed purchase}}
 +\underbrace{\sum_i w_i(z_{s e_i}-\min_{a\in A} z_{a e_i})}_{\text{one purchase for all tasks}} .
\]
The second term can be positive even when every task has its own decoder.

\lead{Evidence.}
A report is $L_{sv}\le z_{sv}\le U_{sv}$ at a probability vector $v$.
Use a finite common list including $w,e_1,\ldots,e_m$, filling gaps
with $[0,1]$. A directed edge $s\to t$ promises that each $x\in R_s$
has some $y\in R_t$ with $y\le c(x+\delta_{st})$, where
$c_i(u)=\min(1,u_i)$ and $\delta_{st}\ge0$. Free disposal of extra
resources gives a zero edge toward the larger budget. We allow closures.
Zero edges and only $w,e_i$ recover the nested setting of
Theorem~\ref{th:coexist}.
The next results are sharp over all such risk sets. Section~\ref{sec:machine}
will instead optimize within one specified family of predictors.

\clearpage
\topic{From models to reports}{Which quantities can be combined?}
Put every report on the same population, loss scale and action class.
For a gain $g$ relative to unit baseline, bounds $l\le g\le u$ give
$[1-u,1-l]$. A relaxation supplies the left endpoint. A feasible
predictor supplies the right. In particular one cannot average private
gains to obtain a feasible joint gain.

\lead{Observation and routing.}
For polynomial Gaussian targets the weighted tensor optimum of
T1~\cite{taskone} gives a report at each weighting, and the
observation curves of T2~\cite{tasktwo} give block values. If the
readout is restricted, unrestricted conditioning only bounds its
gain from above. At the same observation budget, the two-route bound
of T3~\cite{taskthree} and the coefficient grid of T4~\cite{taskfour}
further limit a designated output. Intersect valid gain intervals
by taking the largest lower and smallest upper endpoint. A construction
using one resource twice does not supply a lower endpoint.
Unit risk here bounds the \emph{expected} loss. For squared error
we may discard risks above one when any subset of heads can freely
be replaced by zero predictors of unit risk. This replacement
dominates the discarded vector and preserves transfer promises.

\lead{Changing a law.}
The resampling argument of T5~\cite{taskfive} supplies an edge.
Suppose the code has law $\mu$, and every such law admits a coupling
to an allowed new law with mean cost at most $\eta$ for
$\min(1,\mathrm{dist}(z,z'))$. On standard Borel spaces sample $z'$
conditional on $z$ alone. If conditional task losses change pointwise
by at most $a_i$ times this cost, integration gives $\delta_i=a_i\eta$.
This requires admissible resampling, unchanged heads and enough budget.
On finite code spaces a coupling is a nonnegative matrix with the
two specified margins. An average validation guarantee for one fixed
encoder gives no edge for all actions. For statistical reports the
claims hold on the event that all used bounds hold simultaneously.

\clearpage
\topic{Compatible reports}{A test that keeps a common set of decisions}
For floors $f$ let $K_s(f)$ consist of all $x\in[0,1]^m$ satisfying
\[
 v^\top c(x+\delta(P))\ge f_{tv}
 \quad\text{for each path }P:s\longrightarrow t\text{ and each }v .
\]
Here $\delta(P)$ adds the edge vectors. Include the empty path at $s$.
Deleting a cycle only decreases the left side, so simple paths suffice.

\result{th:transfer}{Theorem}{Exact completion of weighted reports}
The reports are feasible exactly when every $K_s(L)$ is nonempty
and $\min_{K_s(L)} v^\top x\le U_{sv}$ for every pair. In that case
these sets attain all the smallest possible $z_{sv}$ simultaneously.
The set of all attainable tables is the projection of the polytope
\begin{equation}\label{eq:completion}
 L\le z\le U,\qquad x_{sv}\in K_s(z),\qquad v^\top x_{sv}=z_{sv}
 \quad\text{for every }s,v .
\end{equation}

\lead{Proof.}
Following any path from $x$ produces a terminal risk at most
$c(x+\delta(P))$ by monotonicity and nonnegative costs. Thus any
realization lies inside $K_s(L)$ and indeed inside $K_s(z)$.
Compactness supplies the witnesses $x_{sv}$. Conversely, if
$x\in K_s(f)$ then $c(x+\delta_{st})\in K_t(f)$ by prepending the edge.
Hence these sets themselves satisfy all transfers. The empty path
enforces every floor. With $f=L$ the upper tests finish the first
claim. With $f=z$ the witnesses give equality for every recorded
minimum. These abstract risk vectors can be actions predicting
$\sqrt{x_i}$ against task target zero under squared loss.
The constraints are polyhedral by the next display.\proofdone

A separate witness for each weight is essential. If the only
actions are $(0,1)$ and $(1,0)$, the two private optima are zero
but neither action has zero average. The theorem keeps a common
set, without insisting that different objectives pick the same action.

\clearpage
\topic{Cost of the test}{When can paths be compressed?}
For $J\subseteq\{1,\ldots,m\}$ put $v_J=(v_i\ind_{i\in J})_i$.
Let $d_{v_J}(s,t)$ be shortest path cost for edge lengths
$v_J^\top\delta$. For reachable pairs the linear tests are exactly
\begin{equation}\label{eq:shortest}
 v_J^\top x\ge f_{tv}-v(J^c)-d_{v_J}(s,t) \quad\text{for all }J .
\end{equation}
Indeed each coordinate may choose between its value and one.
Minimize over those choices and then over paths. Dropping a
coordinate before computing the shortest path can change the path.

\result{th:pathcost}{Proposition}{Tractable transfers and a hard case}
For rational data the test has polynomial size for fixed $m$, or
for arbitrary $m$ when $\delta_e=\lambda_e a$ for a fixed $a\ge0$
and $\lambda_e\ge0$. For general costs computing the largest
possible terminal joint error is NP-hard, even on a layered graph.

\lead{Proof.}
For fixed $m$ use~\eqref{eq:shortest}. For proportional costs one
shortest path of length $d$ in the $\lambda$ metric minimizes every
coordinate. For each witness and reachable node use variables
$0\le y\le\mathbf1$, $y\le x+da$, and require $v^\top y\ge f_{tv}$
for all $v$. These tests are equivalent by taking the largest $y$.

For the last claim use the minimum-color path idea~\cite{colorpath}.
Given $m$ sets covering a universe, advance one layer per element,
with a parallel edge of cost $e_i$ for each set containing it.
Require source optimum zero under uniform $w$, forcing the zero vector.
The terminal optimum is at most the fewest distinct sets on a path
divided by $m$. Equality follows by using all capped prefix costs as
the risk set at each layer. A path selects a cover, and a minimum
cover allows such a path using only its sets. This reduces Set Cover
to computing that endpoint.\proofdone

\clearpage
\topic{The sharing interval}{The largest price at a fixed error}
Assume consistency. Write $a,b$ for the smallest and largest possible
$E^*$. Compute $a$ using $K_s(L)$ and $b$ by maximizing $t$ in
\eqref{eq:completion} subject to $z_{sw}\ge t$ throughout $A$. Write
$r_i=\min_{s\in A}\min_{K_s(L)} x_i$ and $[u]_a^b=\min(b,\max(a,u))$.

\result{th:pooled}{Theorem}{Sharp sharing price at every common error}
For every $a\le t\le b$ the largest $\Gamma$ at $E^*=t$ is
\begin{equation}\label{eq:frontier}
 H(t)=t-\sum_i \max\{w_i r_i,\,w_i+t-1\}.
\end{equation}
Its global maximum occurs at
$t_*=[1-\max_i w_i(1-r_i)]_a^b$. The smallest price at $t$ is the
least of $|A|$ linear program values. Every intermediate price occurs.

\lead{Proof.}
Add a floor $t$ at every menu node for weight $w$, retaining the
original floors everywhere. This is consistent since a table at
$b$ satisfies the floors and all upper reports. At a menu node the
new maximal set is exactly $K_s(L)\cap\{w^\top x\ge t\}$. The empty
path requires this cut and all transfers only increase the capped
upper vector. Outside the menu use the full propagated floors.
The new sets attain $t$ since one old menu minimizer has cost $a$
and can be moved continuously toward $\mathbf1$. The sets are
upward closed in the cube. At a node attaining $r_i$ we can raise
all other coordinates to one, then raise $x_i$ just enough to meet
the cut. Conversely $w_i x_i\ge w_i+t-1$ is necessary. This gives
all private minima in one realization. The slope of $H$ starts
at one and loses one at each threshold $1-w_i(1-r_i)$, counting
ties. Clipping the first threshold therefore suffices.\par

\clearpage
\lead{Lower endpoint and intermediate values.}
For each candidate winner $s\in A$ impose $z_{sw}=t$,
$z_{jw}\ge t$ for $j\in A$ in~\eqref{eq:completion}. Minimize
$t-\sum_i w_i u_i$ with $0\le u_i\le z_{j e_i}$ for every $j\in A$,
discarding infeasible choices. Positivity forces the correct private
minima. Allow $t$ to vary for the unconditional minimum.
To fill the interval at fixed $t$, take a minimizing table and a
winning node in it. The maximal sets with the added floors contain
its risk sets, so that same node still wins at $t$. Interpolate
the two feasible lifted points. The winner stays at $t$ and the
private minima vary continuously. Without fixing $t$, continuity
on the entire convex polytope gives the same conclusion.\proofdone

\result{th:policy}{Corollary}{An optimal decision with uncertain reports}
Let $P=\{h:Dh\le g\}$ be the nonempty bounded polytope
\eqref{eq:completion}, with equalities written twice, and let
$c_s^\top h=z_{sw}$. A minimax expected regret distribution on
purchases is obtained by minimizing $R$ with $\pi\in\Delta_A$ and
\[
 D^\top y_j=\sum_{s\in A}\pi_s c_s-c_j,\qquad
 y_j\ge0,\qquad g^\top y_j\le R\quad(j\in A).
\]
For deterministic choice solve with each point mass and take the best.

\lead{Proof.}
For fixed probabilities the worst expected regret equals the
largest over $j$ of $\max_{h\in P}(\sum_s\pi_s c_s-c_j)^\top h$.
Linear programming duality gives the displayed constraints, with
attainment. Every feasible adversarial table corresponds to real
risk sets by Theorem~\ref{th:transfer}. The table is chosen before
the draw, and the selected configuration is optimally refitted.
A learning algorithm that misses this fit incurs its own excess
risk as in Proposition~\ref{th:account}.\proofdone

\clearpage
\topic{Two purchases}{How much is an imitation guarantee worth?}
Take equal weights on two tasks. Purchase $A_1$ has joint optimum
$4/5$. Purchase $A_2$ has a reported joint optimum in $[3/5,1]$.
No private measurements are available. Suppose $A_2$ can imitate
$A_1$ at cost $(1/20,1/20)$. For example a law change may be known
to move both expected losses by at most $1/20$.

The second optimum lies in $[3/5,17/20]$. Every value $u$ there
occurs with singleton risks $(4/5,4/5)$ and $(u,u)$, so the lower
sharing price is zero throughout $[3/5,4/5]$. In another realization
take all vectors of mean at least $4/5$ at the first purchase and
of mean at least $3/5$ at the second. The transfer holds, and
each task can attain $1/5$ privately. Thus
\[
 E^*\in[3/5,4/5],\qquad I^*\in[1/5,4/5],\qquad
 0\le\Gamma\le 2/5.
\]
Here $H(t)=1-t$ on the feasible interval. Even subtracting the
\emph{sharp} marginal endpoints gives $4/5-1/5=3/5$, too large.
Using only the original private reports would give $4/5$.

\lead{The decision.}
Buying the first option with probability $p$ exposes the buyer to
the larger of $p/5$ and $(1-p)/20$. Always taking the second gives
worst regret $1/20$, while $p=1/5$ gives $1/25$. Without the transfer
edge the second exposure rises to $(1-p)/5$, by taking
$u=1$. The optimal probability becomes $1/2$ and regret becomes
$1/10$. This is the value of learning a relation between purchases
without improving either original measurement.

\aside{These decisions only need a table of bounds. The next question
is whether a single specified model can deliver sharp values for such
a table, including the joint column.}

\partpage{One realizable model}{Paying for measurements, channels and a code law}\label{sec:machine}
A system has a single linear sensor with at most $K$ real readings
of independent standard Gaussian blocks. It may mix the blocks
arbitrarily. One group of heads predicts centered unit-variance
polynomials of the first blocks by unrestricted measurable functions
of the readings. Each polynomial uses just one block. Call these the
polynomial heads. A second head predicts a vector of bilinear
functions of two further blocks $x,y\in\R^d$. Its delivered map must
itself be bilinear in $x,y$ and meet a channel and coefficient
constraint specified below. The loss is mean squared error per
output. Every target coordinate has unit variance.

\lead{A common delivery decision.}
An independent finite context $h$ of known law $\nu$ is seen by a
stochastic controller. It draws a code $z$ from a finite alphabet.
Its joint plan $Q(h,z)$ must have row sums $\nu$ and obey linear
restrictions on the code marginal. For example, one can pay to relax
exact balance. Conditional on $(h,z)$, a head of group $j$ delivers
its prediction with probability $g_j(h,z)\in[0,1]$ and returns zero
otherwise. Here $j=H$ for all polynomial heads and $j=W$ for the
bilinear head. The delivery coins are independent of the Gaussian
data. The sensor and heads are chosen before the context and fixed
across codes. Thus a raw gain $G$ becomes
\[
 \theta_j(Q)G,\qquad
 \theta_j(Q)=\sum_{h,z}Q(h,z)g_j(h,z).
\]
This multiplies the value of a reading by a decision about the
distribution. The code carries no extra observation of the targets.
Free muting lets us use $0\le G\le1$ for each task.
Moving the code by a coupling of its marginal changes each gain by
at most the probability of a change, exactly the setting of the
resampling argument above. The calculation below uses the full plan
rather than just that bound.

\clearpage
\topic{Shared readings}{The dimension a bilinear output really consumes}
Fix a list of bilinear forms before delivery $x^\top B_j y$.
Define $X$ as the span of all columns of the $B_j$, $Y$ as the span
of all columns of their transposes, and $r=\dim X+\dim Y$.

\result{th:debit}{Lemma}{An exact charge against a mixed sensor}
The list factors measurably through a linear sensor exactly when
its row space contains the pure subspace $X\oplus Y$ in the two
designated blocks. The other heads can do no better than with
$K-r$ clean readings of the polynomial blocks. Both allowances
can be attained together.

\lead{Proof.}
Translate the Gaussian input by a fixed kernel vector of the
sensor. The law after translation is equivalent to the original
one, so each form agrees almost surely with its translate. The
difference is a polynomial, hence vanishes identically. Writing
$u,v$ for the two translated components gives
\[
 u^\top B_j y+x^\top B_j v+u^\top B_jv=0
 \qquad\text{for every }x,y,j.
\]
Thus $u\perp X,v\perp Y$. Take orthogonal complements to get the
row-space containment. Conversely the projections onto $X,Y$
determine the forms. This counts directions in the final maps,
even if internal terms cancel.

Complete an orthonormal basis of the pure subspace within the sensor
row space. The remaining at most $K-r$ rows project to at most that
many forms on the polynomial blocks. Given these clean forms, one
can simulate the original readings by drawing independent $x,y$.
Conditional expectation given the clean forms therefore matches
or improves each polynomial risk. Conversely concatenate any such
clean readings with bases of $X,Y$. The forms and the clean
decoders now work on one sensor.\proofdone

\aside{The channel restriction below is on the final coefficient
array. If internal factors must themselves pass through the sensor,
the lower bound still holds and the explicit constructions use only
the purchased coordinates.}

\clearpage
\topic{Observation curves}{Computing the polynomial part}
At weights $v$, let $F_b(k)$ be the maximum raw weighted gain of
the polynomial tasks on block $b$ with $k$ clean readings. Include
their original weights without renormalizing. Write $F(k)$ for the
joint polynomial gain with at most $k$ readings.

\result{th:clean}{Lemma}{Allocation after the dimension charge}
For these blocks $F(k)=\max_{\sum k_b\le k}\sum_b F_b(k_b)$ with
integer ranks. This is the block allocation rule of T1~\cite{taskone}.

\lead{Proof.}
Identify each degree of a polynomial with its tensor $T$ in the
orthonormal Hermite basis, using normalized symmetric sums of words
of each multiplicity. The generating function
$\exp(t^\top Z-\|t\|^2/2)$ transforms by rotating $t$ with $Z$.
In a basis adapted to the observed space, conditioning deletes just
the terms using a hidden coordinate by independence and centering.
The gain for this degree is therefore $\ip{T}{X^{\otimes j}T}$
for degree $j$ and the block compression $X$ of the sensor projector.
The compressions are positive contractions with total trace at most $k$.

Within one block choose two fractional eigenvalues. At fixed sum
$2t$ vary their plane over the disk
$tI+uZ+v'S$, where $Z=\diag(1,-1)$, $S$ swaps coordinates and
$u^2+(v')^2\le\min(t,1-t)^2$. For each ordered pair of differentiated
slots apply $X^{1/2}$ on the other slots and fix their indices.
Each symmetric plane slice $B$ contributes
$\tr(BZBZ)+\tr(BSBS)=(\tr B)^2$ to the Laplacian. Thus the gain
has a boundary value at least as large, by the maximum principle.
There one eigenvalue becomes integral. For fractions in different
blocks exchange mass along the feasible interval. Each gain is
convex in a single eigenvalue by its expansion in powers with
squared coefficients. An endpoint suffices. Repeat, rounding any
last fraction up. The integer budget is respected, and direct sums
give the converse.\proofdone

\clearpage
\topic{An explicit block}{An observation curve with a shared central coordinate}
Here is a concrete instance of the separated-count tensors in
T2~\cite{tasktwo}. For standard normal coordinates use
$h_2(u)=(u^2-1)/\sqrt2$, $h_3(u)=(u^3-3u)/\sqrt6$ and
\[
 f=\sqrt p\, h_3(Z_0)+\sqrt{1-p}\sum_{i=1}^l
             \sqrt{\lambda_i}\, Z_0 h_2(Z_i),
 \qquad \lambda_1\ge\cdots\ge\lambda_l\ge0,\quad \sum_i\lambda_i=1 .
\]
Write $u=(1-p)\lambda_1$. We give a short certificate directly
on contractions, under the sufficient condition
$2u+2\sqrt{3pu}\le p$ with $0<p\le1$.

\result{th:cubic}{Lemma}{A linear bound tight at every integer rank}
For $k=1,\ldots,l+1$ the optimal gain of $f$ is
$p+(1-p)\sum_{i<k}\lambda_i$ with the sum starting at $i=1$.
At zero readings the gain is zero.

\lead{Proof.}
Let $X=\left(\begin{smallmatrix}a&b^\top\\ b&C\end{smallmatrix}\right)$
be a positive contraction, $D_0=\diag(\sqrt{\lambda_i})$.
Expand the three placements of the central letter in the tail
tensor. Matching placements, unequal placements and the cross
term with the pure center give the gain
\[
 p a^3+(1-p)\left(a\sum_{ij}\sqrt{\lambda_i\lambda_j}\,C_{ij}^2+
 2b^\top D_0 C D_0 b\right)+2\sqrt{3p(1-p)}\,a b^\top D_0 b .
\]
By the arithmetic-geometric mean inequality and $C^2\preceq C$
the sum is at most $\sum_i\lambda_i C_{ii}$.
Since $X^2\preceq X$, $\|b\|^2\le a(1-a)$. The two terms using $b$
cost at most $p a(1-a)\le p(a-a^3)$. Hence the gain is at most
$p a+(1-p)\sum_i\lambda_i C_{ii}$. At trace $k$ the largest
coefficients come first, with the center largest. Observing those
coordinates attains the bound by direct conditioning.\proofdone

\clearpage
\topic{Channels and precision}{What the bilinear head can buy}
Let $D=2^n$ with $n\ge1$, $d=D^2$, and take digits in $\mathbb F_2^n$.
For output indices $i=(t,\alpha)$ and $j=(s,\beta)$ the target is
the Walsh array of T3 and T4~\cite{taskthree,taskfour},
\[
 U_{ij}(x,y)=D^{-1}\sum_{u,c}
 (-1)^{c\cdot\beta+u\cdot\alpha}x_{s+c,u}y_{c,t+u}.
\]
The $d^2$ coefficient matrices form an orthonormal basis in Frobenius
norm. Distinct shifts have disjoint support and fixed shifts give
all Walsh characters. Each matrix is an orthogonal matrix divided
by $D$. Frobenius distance squared equals prediction risk by independence.

Allow any reassignment of targets to output indices. A predictor at
$(i,j)$ has coefficient matrix
\[
 B_{ij}=\sum_{\ell=1}^{m_0}a_{\ell ij} M_\ell+
 \sum_{\ell=1}^{v_0} f_{\ell j} g_{\ell i}^{\top},
 \qquad m_0+v_0\le W.
\]
All its entries must lie in $2^{-b}\mathbb Z$, without modular wrapping.
The grid applies to the final coefficients. We also require the
dimension charge of Lemma~\ref{th:debit} to be at most $r\le2d$.

\result{th:rectangle}{Theorem}{Exact gain for square channel budgets}
Write $M(r,W)=\min\{\lfloor r^2/4\rfloor/d^2,W/d\}$.
The optimal raw mean gain $G(r,W,b)$ is zero for $b<n$. For $b\ge n$,
\[
 M(r,\lfloor\sqrt W\rfloor^2)\le G(r,W,b)\le M(r,W).
\]
Both bounds coincide at every square width.

\lead{Proof.}
If $b<n$, zero is a nearest grid point to each target coefficient.
For charge dimensions $a,c'$ all matrices lie in a space of
dimension $ac'$. Summing projections of the orthonormal basis
gives total retained energy at most $ac'\le\lfloor r^2/4\rfloor$.

\clearpage
\lead{The channel bound.}
Fix $j$. Project matrices onto those with columns in
$V=\mathrm{span}\{f_{\ell j}\}$. Each target has squared projection
$\dim(V)/d$. In the orthogonal complement the first route spans
at most $m_0$ dimensions, and the second vanishes. By Bessel's
inequality the $d$ distinct targets on this line have total
projected energy at most $v_0+m_0$ in the combined space, even if
the routes cancel. Average over lines to get $W/d$.

\lead{Attainment.}
Take $p=\min(D,\lfloor\sqrt W\rfloor)$ and $r'=\min(r,2pD)$.
Read $\lfloor r'/2\rfloor$ coordinates of $x$ in at most $p$ groups
indexed by $u$, and $\lceil r'/2\rceil$ of $y$ in at most $p$ groups
indexed by $c$. Zero the rest. Each pair $(u,c)$ uses one channel
of the second route, since the signed $x$ factor uses $j$ and the
signed $y$ factor uses $i$. This is the orthogonal projection of
every target onto the purchased rectangle. Its gain is
$\lfloor (r')^2/4\rfloor/d^2=M(r,p^2)$, and the grid is respected.
\proofdone

\lead{What to do between squares.}
For counts $a_u,c_j$ between zero and $D$ on the two sides, with
total at most $r$, one may keep the $W$ largest products $a_u c_j$.
Their sum divided by $d^2$ is feasible by the same channel construction.
In particular filling groups one at a time until the two sides
have sizes $\lfloor r/2\rfloor,\lceil r/2\rceil$ can improve the
lower bound. For $r=2d$ it attains the upper bound at every width.
The width proof uses the unwrapped matrix. It need not apply to
a coefficient array obtained by reducing a different lift.

\clearpage
\topic{One optimizer}{Combining the five inputs in a single purchase}
At configuration $s$ let $K,W,b$ and the nonempty polytope
$\mathcal Q_s$ of delivery plans be specified. Write $v_W$ for the
weight of the bilinear task. Use $F$ at weights $v$ and saturate it
at the dimension of the polynomial input.

\result{th:buyall}{Theorem}{Optimal shared and private purchases}
For square widths the exact table entry is
\begin{equation}\label{eq:purchaseall}
 z_{sv}=1-\max_{0\le r\le\min(K,2d)}
 \max_{Q\in\mathcal Q_s}
 \big\{\theta_H(Q)F(K-r)+\theta_W(Q)v_W G(r,W,b)\big\},
\end{equation}
with integer $r$. Given exact block tables, this is computable
by rank allocation and linear programming. Running it at $w$ and
each $e_i$ yields both $E^*$ and $\Gamma$ with attaining decisions
when block optimizers are available.

\lead{Proof.}
Any feasible map has a dimension charge $r$. Lemmas~\ref{th:debit}
and~\ref{th:clean} bound its other gains by $F(K-r)$.
Theorem~\ref{th:rectangle} bounds the remaining gain. The two
delivery factors are nonnegative and come from the same plan.
Conversely, concatenate the corresponding clean and rectangular
readings and use one maximizing plan. Unused readings cost no gain.
Taking the best affordable configuration for each objective proves
the claim. In particular the formula never assigns a private
purchase to a shared predictor.\proofdone

\lead{Algorithm.}
Start $D_0(k)=0$. For block $j$ set
$D_j(k)=\max_{0\le l\le k}\{D_{j-1}(k-l)+F_j(l)\}$ over valid ranks.
Induction on the last block proves the recursion. Save maximizing
ranks and the winning configuration, charge and plan. For $J$ blocks
and largest reading count $K_0$, each weight takes $O(J(K_0+1)^2)$
arithmetic operations for the common table and at most
$1+\min(K,2d)$ plan programs per configuration. This counts explicit
tables and menus. It does not assert efficient solution of unknown
block curves or search over an implicitly specified menu.

\clearpage
\topic{Imperfect inputs}{How much accuracy does the purchase require?}
Use lower and upper gain tables throughout the recursion and
\eqref{eq:purchaseall}. Every operation is monotone. For example,
combine Lemma~\ref{th:cubic} with the two sides of
Theorem~\ref{th:rectangle} when the available width is not square.
Reverse the gain endpoints to get reports in Section~\ref{sec:joint}.
A feasible lower gain can be deployed directly. A numerical lower
bound without a construction need not specify the predictor.

\result{th:resolution}{Corollary}{A certificate for the selected budget}
For weight $v$, suppose the width of each weighted block gain
interval at every rank is at most $\epsilon_j(v)$. Put
\[
 \eta_v=\max_{s\in A}\max_{Q\in\mathcal Q_s}
 \left\{\theta_H(Q)\sum_j\epsilon_j(v)+
 \theta_W(Q)v_W\Delta_s\right\},
\]
where $\Delta_s$ bounds the bilinear gain width uniformly in $r$.
Then the error of the best purchase lies in an interval of width
at most $\eta_w$. The sharing interval has width at most
$\eta_w+\sum_i w_i\eta_{e_i}$. Maximizing certified achievable gain
has regret at most $\eta_w$ even before optimal refitting if the
certificates include implementations.

\lead{Proof.}
For the same ranks and the same plan the upper objective exceeds
the lower by at most the displayed quantity. Evaluate the lower
objective at a maximizer of the upper, including its choice of
purchase. This bounds the difference of maxima. Apply the same
argument at the private weights and subtract. A deployed winner
of the lower program earns at least that lower maximum.\proofdone

For $b\ge n$ one may take
$\Delta_s=\min(1,(W-\lfloor\sqrt W\rfloor^2)/d)$ and otherwise zero.
The exact compatible interval of Theorem~\ref{th:pooled} may
further reduce the bound. Exactness for a particular sensor family
requires more than consistency of its reports.

\clearpage
\topic{A numerical purchase}{Twelve units, two heads and three competing upgrades}\label{sec:twelve}
Use the cubic block with $p=9/10$, two equal tail weights and task
weight $2/5$. Its raw gains are $0,9/10,19/20,1$. Use $D=2$ and
weight $3/5$ for the Walsh head. There is one context. Let $q$ be
the probability of code one. The two delivery factors are
$1-q/2$ and $(1+q)/2$. An extra unit $f=1$ buys flexibility in $q$.
The price rule is
\[
 K+l+b+f\le12,\quad W=l^2,\quad l\in\{1,2\},\quad
 b,f\in\{0,1\},\quad |q-1/2|\le f/4.
\]
Take the largest affordable $K$. At $b=0$ the best joint gain is
$7/20$. At $b=1$ the four choices give
\begin{center}
\begin{tabular}{rrrrrrr}\toprule
$K$ & $W$ & $f$ & $q$ & Walsh readings & cubic readings & joint gain\\
\midrule
10 & 1 & 0 & $1/2$ & 4 & 3 & $33/80$\\
9  & 1 & 1 & $1/4$ & 4 & 3 & $71/160$\\
9  & 4 & 0 & $1/2$ & 8 & 1 & $18/25$\\
8  & 4 & 1 & $3/4$ & 7 & 1 & $99/160$\\
\bottomrule\end{tabular}
\end{center}
For example the third row delivers $3/4$ of
$(2/5)(9/10)+3/5$. Each head alone can reach $7/8$ by buying
flexibility, but they prefer opposite laws. Thus
\[
 \boxed{E^*=7/25,\qquad I^*=1/8,\qquad\Gamma=31/200.}
\]
At the winning configuration either head in isolation can attain
$3/4$ gain. The cost of one fit there is $3/100$, and the cost of
one purchase is $1/8$. Restricting the budget search
to private winners would exclude the unique best purchase.

\lead{A check using only reports.}
From the flexible to the balanced law at fixed hardware the two
risk coordinates can each rise by at most $1/8$. Indeed moving
probability $1/4$ between codes changes either delivery rate by
$1/8$. The return edge is free. Both private gains change by
exactly $1/8$ at $K=8,W=4,b=1$. If the budgets differ, the
hardware comparison must also hold before using such an edge.

\partpage{Finite training}{What can be bought in a finite number of updates?}\label{sec:train}
Two tasks may read the same signal in different coordinates. Counting
their nominal inputs twice can then make a good purchase look impossible.
For example, let $Z$ be equally likely to be $-1$ or $1$, and set
$x=Z$, $y=1+Z$, and $H=Z$. One reading of $x$ determines both
$xy$ and $H$. The translation argument in Lemma~\ref{th:debit}
fails on this support. Even with a positive density, a reading
reserved for one task can carry information about another.

We therefore use the information in the actual readings, and charge
for learning to exploit it. We give two answers.
\begin{itemize}
\item For finite training states we can include nonlinear updates,
shared memory, rounding, noisy examples and stopping. Dynamic
programming computes the exact optimum when the model is known.
Uncertainty about a single model must be shared by all purchases.
\item For a population regression problem we can eliminate the
training states altogether. One update adjusts the predictions
along one chosen direction. We solve for the best directions and
their order, even when the targets and readings have an arbitrary
joint distribution with finite second moments.
\end{itemize}
In both cases a configuration specifies the measurements, the
allowed predictor and the training protocol. Write $A(K,W,B,T)$
for the affordable menu, allowing at most $K$ readings, width $W$,
the stated precision budget $B$ and $T$ training steps. A separate
total price may further restrict it. Each private task may spend
the same full budget. Each $z_{sv}$ in Section~\ref{sec:joint}
now minimizes \emph{terminal} expected loss over allowed training
policies at $s$. This defines $E^*(K,W,B,T)$ and $\Gamma(K,W,B,T)$.
Changing what one step or one bit buys changes the feasible set.

\clearpage
\topic{An observable state}{A finite training problem with correlated observations}
At each configuration let $h$ record the observable training state.
It can include the paid memory, examples seen so far if permitted,
and the model and optimizer states. A transition from $h$ under
action $a$ has law $P_s(h'|h,a)$. Time and remaining resources may
be part of $h$. Losses $\ell_{si}(h)\in[0,1]$ are conditional
expected test losses upon stopping. The state must suffice for
these laws under every allowed history. Raw hidden labels cannot
be used to choose actions. A finite history tree works when full
history is allowed. A memory limit on the learner must also apply
to the choice of actions. We require that all state-based rules
in the indicated action lists are legal.

\result{th:reachable}{Theorem}{Computing the finite training table}
From a known initial state and finite lists, start with
$V_0(h)=v^\top\ell_s(h)$ and iterate
\[
 V_{j+1}(h)=\min\left\{v^\top\ell_s(h),\
           \min_a\sum_{h'}P_s(h'|h,a)V_j(h')\right\}.
\]
Then $z_{sv}=V_{T_s}(h_{\rm init})$ where $T_s\le T$ is paid for
at $s$. The recurrence at $w$ and the $m$ private weights solves
both objectives. For stationary lists the work per configuration
is linear in $(m+1)(T_s+1)$ times the number of listed states and
transition entries, after terminal costs have been formed.

\lead{Proof.}
Condition on the first decision. By sufficiency each successor
admits its own minimizing continuation with the indicated time
left. A mixture cannot improve on the least conditional mean.
Induction gives the recurrence and saving an attaining action
gives a policy. Minimize over the same menu separately for each
objective. A scan of the lists at each step gives the cost.\proofdone

This is Bellman's principle. Dependence of exam questions, labels
and training examples enters the conditional laws. The size of
the observable state may be exponential.

\clearpage
\topic{One uncertain model}{Keeping the same training process in both optima}
Suppose a parameter $\xi$ in a known compact set specifies all
transitions and losses, with common actions, state labels and initial
states. A value at $\xi$ describes the best policy for that model.
It is a benchmark for a buyer who may not know $\xi$.

\result{th:samenature}{Theorem}{Sharp envelopes from finite model covers}
Cover the set by cells with feasible representatives. In each
cell assume all terminal losses differ from the representative's
by at most $\epsilon\in[0,1]$ and all one-step laws at equal
states and actions differ by at most $\delta$ in total variation.
Put $d=1-(1-\epsilon)(1-\delta)^T$. From the representative values
of Theorem~\ref{th:reachable}, take the minimum and maximum for
each of $E^*$ and $\Gamma$. The true minima lie between these
respective minima and their downward corrections $d,2d$.
The true maxima lie between the sampled maxima and their upward
corrections $d,2d$. With effective covers of vanishing $d$, these
are arbitrarily tight computable bounds.

\lead{Proof.}
Use the same policy and random seeds on both models, padding
stopped paths by identity transitions. Whenever states agree,
couple the successors using their common mass, at least $1-\delta$.
The paths agree throughout with probability at least $(1-\delta)^T$.
Their terminal losses then differ by at most $\epsilon$ and
otherwise by at most one. This proves the bound $d$ for any
fixed policy, hence also for the infimum over policies and
configurations. The weighted private baseline changes by at most
$d$, so its difference from the shared value changes by at most
$2d$. Taking extrema proves the claim, with the other side of each
bound supplied by actual representatives.\proofdone

Use infima and suprema in the absence of continuity. A finite list
is exact with singleton cells. The path bound $d$ itself is attained
when one chain stays safe with loss zero and the other escapes with
probability $\delta$ per step to loss one, with loss $\epsilon$ if
still safe. No sharpness of the factor two is needed.

\clearpage
\topic{Buying under uncertainty}{When the best policy cannot be chosen separately in each world}
Suppose a trainer must commit before learning the model. It may
still respond to its observed training state. Enumerate legal
deterministic strategies $p$, each consisting of a purchase and
a complete time-dependent policy. At representative $j$ write
$L_{jp}$ for its expected weighted loss, computed by the fixed
policy recursion. The ex ante lottery is assumed available and
independent of the model.

\result{th:commit}{Corollary}{A purchase and training policy with certified regret}
Let $e_j=\min_p L_{jp}$. The program
\[
 \min R,\qquad \pi\in\Delta,\qquad
 \sum_p\pi_p L_{jp}-e_j\le R\quad\text{for each }j
\]
computes the exact randomized regret on the representatives.
For the original model set its value is a lower bound and the
returned policy has worst regret at most $R+2d$ under the
hypotheses of Theorem~\ref{th:samenature}.

\lead{Proof.}
On the finite list these are precisely the regret constraints.
Pre-sampling the policy's random choices yields a lottery over
deterministic policies, since each time-state pair is visited at
most once. Both the value of a fixed lottery and the comparator
move by at most $d$ within a cell. Representative models belong
to the original set.\proofdone

\lead{Why the distinction matters.}
For a hidden fair choice of one of two models let the only terminal
decisions have losses $(0,1)$ in one and $(1,0)$ in the other.
If the training state reveals nothing, both model-specific optima
are zero but minimax regret is $1/2$. One paid observation revealing
the model makes regret zero if the result can be retained.
Corollary~\ref{th:policy} instead allows optimal refitting after
purchase. Its decision set can therefore be too generous here.

For example, the intervals from the preceding theorem may be
recorded for each node and weight and combined with established
transfer edges in Theorem~\ref{th:pooled}. This is an outer bound.
A table of intervals need not remember the common parameter $\xi$.

\clearpage
\partpage{Rotating updates}{One shared direction per training step}\label{sec:rotate}
Let $S$ be the purchased observation. All tasks are on the same
probability space, with vector targets $Y_i$ normalized by
$\E\|Y_i\|^2=1$. A finite-dimensional feature space
$\mathcal H\subset L^2(S)$ has an orthonormal basis $\phi$ of
size $p$. Orthonormalization uses the actual second moments,
discarding null directions. It does not make the features independent.
We may take all functions on a finite observation alphabet.

Define $A_i=\E[\phi Y_i^\top]$ and initialize the predicted
coefficients $C_i=0$. One step chooses a unit vector $u$ and
uses a fixed $0<q<1$ to update all heads by
\begin{equation}\label{eq:rotate}
 C_i\gets C_i+(1-q)uu^\top(A_i-C_i).
\end{equation}
The union of the chosen directions must span at most $W$ dimensions.
The deployed prediction is $C_i^\top\phi$. Thus width counts
shared feature directions, even when we change the direction
within their span. This is a population update with fractional
residual $q$. We count calls to this update. Computing moments,
planning directions and specifying real-valued coefficients are
not charged as gradient samples.

\lead{Where precision enters.}
In this section $B$ can specify the precision of the observations
or the accessible feature dictionary. For instance $K$ readings
may each use a $B$-bit quantizer with given thresholds. All
cross-moments then refer to the quantized readings. We will also
treat rounding in the updates separately. In Section~\ref{sec:hybrid}
the bilinear head keeps the coefficient grid of Section~\ref{sec:machine}.
These uses of precision must be priced explicitly.

\lead{The challenge.}
With two equal modes and three updates, allocating one step to one
mode and two to the other treats them unequally. Can three actual
updates give each the effect of one and a half?

\clearpage
\topic{The attainable spectrum}{How to realize fractional allocations with whole steps}
Write $D(u)=I-(1-q)uu^\top$, $P=D(u_T)\cdots D(u_1)$ and
$r=\min(p,W,T)$. Assume $p,W,T\ge1$ for the construction.
The zero cases use no updates. The following rank-one instance of
multiplicative spectral theory~\cite{hornsurvey} has a useful
direct construction.

\result{th:logsteps}{Lemma}{Exact directional schedules}
The possible eigenvalues of $P^\top P$ are $q^{2a_j}$, with
$a_1\ge\cdots\ge a_p\ge0$, $\sum_j a_j=T$ and at most $r$
positive entries. Any orthogonal eigenbasis is possible.

\lead{Proof.}
Every factor is a contraction with determinant $q$ and fixes the
orthogonal complement of the chosen span. These give the necessary
conditions. Work in the positive support of $a$, of size $h\le T$.
Choose numbers
\[
 a_i\ge b_i\ge a_{i+1},\quad a_{h+1}=0,\qquad \sum b_i=T-1.
\]
The sum of the lower ends is $T-a_1\le T-1$. If $h=T$, insist on
$b_h=0$, which leaves upper sum $T-a_h\ge T-1$. Otherwise the upper
sum is $T$. Fill from the lower ends to the requested sum.
Thus at most $T-1$ entries are positive. By induction, starting at
the identity, obtain a product $P_0$ with squared singular values
$\lambda_i=q^{2b_i}$. Set $\mu_i=q^{2a_i}$. We need a rank-one
subtraction from $M=P_0^\top P_0$ with eigenvalues $\mu$, where
\[
 \mu_1\le\lambda_1\le\mu_2\le\lambda_2\le\cdots\le\mu_h\le\lambda_h.
\]
This ordering is the reason for working with the negative logarithms
of the singular values. The remaining step constructs the direction
explicitly, including repeated eigenvalues.

\clearpage
\lead{Recovering the direction.}
In the ratio $\prod_i(z-\mu_i)/\prod_i(z-\lambda_i)$ cancel common
factors. The remaining poles $\lambda$ are simple by interlacing.
The ratio is
\[
 1+\sum_\lambda \frac{c_\lambda}{z-\lambda},
 \qquad
 c_\lambda=\lim_{z\to\lambda}
 (z-\lambda)\prod_i\frac{z-\mu_i}{z-\lambda_i}\ge0.
\]
The sign follows by counting the roots and the other poles above
$\lambda$. Put a vector $b'$ of length $\sqrt{c_\lambda}$ in
each corresponding eigenspace of $M$, summing these orthogonal
components. The determinant identity for a rank-one change gives
the desired characteristic polynomial for $M-b'b'^\top$.
At zero the ratio is $q^2$, hence
$b'^\top M^{-1}b'=1-q^2$. The last unit direction is
\[
 u=P_0^{-\top} b'/\sqrt{1-q^2}.
\]
Indeed $P_0^\top D(u)^2P_0=M-b'b'^\top$. Rotate the entire schedule
by one orthogonal change of basis to prescribe the right singular
directions. Extend by the identity on the unused space.\proofdone

\lead{Three steps for two directions.}
At $q=1/2$ take the first direction $(1,0)$ and the second
$(\sqrt2/3,\sqrt7/3)$. The first two steps give squared singular
values $1/8,1/2$ as the trace is $5/8$ and determinant $1/16$.
The last direction is the left singular vector of the larger value.
Both squared singular values become $1/8$. For two equal task
eigenvalues $1/2$ this gives risk $1/8$, versus
$(1/4+1/16)/2=5/32$ for the best schedule confined to a fixed
orthogonal pair. This comparison assumes the two targets are
fully observable.

\aside{The construction gives exact directions in real arithmetic.
Very small singular values can make inversion numerically unstable.
The value formula on the next page needs no matrix inversion.}

\clearpage
\topic{The optimal training curve}{Solving for all the directions at once}
For task weights $v$ put $M_v=\sum_i v_i A_i A_i^\top$ and list its
eigenvalues $\lambda_1\ge\cdots\ge\lambda_p\ge0$. Define the gain
functional, also for nonnormalized nonnegative weights, by
\[
 \mathcal F_{W,T}(\lambda)=\sum_{j=1}^r(\lambda_j-\tau)_+,\qquad
 \sum_{j=1}^r\big[\log(\lambda_j/\tau)\big]_+=2T\log(1/q).
\]
Here zero eigenvalues contribute nothing. The gain is zero if
$r=0$ or $\lambda_1=0$. Otherwise the equation has a unique
solution in $(0,\lambda_1)$.

\result{th:finitecurve}{Theorem}{Exact optimal risk for a rotating shared update}
For probability weights $v$, $z_{sv}=1-\mathcal F_{W,T}(\lambda)$.
A schedule can be constructed with at most $T$ whole steps. This
holds for any joint law for which the specified moments exist.

\lead{Proof.}
Orthogonality separates the loss of the component outside
$\mathcal H$ from $\|A_i-C_i\|_F^2$. The final coefficient residual
is $P A_i$, so the weighted gain is
$\tr((I-P^\top P)M_v)$. Extra updates cannot decrease gain. For
given exponents in Lemma~\ref{th:logsteps}, the best orientation
pairs the largest $\lambda_j$ with the largest $1-q^{2a_j}$.
Indeed a rank-$j$ projector captures at most the first $j$ eigenvalues
in sum, by expanding its diagonal in the eigenbasis. Write the gain
matrix as the nonnegative sum of nested projectors weighted by
successive eigenvalue differences. Alignment attains every bound.

It remains to minimize $\sum_{j\le r}\lambda_j q^{2a_j}$ over
nonnegative allocations of sum $T$. Equalize marginal decreases
on positive entries, leaving a zero allocation where the initial
decrease is smaller. Convexity makes these conditions sufficient.
Thus $a_j=[\log(\lambda_j/\tau)]_+/(2\log(1/q))$ on the first $r$
modes. Lemma~\ref{th:logsteps} realizes this solution.\proofdone

\clearpage
\topic{Pricing shared training}{When an extra update increases the sharing price}
At a fixed sensor and width the two objectives are now explicit:
\begin{align*}
 E^*&=1-\mathcal F_{W,T}(\lambda(M_w)),\\
 \Gamma&=\sum_i w_i\mathcal F_{W,T}(\lambda(M_{e_i}))
              -\mathcal F_{W,T}(\lambda(M_w)).
\end{align*}
For a menu, take the maximum of each gain over purchases before
subtracting. The optimizing sensors may differ. An orthogonal
change of feature coordinates preserves all these answers. No
simultaneous eigenbasis for the individual tasks is needed.

\result{th:twotime}{Corollary}{A strict peak in the cost of sharing}
Take two scalar targets that are orthonormal functions of the
observation, equal weights and $W\ge2$. At $T=1$ the sharing price
is $(1-q^2)/2$. At every integer $T\ge2$ it is
$q^T-q^{2T}$. At $q=1/2$ it rises from zero to $3/8$ in one step
and then decreases strictly to zero.

\lead{Proof.}
Private loss is $q^{2T}$ for either task. The common eigenvalues
are $1/2,1/2$. A single step leaves one untouched. From two steps
on, Theorem~\ref{th:finitecurve} assigns $T/2$ to both. Subtraction
gives the formulas. For $q=1/2$, $x-x^2$ is increasing on
$[0,1/2]$ and $q^T$ decreases.\proofdone

\lead{Implementing the search.}
After sorting, try $j=1,\ldots,r$ positive modes up to the last
positive eigenvalue. Use
$\log\tau=(\sum_{l\le j}\log\lambda_l+2T\log q)/j$ and stop
when $\tau\ge\lambda_{j+1}$ or $j=r$, taking $\lambda_{p+1}=0$.
Prefix sums make this a linear scan. Reuse each spectrum over
candidate widths and times. The cost of obtaining the feature
moments or scanning a large sensor family is separate.

\clearpage
\topic{Missing directions}{Sharp bounds from private signals alone}
Suppose each task is scalar. At one sensor let
$c_i=\|A_i\|^2$ be known but the directions be unknown.
Set $s_i=w_i c_i$, sort $s$ in decreasing order and pad by zeros
as needed. Let $p\ge1$ be the feature dimension. Define the
length-$p$ vector $\beta$ by keeping large entries of $s$ until
the rest can be spread evenly over the remaining dimensions.
Explicitly take the first $k<p$ for which
\[
 b=\frac{\sum_{i>k}s_i}{p-k}\ge s_{k+1},\qquad
 \beta=(s_1,\ldots,s_k,b,\ldots,b).
\]
The test succeeds at $k=p-1$ at the latest. Write
$S_0=\sum_i s_i$ and $g=1-q^{2T}$ for $W\ge1$.

\result{th:orientation}{Theorem}{One pair of extremizers for every width and time}
For these private energies alone, the exact ranges are
\[
 1-gS_0\le E^*\le1-\mathcal F_{W,T}(\beta),\qquad
 0\le\Gamma\le gS_0-\mathcal F_{W,T}(\beta).
\]
The same aligned and spread arrangements attain the respective
endpoints for all $W\ge1,T\ge0$. Every intermediate price occurs
at fixed budgets, allowing arbitrary normalized targets with these
energies and, if needed, independent unobserved noise.

\lead{Proof.}
Let $\lambda$ be the spectrum of $\sum_i w_i A_i A_i^\top$.
Its trace is $S_0$. The span of the first $j$ vectors captures
at least the first $j$ masses of $s$. Thus the leading partial
sums of $\lambda$ dominate those of $\beta$ through $k$.
For later indices use concavity of the partial sums between
$k$ and $p$. No spectrum exceeds $(S_0,0,\ldots,0)$ in this
ordering. By the nested projector calculation of
Theorem~\ref{th:finitecurve}, every fixed sorted schedule values
a spectrum by a nonnegative combination of its leading sums.
Taking the maximum preserves the two inequalities.

\clearpage
\lead{Attaining the spread endpoint.}
Use separate coordinate axes for the first $k$ vectors. Put
$h=p-k$. For $b>0$ we need remaining vectors of squared lengths
$s_i$ whose outer products sum to $bI_h$. The numbers $s_i/b$
belong to $[0,1]$ and sum to $h$. They are the diagonal of a
real rank-$h$ projector. To see this, take two fractional entries
and redistribute their sum until one is zero or one. Continue
until the diagonal itself is a projector. Reverse each step by
rotating the indicated two coordinates. The integral entry has
zero off-diagonal row since the squared row norm equals the
diagonal. A rotation therefore realizes any split between the
two current values, including the original split. All other
diagonal entries are preserved.

Write the projector as $U^\top U$ with $UU^\top=I_h$. The
columns of $\sqrt b\,U$ are the required weighted vectors.
If $b=0$ take zero vectors. Alignment on a single axis gives
the other endpoint. Divide each weighted vector by $\sqrt{w_i}$
to obtain $A_i$ and take targets $A_i^\top\phi$ plus orthogonal
noise of energy $1-c_i$. These constructions use the same
observation space and prescribe no target cross-covariance.
Each private gain is $gc_i$. For $p\ge2$ move the nonzero
directions continuously on their spheres. Continuity of the optimum
over the compact schedules fills the price interval. For $p=1$
the two bounds coincide.\proofdone

\lead{Comparison with report bounds.}
Theorem~\ref{th:pooled} allows arbitrary compatible actions. Here
the actions must arise from a common residual operator. For three
equal fully visible scalar tasks in two feature dimensions with
$q=1/2$, $W=T=2$, private risk is $1/16$. The spread endpoint has
common risk $1/4$, so the largest price is $3/16$. An abstract set
containing the three permutations of $(1/16,1,1)$ attains the same
private risks with price $5/8$. Spectral realizability matters even
after the private training curves have been measured.

\clearpage
\topic{Precision in training}{Rounding and imperfect moments}
Consider an additional implementation in which step $t$ adds
$u_t d_{it}^\top$ to the ideal right side of~\eqref{eq:rotate},
with $\|d_{it}\|\le\epsilon_i$. This includes nearest rounding
of each entry of the update vector to $B$ fractional bits with
$\epsilon_i=\sqrt{\dim Y_i}\,2^{-B-1}$ and no overflow.
The directions and the accumulation of the increments remain real.
The trainer chooses directions, without external feedback about
hidden targets. The same schedules must be legal under both rules.

\result{th:roundtrain}{Proposition}{A uniform bound for rounded directional updates}
Let $D_i=\epsilon_i\sqrt{T/(1-q^2)}$. At weights $v$ write
$D_v=(\sum_i v_i D_i^2)^{1/2}$. If $z$ is the exact optimal risk
of Theorem~\ref{th:finitecurve}, the rounded optimum lies in
\[
 [(\sqrt z-D_v)_+^2,\ \min\{1,(\sqrt z+D_v)^2\}].
\]
The upper side uses free stopping at zero. The unrounded optimum
schedule itself gives the untruncated upper certificate.

\lead{Proof.}
For the coefficient discrepancy $H$ of one head, write
$a=u^\top H$ for its row in the current direction. The orthogonal
part is unchanged. The squared norm increment is
\[
 \|q a+d^\top\|^2-\|a\|^2
 \le \|d\|^2/(1-q^2)
\]
by completing the square. Sum over time. Orthonormal features
identify coefficient norm with prediction norm. The triangle
inequality on the weighted product space bounds the difference
of root risks under any common schedule by $D_v$. Take the infima
and square.\proofdone

If each $A_i$ is replaced by a known matrix within Frobenius
distance $\delta_i$, the schedule gain changes by at most
$\sum_i v_i(2\delta_i+\delta_i^2)$. Expand its quadratic form
against $0\preceq I-P^\top P\preceq I$ and use $\|A_i\|_F\le1$.
This concerns the evaluation of a schedule. Training with biased
updates also needs a bound on the updates themselves.

\clearpage
\partpage{A joint training budget}{One sensor for two kinds of training}\label{sec:hybrid}
We return to the purchase in Theorem~\ref{th:buyall}, allowing the
sensor to serve both groups at once. For each explicitly offered
sensor $S$ of cost at most $K$, the first group uses the preceding
regression model with known $A_i(S)$. The other group has one
bilinear head with the two routes of Section~\ref{sec:machine}.
Each of its channels costs one step to install and one unit of
width. Installing a channel means choosing its parameters, with
no charge for planning. Only the final array must be measurable
from $S$ and on the $2^{-B}$ grid. This charges for synthesis of a
specified output, not gradient descent on the route parameters.
Allow $W$ total width and $T$ total steps. There is no assumption
of independence between inputs to the two groups.

\lead{A computable bilinear table.}
For $l$ channels call the optimal raw gain $G_S(l,B)$. For example,
let $X$ list the input products, assume $L=\E[XX^\top]\succ0$, and
let $U$ give the normalized target $U^\top X$ with mean squared
norm one per output. A coefficient matrix $C$ with $N$ columns has
risk $\tr((C-U)^\top L(C-U))/N$. It is measurable from $S$ precisely
when
\[
 \tr(C^\top H C)=0,\quad
 H=\E[(X-\E[X|S])(X-\E[X|S])^\top].
\]
Indeed this is its squared distance from observation-measurable
outputs. Compare to zero to restrict to
$\|C-U\|_F^2\le N/\lambda_{\min}(L)$, leaving finitely many grid
points. For algebraic inputs and moments, test the two-route
identity at each point by real polynomial feasibility, trying each
width split and permitted permutation. This finite procedure can
be expensive. Its tests concern final outputs, allowing cancellation.
One can instead supply measured gain bounds or explicit constructions.

\clearpage
\topic{The joint rule}{Combine gains before choosing a delivery plan}
Use the delivery model in Section~\ref{sec:machine}, independent of
the data and fixed across training. A constant delivery rate of one
needs no controller. For a weight $v$ let $v_W$ be its bilinear
weight and put $M_H=\sum_{i\ne W} v_i A_i(S)A_i(S)^\top$.
Write $\mathcal F_{0,t}=\mathcal F_{w,0}=0$ for zero resources.
Here the subscript $W$ on a task denotes the Walsh group.

\result{th:mixedtrain}{Theorem}{Optimal purchase with dependent tasks and finite training}
For a specified sensor, width, precision, step budget and plan
polytope the exact value is
\[
 \boxed{\begin{aligned}
 z_{sv}=1-\max_{0\le l\le\min(W,T)}\ \max_{Q\in\mathcal Q_s}
 \big\{&\theta_H(Q)\mathcal F_{W-l,T-l}(\lambda(M_H))\\
       &+\theta_W(Q)v_W G_S(l,B)\big\}.
 \end{aligned}}
\]
The outer maximum uses integers. Minimize these values over
affordable configurations at $w$ and the private weights. This
gives $E^*(K,W,B,T)$ and $\Gamma(K,W,B,T)$ for this protocol.
With tabulated bilinear gains and moments, each weight requires
one eigendecomposition per sensor and at most $1+\min(W,T)$
delivery programs per configuration.

\lead{Proof.}
A purchase installing $l$ channels leaves at most $W-l$ feature
directions and $T-l$ updates. Theorem~\ref{th:finitecurve} bounds
their weighted gain. The other gain is bounded by its own table
on the very same $S$. Given $l$ and $Q$, both procedures can run
on the purchased readings, with disjoint training and width
allowances. Their attainable gains add by linearity of expected
loss regardless of input dependence. Choose the best common plan
and save the winning purchase and schedules.\proofdone

For interval inputs use the monotone endpoint argument of
Corollary~\ref{th:resolution}. Correlation affects both tables.
Replacing the common $S$ by two separately optimized sensors
would invalidate the attainment step.

\clearpage
\topic{A dependent example}{Which budget buys a useful fourth step?}\label{sec:foursteps}
Let $x,y$ each have four coordinates, all eight independent
uniform signs. Use the $D=2$ Walsh output and two scalar tasks
$x_0,y_0$, the first coordinates of those very inputs. Their
weights are $17/25,4/25,4/25$ respectively. The groups share raw
variables. The sensor can read up to two coordinates. Scalar
heads use their linear span and $q=1/2$. The bilinear grid has
$B$ fractional bits and there is no delivery loss. Buy nonnegative
integer resources with
\[
 K\le2,\qquad K+W+B+T\le10.
\]
At most one product is observable: a coordinate on each side
is necessary. Indeed all sixteen products are orthonormal, and
conditioning discards every product with a missing sign.
One visible product gives Walsh gain $1/16$ by projection, attainable
with one channel and one fractional bit by restricting the Walsh sum.
With no fractional bit even the nearest coefficient to $1/2$
cannot improve on zero.

\lead{The joint optimum.}
Without Walsh gain the total gain is at most $8/25$. With it, at
least two readings, one bit, one channel and one installation step
are mandatory. A scalar span of dimension at most one gives gain
at most $4/25$. To use two dimensions one needs $W\ge3$, so
$T\le4$. Read $x_0,y_0$ and assign the remaining three updates as
in Lemma~\ref{th:logsteps}. The exact answer is
\[
 (K,W,B,T)=(2,3,1,4),\qquad
 E^*=1-\frac8{25}\frac78-\frac{17}{25}\frac1{16}=\frac{271}{400}.
\]
Privately each scalar can buy eight updates at $(1,1,0,8)$.
Thus $I^*=51/80+8/(25\cdot 4^8)$ and
$\Gamma=1/25-8/(25\cdot 4^8)$.

\clearpage
\topic{The decision changes}{An optimal training schedule can change the hardware}
Keep the last example but require every scalar update to use
a member of one fixed orthonormal basis, chosen optimally.
At the two-scalar sensor the two eigenvalues coincide. For any
fixed basis, residual energies therefore decrease as two separate
geometric sequences. Exchanging a step from the longer sequence
to the shorter one improves the sum whenever their lengths differ
by at least two.

\begin{center}
\begin{tabular}{lcc}
\toprule
Purchase $(K,W,B,T)$ & Fixed directions & Rotating directions\\
\midrule
$(2,2,0,6)$, scalar heads only & $63/200$ & $63/200$\\
$(2,3,1,4)$, both groups & $5/16$ & $129/400$\\
\bottomrule
\end{tabular}
\end{center}
\captionline{Weighted gains}{Larger is better. The fourth training
step in the second row installs the bilinear channel.}

The first row splits six updates evenly. The second has three
scalar updates left. With fixed directions it retains
$1-5/32=27/32$ of the scalar energy, yielding
$(8/25)(27/32)+17/400=5/16$. Both figures are upper bounds
for their respective classes of purchases: two useful scalar
directions cost two readings and two width units, and adding
a useful bilinear channel consumes at least one extra width unit,
one bit and one update. A single useful scalar direction cannot
compete even with the full available bilinear gain. Thus switching
the training rule alone changes the optimal hardware. In particular
the budget decision cannot generally be made by first selecting
an architecture at infinite training time.

\lead{Limits.}
The finite-state result charges whatever operations the specified
transition model charges. The spectral result gives a sharper
shortcut for one population update rule. Neither supplies the
moments of a new dataset, the cost of estimating an eigenbasis,
or an error guarantee for stochastic training of an unrestricted
network. A learned or noisy estimate of the optimal directions
must be assessed with those costs included.

\clearpage
\topic{Nonlinear training}{A computable approximation beyond directional updates}
A nonlinear learner can also supply finite reports. Assume compact
metric spaces of training states and controls with effective finite
nets. At a given time the same controls are available at every
state. The learner observes each random draw after choosing the
control and may retain the history. Draws have known finite laws
independent of past decisions, with any common observed context
encoded in the state. A draw may contain a correlated batch.
Price the required memory and computation of the controller in
advance. Use the same admissible controls, including an identity
step, in the exact and approximating problems up to rounding.

\result{th:nonlinear}{Theorem}{Two-sided certificates for nonlinear training}
For every draw let the update satisfy
\[
 d(F(x,u),F(y,v))\le L d(x,y)+M d(u,v).
\]
Suppose each terminal loss is $C$-Lipschitz and lies in $[0,1]$.
Round initial and successor states to distance $h$ and use a
feasible control net of radius $a$. Set
\[
 D_0(a)=h,\qquad D_{j+1}(a)=L D_j(a)+Ma+h.
\]
For the finite value $\widehat z$ of Theorem~\ref{th:reachable},
\[
 \widehat z-C D_T(a)\le z\le \widehat z+C D_T(0).
\]
The upper side comes with a policy. The corresponding intervals
for $E^*$ and $\Gamma$ converge to their exact values as $h,a$
vanish, for a fixed finite menu and horizon.

\lead{Proof.}
Given any exact strategy, simulate it on the observed draws while
sending rounded controls to the grid system. The two trajectories
remain within $D_j(a)$ by induction. The grid Bellman optimum
cannot be worse than this history-dependent rule since fresh draws
are independent and its state is sufficient. This proves the lower
bound. Conversely maintain the grid controller on the same draws
and execute its actual controls without rounding them again.
The discrepancy is at most $D_j(0)$. Take the best upper purchase.
For the price apply the bounds separately at all private weights
and at the shared weight, then subtract.\proofdone

\clearpage
\lead{Turning the bounds into a decision.}
Suppose one common pair of radii and Lipschitz constants works
throughout the menu. Write $l=C D_T(a)$ and $u=C D_T(0)$.
With $\widehat E,\widehat I$ computed on the grid,
\[
 \begin{aligned}
 E^*&\in[\widehat E-l,\widehat E+u],\\
 \Gamma&\in[\widehat E-\widehat I-(l+u),
             \widehat E-\widehat I+(l+u)]\cap[0,1].
 \end{aligned}
\]
The deployed grid winner costs at most $l+u$ above the true optimum.
The bound on the difference need not be sharp on a coarse grid.
Additional weight measurements and validated transfer edges let
Theorem~\ref{th:pooled} tighten these intervals at each resolution.
If a common controller or latent model is unknown, one must keep
its identity as in Section~\ref{sec:train}.

\lead{An update with computable constants.}
Consider projected gradient descent on a compact convex parameter
set, with learning rate $u\in[0,\eta]$ and observed batch $\xi$.
For gradients of norm at most $G$ and Lipschitz constant $H$
uniformly over batches, use $L=1+\eta H$ and $M=G$. Indeed, before
projection, subtract the updates and add and subtract the second
gradient scaled by the first learning rate. The triangle inequality
gives the constants and Euclidean projection is nonexpansive.
The state net covers parameters, not training examples. A finite
batch law permits direct transition summation. Rounding and
transition probabilities must be computable, or supplied with
certified error bounds.

\lead{Cost of accuracy.}
For $L=1$, the state discrepancy is at most $(T+1)h+TMa$.
For $L>1$ the geometric growth can make the required net
prohibitively fine. Even a nonexpanding system can need exponentially
many grid points in the state dimension. These are convergent
bounds given effective nets and moduli, not a dimension-free
optimization algorithm for arbitrary neural networks.

\partpage{Paying for a direction}{When should planning stop and training begin?}\label{sec:pilot}
In the ten-unit example on page~\pageref{sec:foursteps}, the two
winning gains differ by $129/400-63/200=3/400$. If only the
rotating method spends one unit on planning, it can use at most
two scalar steps alongside the new channel. Its gain there falls
to $113/400$. With only the scalar tasks it can buy at most five
updates and gain $31/100$. The earlier one-direction bound
excludes the other choices. The original fixed-axis winner now
beats both. Knowledge of the best direction has a price.

\lead{A fifth budget.}
Let $N$ count independent training examples. A sample can contain
correlated inputs and targets for all tasks. At a purchase $s$ with
$K$ readings, width $W$ and precision $B$, reserve $m$ examples
for planning and pay $c_s(m)$ units of time. With $l$ bilinear
installations as in Theorem~\ref{th:mixedtrain}, feasibility requires
\[
 m+\sum_{t=1}^j n_t\le N,\qquad
 c_s(m)+l+j\le T,\qquad l\le W .
\]
Here $j$ directional updates take fresh batches of positive integer
sizes $n_t$ and can use width $W-l$. Price any additional operation
explicitly. In particular $c_s$ can charge for computing moments
or preparing a schedule. The bilinear table is assumed supplied.
There is no access to future batches at planning time.

For a prior on the law and a family of
policies $\pi$, let $E^*(K,W,B,T,N)$ be the least expected terminal
weighted loss, including planning and training randomness. Keep the
same prior and budgets for each private optimum, and subtract their
weighted sum to get $\Gamma$. A known law is a point prior.
We distinguish this optimum from a comparator that knows the law
before planning. The two need not agree even with exact optimization.
The next two-state example also gives a minimax policy.

\clearpage
\topic{A training curve with noise}{How much of a mode survives a noisy update?}
Use the orthonormal features and coefficients of
Section~\ref{sec:rotate}. Condition on the pilot data, the true
law and a fixed schedule. In~\eqref{eq:rotate} replace $A_i$ by
$A_i+Z_{it}$ where the perturbation has zero conditional mean
given all past updates and
\[
 \E[\|u_t^\top Z_{it}\|^2\mid\text{past}]
       =\sigma_i^2/n .
\]
This describes a stochastic gradient with a known quadratic term
and a noisy linear term, for equal fresh batches of size $n$.
For example, it is exact for a noisy cross-moment oracle with
isotropic row covariance. Ordinary sample gradients also estimate
the quadratic term and are treated separately. Put $\eta=1-q$,
$\kappa=\eta/(1+q)$ and $\nu_v=\kappa\sum_i v_i\sigma_i^2/n$.

\result{th:noisecurve}{Theorem}{An exact spectral threshold with fresh noise}
For up to $j$ updates and width $w_0$, the best expected gain
over schedules fixed before the updates is
\[
 \mathcal F_{w_0,j}\big((\lambda(M_v)-\nu_v)_+\big).
\]
The positive part is entrywise. Under a prior and a known noise
law replace $M_v-\nu_v I$ by its posterior mean given the pilot
and take the positive part of its eigenvalues. At a fixed design
with no positive eigenvalue, stop without training.

\lead{Proof.}
Let $P$ be the ordered residual product, $H=I-P^\top P$.
Write $P_{>t}$ for the product of later factors and
$b_t=P_{>t}u_t$. Each noise increment reaches the end as
$\eta b_t u_t^\top Z_{it}$. These increments are mutually
orthogonal in expectation and have zero mean. Telescoping gives
\[
 (1-q^2)\sum_t b_tb_t^\top=I-PP^\top.
\]
Take traces. The weighted variance cost is $\nu_v\tr H$, so the
net gain is $\tr(H(M_v-\nu_v I))$, with the trace applied to the
whole product. The same identity holds after posterior averaging.

\clearpage
\lead{Optimizing after the shift.}
The positive part gives an upper bound since $H\succeq0$.
If a positive mode exists, the schedule of
Theorem~\ref{th:finitecurve} for the positive spectrum only uses
those positive directions, attaining the bound on the original
matrix. Otherwise $H=0$ attains zero. Zero width or time is
understood as zero gain.\proofdone

\lead{An optimal finite menu.}
For each admissible pilot size, average the conditional best gain
over the pilot outcomes. Within each outcome compare all available
purchases, installation counts, equal batch sizes and delivery
plans allowed after the pilot. For independent delivery, apply
the posterior calculation to the weighted delivered matrix,
including the noise shift, and add the conditional delivered
bilinear gain. For a fixed schedule the objective is linear in
the plan, so a vertex suffices. Decisions required before the
pilot must be outside this expectation. This ordering gives the
exact optimum for finite tables, a prescribed pilot of selectable
size and equal fresh update batches. Pilot samples are never reused.
Unequal batches can improve this value, as shown next. The three optimizations for a pair
of tasks use the joint weight and each private weight separately.
No posterior average of eigenvalues is substituted for the
eigenvalues of the posterior matrix.

\lead{A two-sided noise certificate.}
Suppose the conditional second moment in the hypothesis lies
between $\underline\sigma_i^2/n$ and $\overline\sigma_i^2/n$
uniformly over admissible directions. The same proof gives a lower
gain using the larger shift and an upper gain using the smaller.
Each end is attained in the class allowing either isotropic
endpoint. Inserting these bounds in the purchase calculation
and subtracting the private values as on page~\pageref{sec:joint}
gives computable price intervals. A price endpoint may require
different noise choices for the common and private fits.
Use a single law for a sharp model-specific price.

\aside{The direction list is fixed conditional on the pilot.
With feedback from training gradients, later contractions can depend
on earlier noise, so the orthogonality calculation needs a new
argument.}

\clearpage
\topic{Unequal batches}{Where to spend one more sample}
The last step carries its full noise to the output. Earlier steps
can be partly corrected by later ones. For a fixed list of $j$
directions let $\sigma_v^2=\sum_i v_i\sigma_i^2$ and
$d_t=\eta^2\sigma_v^2\|b_t\|^2$. Assume $j\ge1$, $N-m\ge j$ and
the same variance model with $n_t$ in place of $n$.

\result{th:batchbuy}{Proposition}{Optimal integer batch sizes for a given schedule}
The exact gain is $\tr(HM_v)-\sum_t d_t/n_t$. Start with one
sample per update. Assign each remaining sample to a largest
$d_t/[n_t(n_t+1)]$. This minimizes the variance term. It is at
least $(\sum_t\sqrt{d_t})^2/(N-m)$.

\lead{Proof.}
The proof of Theorem~\ref{th:noisecurve} before taking the
telescoping sum gives the variance term. Each additional sample
saves the displayed amount, decreasing in the number already
assigned. Taking the largest savings across the lists respects
the order within each list. Cauchy--Schwarz gives the lower bound.
\proofdone

\lead{An order effect invisible to the final spectrum.}
Use a single direction twice with $q=1/2$ and six training examples.
In units of $\eta^2\sigma_v^2$ the two costs have numerators
$1/4$ and $1$. Equal batches give $5/12$, the optimal pair $(2,4)$
gives $3/8$, and reversing these sizes gives $9/16$. All choices
have identical noiseless gain. Optimizing the allocation after
choosing directions is exact for that list. It need not optimize
over all lists.

For finite candidate schedules compare these optimized values
directly. For continuous schedules, an explicit approximation
with a known error is given below. A global search can still
be expensive even if every individual schedule is easy to score.

\clearpage
\topic{Estimating a spectrum}{How accurate must a pilot be to change a purchase?}
Suppose each option $s$ has gain $g_s(H)=\tr(H D_s)+a_s$,
where $D_s$ already includes any noise shift and task weights.
The scalar $a_s$ collects gains such as a separate readout.
The admissible $H$ are those of Lemma~\ref{th:logsteps} with up
to $j_s$ steps and width $w_s$. Put $r_s=\min(p_s,w_s,j_s)$ and
$h_s=r_s(1-q^{2j_s/r_s})$, taking $h_s=0$ for $r_s=0$.

\result{th:pilot}{Theorem}{A decision certificate without an eigenvalue gap}
If the estimated matrices have operator errors $\delta_s$ and
the scalar gains have absolute errors $\xi_s$ or less, set
$e_s=h_s\delta_s+\xi_s$. Let $\widehat g_s$ denote each optimized
estimated gain. Then the optimal risk for normalized tasks lies in
\[
 [1-\max_s(\widehat g_s+e_s),\ 1-\max_s(\widehat g_s-e_s)] .
\]
An estimated winner $\hat s$ using its estimated directions has
regret at most $e_{\hat s}+e_{s^*}\le2\max_s e_s$ against the true
best option $s^*$ in this paid menu. With a finite-sample policy,
the bound is on conditional expected test risk over fresh updates.

\lead{Proof.}
Concavity of $1-q^{2x}$ and the exponent sum in
Lemma~\ref{th:logsteps} give $\tr H\le h_s$, attained by equal
exponents. Since $H$ is positive semidefinite, a perturbation
of operator norm $\delta_s$ changes every schedule gain by at most
$h_s\delta_s$. A scalar matrix perturbation attains this coefficient.
Maximize both sides to get the interval. Compare the true winner
to its estimate, use optimality of the fitted choice, then compare
that choice to its true gain.\proofdone

\clearpage
\lead{One explicit confidence radius.}\label{pg:pilotconf}
For each of $J$ sensor and task pairs suppose
$A_i=\E X_i$ with $\|X_i\|_F\le R_i$ almost surely and use a pilot
of $m\ge1$ independent examples. Dependence within an example is
allowed. Except on a set of probability at most $\alpha$, all
Frobenius errors are bounded by
\[
 b_i=R_i\big(1+\sqrt{2\log(J/\alpha)}\big)/\sqrt m .
\]
Indeed the mean squared error is at most $R_i^2/m$. Exposing one
example at a time in the norm of the error yields martingale
differences of conditional range at most $2R_i/m$. For a centered
variable of range length $c$ the log moment generating function
has second derivative at most $c^2/4$ (variance under exponential
tilting), so it is bounded by $c^2 t^2/8$. Iterate conditionally,
minimize the exponential tail bound and take a union bound.

For $\|A_i\|_F\le1$ use
$\delta_s=\sum_i v_i(2b_i+b_i^2)$ plus the absolute error in
the estimated noise shift. If several pilot sizes are inspected,
count all inspected sizes in the union bound. A data-dependent
whitening basis must itself be controlled or estimated separately.
No independence between the different sensors is needed.

\lead{From a decision to a five-budget bound.}
For fixed pilot size the law-informed optimum on its remaining
menu is a lower bound on the unknown-law optimal risk. The
estimated winner is implementable. With zero prediction available,
unit baseline, bounded moments and known noise shift, its expected
excess over that comparator is at most $2\max_s e_s$ plus
$\alpha$ times a uniform bound on excess on failure. For example
one may use $1+\max_s p_s\nu_s$ by the variance formula. Average
over a prior if present. To compare with a larger clairvoyant menu
add its gain advantage over the paid menu. Repeat for private
objectives and subtract opposite endpoints to bound $\Gamma$.
This explicitly separates planning cost from selection error.

\clearpage
\topic{Ordinary stochastic gradients}{What changes when the quadratic term is sampled?}
In orthonormal features use the batch average of
$u_t u_t^\top\phi(Y^\top-\phi^\top C)$, scaled by $\eta$.
Here $Y$ stacks the targets. Direction, step size and batch count
are fixed before fresh training. Assume finite fourth moments.
Stack $C$ above $-I$ to form $L$ and put
$z=(\phi,Y)$ as a column, $a=(u,0)$ and $G=\E zz^\top$.
For one batch let $\widehat G$ be its second moment. Then
$L'=(I-\eta aa^\top\widehat G)L$.

\result{th:sgd}{Proposition}{An exact score for every preplanned stochastic schedule}
For a column pair $i,k$ let $S=\E[L_i L_k^\top]$ and
$D=I-\eta aa^\top G$. With $n$ independent fresh samples the
successor is
\[
 S'=D S D^\top+\frac{\eta^2}n aa^\top
 \left(\E[(a^\top z)^2 z^\top S z]-a^\top G S G a\right).
\]
Apply this to each pair. The final entry $\tr(GS)$ is the
expected cross product of the two test residuals. Consequently
one may score the mean squared error or the worst direction
of the expected residual matrix.

\lead{Proof.}
Condition on the earlier batches. Subtract and add $G$ in the
update. Mixed terms have zero expectation and the second moment
of the centered batch average is the single-example second
moment divided by $n$. Expanding that product gives the displayed
formula. An independent test draw then gives the trace.\proofdone

The largest eigenvalue of the expected matrix can be smaller
than the expected largest eigenvalue. The formula does not give
the latter. The sample-gradient model uses no isotropy hypothesis
on gradient noise. The moment inputs must still be supplied or
estimated, and a continuously changing encoder changes these inputs.

\clearpage
\topic{A global search}{Controlling the error of a finite schedule search}
Here is a separate, generally expensive way to make the bounds
converge at fixed budgets. Use a finite menu of calibrated sensors.
Assume $\|z\|\le R$ on all training and test draws, and $o$ outputs.
Plan once, then use fresh ordinary gradients with fixed $0<\eta<1$.
Start the head at zero. Width $w$ limits the span during training.

\result{th:schednet}{Corollary}{A computable search over both directions and batch sizes}
Enumerate admissible integer splits and, for each $j$, a finite
list of feasible schedules approximating all $j$ directions to
Euclidean distance $\rho$ per direction. Write $D_*=1+\eta R^2$.
The best listed risk is an upper bound for the preplanned optimum.
Subtracting
\[
 4 j\eta R^4 o D_*^{2j-1}\rho
\]
gives a lower bound for that split, with zero correction at $j=0$.
The same correction works for the largest eigenvalue of the
expected residual matrix. Optimize each endpoint over splits.

\lead{Proof.}
Couple both schedules on identical batches. Every augmented update
has norm at most $D_*$ and paired update matrices differ by at
most $2\eta R^2\rho$ in operator norm. Telescoping their products
gives a terminal Frobenius discrepancy at most
$2j\eta R^2\rho D_*^{j-1}\sqrt o$. Both terminal norms are at
most $D_*^j\sqrt o$. Subtract the two quadratic test matrices and
bound each product by the product of norms. This gives the
stated bound in trace norm, hence also on the top eigenvalue.
Proposition~\ref{th:sgd} scores the list. An effective net uses
a common orthonormal frame of size $\min(p,w)$ and unit vectors
in it. Cover the frame using the first columns of orthogonal
matrices given by plane rotations and signs (eliminate one entry
at a time), and use the same rotations construction for unit
vectors. Mesh the angles so the sum of angle errors for a frame
and a vector is at most $\rho$. Each rotation changes by at most
its angle error and products telescope.\proofdone

\clearpage
\topic{From samples to a purchase}{A certificate for ordinary gradients and finite precision}
Use Corollary~\ref{th:schednet} with a fixed feature map per
sensor. A pilot estimates $G$ and $F=\E z^{\otimes4}$ with
Frobenius errors at most $b_2,b_4$. The confidence calculation
on page~\pageref{pg:pilotconf} applies to both using $R^2,R^4$
and counting both moments for each sensor. Score schedules
under independent resampling from the empirical law.

\result{th:pilotordinary}{Theorem}{Simultaneous error bars for ordinary gradient schedules}
For a $j$-step list put $D_*=1+\eta R^2$,
$\beta=2\eta D_* b_2+\eta^2 b_4$. The estimated and true
unrounded risks differ by at most
\[
 e_j=o\big[b_2D_*^{2j}+R^2 j\beta D_*^{2j-2}\big].
\]
This holds simultaneously for all lists, for trace or worst
expected residual direction. If each step rounds its coefficient
increment with Frobenius error at most $\epsilon$, enlarge the
radius by $2R^2\sqrt o D_*^j f+R^2 f^2$, where
$f=\epsilon\sum_{t<j,\ t\ge0}D_*^t$.
The factor $D_*^{2j}$ can make this guarantee vacuous even at
moderate horizons. Planning consumes part of the budget.

\lead{Proof.}
Test against one unit output vector. Its initial augmented
second moment has trace one. Each update map on moments has
trace-norm operator bound $D_*^2$ by averaging conjugations.
Expand the map in Proposition~\ref{th:sgd}. Its linear terms
change by at most $2\eta b_2$ on the trace-norm unit ball.
The quadratic term mixes $G S G$ and the fourth moment with
weights $1-1/n,1/n$. Their contractions change by at most
$2R^2 b_2$ and $b_4$ respectively, by Cauchy--Schwarz.
Thus the map changes by at most $\beta$. Telescope $j$ maps
and include the test moment error. Sum over an orthonormal
basis or take a supremum. For rounding, couple batches as in
Proposition~\ref{th:roundtrain}. The discrepancy grows by at
most a factor $D_*$ plus $\epsilon$ per step. Bound the
difference of the squared predictions against the augmented
test vector as in Corollary~\ref{th:schednet}.\proofdone

\clearpage
\topic{A decision algorithm}{Putting the five budgets in one comparison}
For each allowed purchase, deduct its planning cost. For
example, computing fourth moments in $p+o$ dimensions by direct
accumulation costs order $m(p+o)^4$ operations. Charge for the
number of lists scored too. A planner who compares multiple
purchases pays for all comparisons it performs. Either fix the
planner in advance or enumerate affordable planning experiments
separately. Only the selected training schedule runs.

For each remaining option $s$ (including the batch split), let
$\widehat L_s$ be the best empirical unrounded risk on its net,
$e_s$ the enlarged radius in Theorem~\ref{th:pilotordinary} and
$k_s$ the net correction in Corollary~\ref{th:schednet}. With
the simultaneous confidence of the pilot, set
\[
 L=\min_s(\widehat L_s-e_s-k_s)_+,\qquad
 U=\min_s(\widehat L_s+e_s).
\]
The law-informed optimum after paying the same charges lies
in $[L,U]$. Indeed, lower-bound each true rounded list by its
unrounded empirical score less $e_s$, then pass to the net for
that empirical score. For the upper end run the listed choice
attaining $U$. Its conditional expected regret is at most $U-L$.
For rank-one steps rounded along the chosen direction without
overflow one may use $\epsilon=\sqrt{o}\,2^{-B-1}$.
The earlier contraction bound of Proposition~\ref{th:roundtrain}
is tighter for the additive oracle, where the same noise can be
coupled in both implementations.

For a fixed paid experiment this also bounds expected optimum
risk between $\E L-\alpha H$ and $\E U+\alpha H$ after clipping
to $[0,H]$, where $H$ bounds all risks and $\alpha$ is the
failure probability. For instance maximize
$R^2(\sqrt o D_*^j+f)^2$ over options. Integrate with the same
prior for all objectives. Optimize over the allowed experiments
before taking common minus weighted private intervals.
This last expectation requires a specified sampling law. A
single pilot gives the conditional decision guarantee above.

\partpage{Stopping the pilot}{How many samples should buy a direction?}\label{sec:stop}
Two sensors measure independent fair signs $X_1,X_2$. A hidden
state $\theta=\pm1$ is fixed throughout, initially equally likely.
In each independent example, draw two independent signs $S_1,S_2$
independently of $X$ given the state, with means $r+\theta h$ and
$r-\theta h$, where $r=1/2$ and $0<h\le1/4$. Observe
$Y_i=X_i S_i$. Both tasks have weight $1/2$ and second moment one.
The larger correlation identifies the more valuable reading.

Fix $K=2$, width one and real arithmetic. Spend one time unit
and one example per pilot draw. Stop at $m\le M=\min(T-1,N-1)$,
choose a common unit vector $u$, then use all $n=N-m$ remaining
examples for one ordinary batch step from zero, at cost one time
unit. Here $T,N\ge1$. Pilots inform the direction only. There is
no sample reuse. Set $\eta=1/8$, $A=2\eta-\eta^2$, and write
\[
 \lambda_\pm=(r\pm h)^2/2,\quad \Delta=\lambda_+-\lambda_-=h,
 \quad A_n=A+\eta^2/n,\quad g_n(x)=A_n x-\eta^2/n.
\]
\lead{Why one wrong axis costs a known amount.}
The fitted coefficient vector for task $i$ is
$\eta u\,\overline{(u^\top X)Y_i}$, with a fresh batch mean.
The averaged variable has second moment one before averaging
and mean $u_i\E_\theta S_i$. Expanding the squared test loss
gives weighted gain $g_n(\lambda_+ u_1^2+\lambda_- u_2^2)$ in
state $+$, with indices exchanged in state $-$. Conditional on
any pilot, this is affine in $u_1^2$. The better posterior axis
therefore suffices even against all rotations. Its gain is
positive since $g_1((\lambda_++\lambda_-)/2)>0$.
The law-informed buyer uses all $N$ examples on the better axis.

\clearpage
\topic{An exact stopping rule}{A finite decision table gives both prices}
Count the signed difference $d=\sum_{t\le m}(S_{1t}-S_{2t})/2$.
In state $+$ the probabilities of increments $1,-1,0$ are
\[
 a=(1+r+h)(1-r+h)/4,\quad b=(1-r-h)(1+r-h)/4,\quad z=1-a-b.
\]
State $-$ swaps $a,b$. Write $L=\log(a/b)$,
$p_d=(1+e^{-dL})^{-1}$, $\pi_d=\min(p_d,1-p_d)$ and
$c=\eta^2(1-\lambda_+)$. Let $Q_d$ mix the two increment laws
with probabilities $p_d,1-p_d$.

\result{th:stoppilot}{Theorem}{Exact regret and sharing cost with a paid pilot}
Set $s_m(d)=c\,m/[N(N-m)]+A_{N-m}\Delta\pi_d$.
Starting from $V_M=s_M$, compute backwards
\[
 V_m(d)=\min\{s_m(d),\ \E_{J\sim Q_d} V_{m+1}(d+J)\}.
\]
For $R_N=V_0(0)$ the optimal Bayes values are
\[
 E^*=1-g_N(\lambda_+)+R_N,\qquad
 \Gamma=A_N\lambda_-+R_N.
\]
The shared risk and regret are also minimax over the two states.

\lead{Proof.}
All observations have likelihood ratio $e^{dL}$ since zero
increments have identical laws, even before pooling the two ties.
Stopping costs the difference $g_N(\lambda_+)-g_{N-m}(\lambda_+)$
plus the wrong-axis charge. This gives $s_m$ and conditioning
gives the recursion. The private buyer always uses its own axis
with all samples, giving average gain $g_N(\lambda_++\lambda_-)$.
Subtraction proves the price formula. Break axis ties fairly and
apply the same stopping rule at $d$ and $-d$. Swapping the tasks
then equalizes the two risks, attaining the Bayes lower bound on
worst risk. There are $2m+1$ states in row $m$, giving quadratic
time and linear memory for the value.\proofdone

\clearpage
\topic{Fixed gaps}{The price of fixing the pilot length in advance}
Let $R_N^{\rm fix}$ restrict the pilot length to a deterministic
choice, still using the optimal axis after the pilot. Take $M=N-1$.
Define two information numbers with natural logarithms,
\[
 D=(a-b)L,\qquad C=-\log(z+2\sqrt{ab}).
\]

\result{th:stoprates}{Theorem}{Two sharp planning constants at a fixed gap}
For each fixed $h>0$ in the stated range, as $N\to\infty$,
\[
 R_N\sim \frac{2c}{D}\frac{\log N}{N^2},\qquad
 R_N^{\rm fix}\sim\frac{2c}{C}\frac{\log N}{N^2}.
\]
Here $0<C<D$. These are excess risks over a buyer who still
has to train. They are also excesses over the law-informed
sharing price.

\lead{Proof.}
For a fixed length $m$ let $e_m$ be the Bayes testing error.
In the sum of the smaller of the two path probabilities, factor
out their geometric mean. Under the symmetric walk $Q$ with
probabilities proportional to $(\sqrt{ab},\sqrt{ab},z)$ this yields
\[
 e_m=\tfrac12 e^{-m C}\E_Q e^{-|d|L/2},
 \qquad
 \tfrac12 e^{-m C-L\sqrt m/2}\le e_m\le\tfrac12 e^{-m C}.
\]
Use Jensen's inequality and $\E_Q d^2\le m$. Applying strict
Jensen to $\E_+\exp(-LJ/2)$ also gives $0<C<D/2$.
Taking $m=\lceil2\log N/C\rceil$ in the stopping cost proves
the fixed upper bound. At the optimum the first cost forces
$m=O(\log N)$, and $e_m=O((\log N)/N^2)$ by the second cost.
The lower testing bound forces $mC\ge(2-o(1))\log N$,
giving the matching constant.

\clearpage
\lead{An adaptive upper bound.}
Stop at the first $|d|L\ge H=2\log N$ or at
$\lfloor N/2\rfloor$, whichever occurs first. At a crossing
the posterior error is at most $N^{-2}$. In state $+$ the
log likelihood walk has mean increment $D$ and increments in
$[-L,L]$. For $k\ge2H/D$, the probability of no crossing by
$k$ is at most $\exp(-kD^2/(8L^2))$ by the bounded range
estimate on page~\pageref{pg:pilotconf}. The same bound holds
under $-$ by reflection. Hence reaching the cap without crossing
costs exponentially little, and summing the survival tails gives
$\E m^2=O((\log N)^2)$.

Since continuing to draw $t$ is decided before seeing that draw,
summing expected increments up to the bounded stop gives
$D\E_+m=\E_+(Ld_m)\le H+L$, where $d_m$ denotes the stopped
difference. Symmetry gives the same expected length in state $-$.
For $m\le N/2$,
\[
 \frac{m}{N(N-m)}\le\frac{m}{N^2}+\frac{2m^2}{N^3}.
\]
Together these estimates give the adaptive upper constant.

\lead{No stopping rule can improve the constant.}
Use the symmetric optimum of Theorem~\ref{th:stoppilot}.
Its two conditional error probabilities equal some
$e=O((\log N)/N^2)$. The stopped likelihood ratio is still
$\exp(Ld_m)$ since the rule is common to the two laws. Its mean
logarithm in state $+$ is $D\E_+m$. Pooling paths by their
terminal decision and applying the log-sum inequality gives
\[
 D\E_+m\ge (1-2e)\log((1-e)/e)\ge(2-o(1))\log N .
\]
Indeed pooling subtracts an average of nonnegative conditional
relative entropies. The first cost is at least $cm/N^2$,
which proves the lower bound.\proofdone

\clearpage
\topic{Unknown gaps}{When a nearly tied pair determines the worst case}
A fixed gap makes learning the axis inexpensive. If the gap
itself is unknown, the worst pair can change with the budget.
Write $\Phi$ for the standard normal distribution function and
$s^2=(1-r^2)/2$. Measure regret relative to the law-informed
buyer in each state and at each gap.

\result{th:localgap}{Theorem}{The sharp uniform regret over unknown gaps}
For $M=N-1$, the infimum over policies of the supremum over
$0<h\le1/4$ and both states satisfies
\[
 \lim_{N\to\infty}\sqrt N\, R_N^{\rm unif}
    = A s\,\max_{x\ge0}x\Phi(-x).
\]
One policy attaining this limit reserves $\lceil N^{3/4}\rceil$
fresh examples for training and uses the sign of the pilot
difference, breaking ties fairly. It need not know $h$.

\lead{Proof.}
Even a rule told $h$ and allowed all $N$ observations for
testing has average error at least $e_N$. A rotation amounts to
randomizing axes with probabilities $u_i^2$ for this loss.
Thus regret is at least $A h e_N$ in the worse state.
For any length $m/N\to1$ and sequence $\sqrt N h\to y<\infty$,
the sum in state $+$ has increment mean $h$, variance tending
to $s^2$ and bounded increments. The central limit theorem for
triangular arrays applies since the normalized centered increments
are uniformly $O(m^{-1/2})$. Ties vanish and $e_m\to\Phi(-y/s)$.
Use $m=N$ and take the supremum in $y$ for the lower bound.

For the stated policy the first cost is $O(N^{-3/4})$.
On the above sequences the scaled second term tends to
$A y\Phi(-y/s)$. If $\sqrt N h\to\infty$, then
$C\ge(\sqrt a-\sqrt b)^2\ge h^2/2$ and the fixed test upper
bound makes the scaled term vanish. Every sequence has a
subsequence of one of these types, proving the upper bound.\proofdone

\clearpage
\topic{Reading the constants}{What the optimizer would actually buy}
The worst-case constant is about $0.0243951$. To reproduce it,
solve $\Phi(-x)=x\Phi'(x)$, giving $x\simeq0.75179$. The
difference of the two sides decreases up to $\sqrt2$ and is
negative for $x\ge1$ by integrating the normal density against
$t/x$ on $[x,\infty)$. The maximizer is unique.

\begin{center}
\begin{tabular}{rrrccc}
\toprule
$N$ & $h$ & Fixed $m$ & Fixed regret & Adaptive regret & $\Gamma$\\
\midrule
16  & .20 & 11  & .0082050 & .0068287 & .0174195\\
64  & .20 & 46  & .0010355 & .0004725 & .0110304\\
256 & .20 &112  & .0000455 & .0000124 & .0105620\\
\midrule
16  & .02 &  0  & .0023535 & .0023535 & .0294660\\
64  & .02 & 20  & .0021735 & .0021277 & .0291559\\
256 & .02 &176  & .0016763 & .0016066 & .0286137\\
\bottomrule
\end{tabular}
\end{center}
\captionline{Two known gap sizes}{The last column uses adaptive
planning. Entries come from the recursion, without simulation.}

At $N=256$ and $h=.20$ adaptive planning cuts regret by about
$73\%$. Even eliminating regret entirely would leave almost all
the sharing cost. One direction still cannot serve both tasks
as well as two private ones. At $h=.02$ and $N=16$ even the first
pilot example costs too much.

\lead{A time bottleneck.}
If $M$ stays fixed while $N$ grows, the regret tends to
$A h e_M$ at any fixed gap. No rule can use more evidence than
the full $M$ draws. Using all of them attains the limit as the
variance penalty vanishes. A sample budget alone cannot describe
this constraint.

\partpage{A video pilot}{Can the schedule help a predictive video model?}\label{sec:pbpilot}
We tested a narrow intervention in the synthetic experiment of
P-C~\cite{videopb}. Its two-dimensional encoder compresses two
background features and three event products from four frames.
The features are supplied. A frozen forecast trained on 4,096
other clip pairs defines a label-free target for the first two
events. The full update combines agreement across views, a
Gaussian matching penalty inspired by LeJEPA~\cite{lejepa} and
a matrix constraint on prediction error. An omitted third event
checks what that constraint cannot protect.

\lead{Four ways to spend the first four batches.}
The baseline takes four ordinary P-C matrix updates. Each
alternative spends the first batch estimating the uncentered
second moment of the noisy code and its cross moment with the
forecast residual. Whiten the code by that second moment and
freeze the encoder, intercept and constraint prices. Use one
rank-one gradient step on the head weights per fresh batch
for the next three batches, with $\eta=1/2$ in the pilot basis.
\begin{itemize}
\item \textbf{Axis} allocates three integer steps to the empirical
eigenvectors by largest remaining predicted gain.
\item \textbf{Rotate} realizes the continuous exponents of
Theorem~\ref{th:finitecurve} for this empirical spectrum.
\item \textbf{Guard} scores those two lists, an equal-exponent
list and all three reversals. It minimizes the largest eigenvalue
of the expected residual matrix under resampling the pilot,
using Proposition~\ref{th:sgd}.
\end{itemize}
All arms then take 1,796 identical types of full updates. Each
uses 1,800 batches of 128 with matched clips and random streams.
The moment calculations add work. We match samples and batch
slots, not runtime. The score is exact for the frozen empirical
law only. Fresh training data need not obey that law.

\clearpage
\topic{Paired outcomes}{A small change that does not establish a training advantage}
Average encoder weights over the last 600 steps. Evaluate a
fresh optimal affine predictor with code noise of standard
deviation $0.25$. Let $H$ be the residual covariance for the
two protected, standardized future events. The main loss is
$\lambda_{\max}(H)$, the worst squared error of a unit linear
combination. Also record view disagreement $F$ and the P-C
Gaussian discrepancy $D_{\rm G}$ (4,096 angular points).
Lower values are better.

\begin{center}
\begin{tabular}{llrrrr}
\toprule
Start & Rule & Worst loss & Wins & $F$ & $D_{\rm G}$\\
\midrule
Uneven & Matrix & .797797 & -- & .087725 & .049922\\
 & Axis & .797698 & 3 & .087582 & .049220\\
 & Rotate & .797234 & 4 & .087928 & .048798\\
 & Guard & .797373 & 5 & .090240 & .049949\\
\midrule
Balanced & Matrix & .803457 & -- & .076721 & .042935\\
 & Axis & .803398 & 5 & .076718 & .042976\\
 & Rotate & .803387 & 6 & .076713 & .042977\\
 & Guard & .803385 & 5 & .076706 & .043018\\
\bottomrule
\end{tabular}
\end{center}
\captionline{Eight paired seeds per start}{Means over seeds
$211,231,\ldots,351$. Wins count strictly smaller worst loss
than Matrix on the same seed. The two starts reuse seeds.}

For the uneven start Rotate changes worst loss by $-0.000563$
on average (paired sample standard deviation $0.002532$).
One seed alone improves by $0.006587$, more than
the total improvement across all eight. Guard also increases
average disagreement there. Every arm leaves the omitted event
with mean error above $0.9997$. These trials support a feasible
implementation. They give no reliable evidence of better general
video representations. A follow-up should charge elapsed time
and evaluate held-out events across independent clips and seeds.

\partpage{Noisy readings}{When only a noisy summary can be stored}
Suppose a device keeps one number per option. Reports may be
adversarial within tolerance. A fixed quantizer may reveal more.

\result{th:noisychoice}{Theorem}{Exact regret from noisy scalar reports}
Fix known $k\ge2$, $h\ge1$, $0<c<1$, $\delta\ge0$ and $C=T_h(1/c)$.
Each option has positive spectrum in $[1-c,1+c]$. Given the design, an
energy cap $M_+\ge M$ and only reports $|\widehat Q_j-Q_h(S_j)|
\le\delta$, put
\[
 D(\delta)=\min\{M_+,\ (2M_++2C\delta)/(C+1)\}.
\]
Over these designs, targets and admissible reports, the sharp
regret is $D(\delta)$ for deterministic decisions and
$(1-1/k)D(\delta)$ in expectation for randomized decisions.
The lower bounds hold with known $M=M_+$ and one real output
in dimension $2k+1$.

\lead{Proof.}
Let $u=1-1/C$ and $v=1+1/C$. By~\eqref{eq:cheb}, $uF\le Q_h\le vF$.
Any two losses $F_-\le F_+$ consistent with one report satisfy
$v(F_+-F_-)\le(v-u)F_++2\delta\le2M_+/C+2\delta$.
Also $F_+-F_-\le M_+$, giving $D(\delta)$.
Apply the interval game in Theorem~\ref{th:many}.

Take $M=M_+>0$ and $L=M-D(\delta)$. For each $j$ we build
an option on the same space with orthonormal candidate targets
$e_1,\ldots,e_k$ before scaling. For $i\ne j$ give $e_i$ eigenvalue
$1-c$. In the remaining plane spanned by $e_j$ and an extra unit
vector $z$, give
$\sqrt{L/M}\,e_j+\sqrt{1-L/M}\,z$ eigenvalue $1-c\cos(\pi/h)$
and its orthogonal complement eigenvalue zero. Each specified
positive eigenpair $(x,\lambda)$ is implemented by two unit equation
normals $\sqrt{\lambda/2}\,x\pm\sqrt{1-\lambda/2}\,f$. Use an orthonormal
frame of $k$ extra directions $f$, perpendicular to all $e_i,z$, one per
pair and reused across options. Their sum of projections gives
$\lambda$ on $x$ and $2-\lambda$ on $f$, both in the required interval.

Target $\sqrt M e_i$ costs $M$ off option $i$ and $L$ there.
The polynomial weights are $u,v$ respectively, so the readings
are $uM,vL$. Their difference is $\min(uM,2\delta)$. Report the midpoint
for every option. The least probable option can be the cheap one,
proving sharpness. The zero-energy case is immediate.\proofdone

\partpage{Resource prices}{When can prices replace the budget constraints?}\label{sec:resourceprices}

A device that can store one bit cannot run a two-bit model on half
its calls. A service charged for total traffic might do just that.
These two interpretations of the same number give different optimal
errors. They can even rank the cost of sharing in opposite ways.

An action includes the entire training procedure, information
available to it and any randomness already permitted. Its outcome
is a cost vector $c\in\R_+^q$ and a task risk vector $x\in[0,1]^m$.
For example $c=(K,W,B,T,N)$ can charge separately for measurements,
channels, bits, updates and samples. A coordinate hard within a run
must record a guaranteed bound, not an expectation. Assume the
outcome set $A$ is compact and some action satisfies $c\le b$.
No convexity of the architecture or fitting algorithm is assumed.

\lead{Three rules for a purchase.}
Form the three sets
\[
 X=\{x:(c,x)\in A,\ c\le b\},\qquad
 H=\conv X,\qquad
 M=\{x:(c,x)\in\conv A,\ c\le b\}.
\]
These nested sets respectively allow one action, an independent
lottery over affordable actions, and a lottery affordable in
expectation. The draw precedes the task and the data. In $H$ and
$M$ we combine risks \emph{after} averaging over this draw. The
whole procedure, including any cost of switching, must be available
for the chosen interpretation. For a mixture of hard and mean
budgets, filter the hard coordinates first.

For any nonempty compact risk set $Y$, put
\[
 r_{Y,i}=\min_{y\in Y} y_i,\qquad
 E_Y(\rho)=\min_{y\in Y}\rho(y),\qquad
 \Gamma_Y(\rho)=E_Y(\rho)-\rho(r_Y).
\]
These are $E^*$ and $\Gamma$ at the chosen budget. Throughout,
$\rho$ is continuous and coordinatewise nondecreasing. We have
$r_H=r_X$, but $r_M$ can be strictly smaller.

\lead{A warning.}
With budget one let cost zero buy $(1,1)$ and cost two buy
$(0,1)$ or $(1,0)$. With equal weights the hard error is one,
the mean-budget error is $3/4$. Private risks drop from one to
$1/2$. Hence $\Gamma_X=0$ but $\Gamma_M=1/4$.
Conversely if only the two specialist actions are offered, both
at cost one, the maximum risk falls from one to $1/2$ by mixing,
while both private risks stay zero.

\clearpage
\topic{Two price vectors}{One price for each resource and each task}
Write $P=\{w\ge0:\sum_i w_i\le1\}$. For this result suppose $\rho$
is convex and 1-Lipschitz in sup norm on $\R^m$. Let
$\rho^*(w)=\sup_y(w^\top y-\rho(y))$. Put
\[
 L(w,p)=\min_{(c,x)\in A}\{w^\top x+p^\top(c-b)\},\qquad
 h_i(p)=L(e_i,p).
\]
Define $D(w,p)=L(w,p)-\sum_i w_i h_i(p)$. For $\sum_i w_i=1$
this is the nonnegative excess from choosing one action at fixed
prices. We do not claim this sign for subprobabilities.

\result{th:twoprices}{Theorem}{The joint and private price formulas}
For the mean budget, $r_{M,i}=\sup_{p\ge0}h_i(p)$ and
\[
\begin{aligned}
 E_M(\rho)&=\sup_{w\in P,\ p\ge0}\{L(w,p)-\rho^*(w)\},\\
 \Gamma_M(\rho)&=\sup_{w\in P,\ p\ge0}
 \big\{D(w,p)-\textstyle\sum_i w_i(r_{M,i}-h_i(p))\\
 &\hspace{40mm} -[\rho(r_M)+\rho^*(w)-w^\top r_M]\big\}.
\end{aligned}
\]
For $H$ replace $A$ by its affordable part and set $p=0$. A
linear objective gives the same value on $X$ and $H$.

\lead{Proof.}
For fixed $w$ consider the compact convex image of $\conv A$
under $(c,x)\mapsto(c-b,w^\top x)$, plus the nonnegative orthant.
It is closed. For any $a<\min_{x\in M}w^\top x$, the point $(0,a)$
lies outside. Strictly separate it below the image. All normal
components are nonnegative, and the last is positive by feasibility.
Normalizing it to one gives $p\ge0$ with $L(w,p)>a$, since linear
minima are unchanged by convexification. The reverse bound is
immediate on feasible mixtures. This proves the private formula too.

At a minimizer of $\rho$ on $M$ there is a supporting slope $w$
for which the same point minimizes $w^\top x$ on $M$, by convex
optimality with a continuous objective on the whole space. It
lies in $P$ by monotonicity and the Lipschitz bound. Fenchel
equality gives the first formula, and subtracting $\rho(r_M)$
gives the second. The two terms subtracted from $D$ are nonnegative. Thus
a large gap at one resource price need not survive separate
optimization of the private purchases.\proofdone

\clearpage
\stephead{How to recover a purchase}
For a price trial with finite $\rho^*(w)$ and any feasible
mixture with mean $(\bar c,\bar x)$ the difference between its
risk and the dual value separates exactly into
\[
\begin{aligned}
 &\rho(\bar x)+\rho^*(w)-w^\top\bar x\\
 &\quad +\E[w^\top x+p^\top(c-b)-L(w,p)]
                 +p^\top(b-\bar c).
\end{aligned}
\]
All three terms are nonnegative. They test the task weights, the
actions in the mixture and slack in the purchased resources.
For example, when $\rho=\max_i x_i$, an attaining $w$ uses only
tasks of maximum loss. Prices can fail to attain at a boundary:
take $b=0$ and $(c,x)=(t^2,1-t)$ for $0\le t\le1$. Every finite
price gives strictly less than one.

\result{th:shortbuy}{Proposition}{A small menu and a checkable interval}
An optimum in $M$ uses at most $m+q$ actions, and at most $q+1$
for a fixed weighted mean. For a finite rational menu and a
maximum of finitely many rational affine losses, one linear program
for the joint loss and one per private task suffice.

\lead{Proof.}
If $\conv A$ has dimension less than $m+q$, apply Carath\'eodory.
Otherwise choose an optimum on the boundary: from an interior
point move in direction $(0,-\ind)$ until reaching it. Risk cannot
increase. A supporting face of dimension at most $m+q-1$ contains
this point, and any representing mixture uses only the face.
For a weighted mean apply this argument after mapping $x$ to
its scalar score. In a finite menu use probabilities summing to
one, mean cost constraints, and a variable above every affine
function of the mean risk. Each positive probability specifies
a full procedure to run. For $X$ instead filter and scan the list.
Both computations count the menu explicitly.\proofdone

\lead{Incomplete optimization.}
A certified lower bound on $L$ gives a lower bound on $E_M$ at
any trial prices. A feasible mixture gives an upper bound. With
$E_M\in[l,u]$ and $\ell\le r_M\le v$, report
\[
       \max(0,l-\rho(v))\le\Gamma_M\le u-\rho(\ell).
\]
The chosen procedure has regret at most $u-l$ if it achieves $u$.
No finite certificate follows from a local minimum of $L$ alone.
A scalar fit with small uncertainty still requires the compatible
reports of Section~\ref{sec:joint} if the underlying menu is unknown.

\lead{A check on units.}
If a published width counts channels rather than dollars, price
that count directly or map it to measured cost before mixing.
Charging the average logarithm of a width is generally different
from charging the logarithm of its average. Likewise, averaging
the number of separate deployments is different from fitting
all the weights in one device.

\clearpage
\topic{One affordable action}{A nonlinear dual when a lottery cannot be deployed}
For vectors set $d(x,y)=\max(0,\max_i(x_i-y_i))$ and
$D_Y(y)=\min_{x\in Y}d(x,y)$. This is the smallest common increase
of the target losses $y$ that permits one feasible action. A
linear price sees only the convex hull. A joint tolerance query
keeps every loss of the same action inside one maximum.

\result{th:hardprice}{Theorem}{A dual with uniform accuracy for hard budgets}
Let $\rho$ be monotone and 1-Lipschitz in sup norm on the cube,
without assuming convexity. For a positive integer $n$ use the
grid $Q_n=\{0,1/n,\ldots,1\}^m$. Write $v(c)=\|(c-b)_+\|_\infty$,
and for $L\ge0$ define
\[
 D_L(y)=\min_{(c,x)\in A}\{d(x,y)+L v(c)\},\quad
 B_{n,L}=\min_{y\in Q_n}\{\rho(y)+D_L(y)\}-1/n.
\]
Then
\[
 \boxed{\quad E_X(\rho)=\sup_{n,L}B_{n,L},\qquad
 0\le E_X(\rho)-B_{n,L}\le 1/n+\Delta_L ,\quad}
\]
where $\Delta_L=\max_{(c,x)\in A}(D_X(x)-L v(c))_+\downarrow0$.
Also $r_{X,i}=\sup_{L\ge0}\min_A(x_i+L v(c))$.

\lead{Proof.}
Monotonicity gives $\rho(x)\le\rho(y)+d(x,y)$ by comparison
with the coordinatewise maximum. Rounding a minimizing $x\in X$
up on the grid costs at most $1/n$ and gives $D_L(y)=0$.
Conversely $D_X(y)\le D_X(x)+d(x,y)$ by the triangle inequality.
Minimize over $A$ to get $D_X(y)\le D_L(y)+\Delta_L$, which
proves the interval. If the remainder stays positive as $L$ grows,
a subsequence of maximizing outcomes has $v(c)\to0$ and converges
to an affordable outcome. Continuity of $D_X$ contradicts positivity.
The same argument applies to each private price.\proofdone

If the least positive violation in a finite menu is $a$, $L\ge1/a$
suffices for exact queries. More generally a repair guarantee
$D_X(x)\le C v(c)$ suffices at $L=C$. With no rate of repair the
convergence can be slow. The grid is exponential in $m$ and the
joint query can itself be hard.

\lead{Beyond a Lipschitz aggregate.}
For any continuous monotone $\rho$ on the cube, use a modulus
$\omega$ in sup norm. Replace $d(x,y)$ in the query by
$\omega(d(x,y))$ and subtract $\omega(1/n)$ in $B_{n,L}$. A
continuous modulus with $\omega(0)=0$ exists, for instance the
maximum oscillation over pairs at distance at most its argument.
For each fixed grid, compactness gives convergence of all penalized
queries to their constrained values as $L\to\infty$. Indeed any
minimizing subsequence has an affordable limit point, and every
affordable action is a competitor. Rounding up and comparing with
the coordinatewise maximum as above gives the same supremum
formula. This need not retain the earlier linear error rate.

\clearpage
\stephead{The exact size of a penalty}
Writing a single lower price for each resource can fail for a
hard cap. The penalty in Theorem~\ref{th:hardprice} is different.
It charges positive violations even when some other resource
goes unused. Its worst error can be computed without a grid.

\lead{A uniform price and its converse.}
For $L\ge0$ let $J_L(\rho)=\min_A\{\rho(x)+L v(c)\}$ and
$r_{L,i}=\min_A\{x_i+L v(c)\}$. Take all monotone 1-Lipschitz
aggregates with $\rho(0)=0$. Then
\[
 \boxed{\quad \max_\rho(E_X(\rho)-J_L(\rho))=\Delta_L,\qquad
              E_X(\rho)=\sup_{L\ge0}J_L(\rho).\quad}
\]
The first equality still holds with convex aggregates only.
Consequently the least penalty exact for this whole class is
\[
       \sup_{(c,x)\in A:\,v(c)>0}D_X(x)/v(c)
\]
with empty supremum taken as zero. An infinite answer means there
is no finite uniform penalty. Furthermore
\[
 \big|\Gamma_X(\rho)-[J_L(\rho)-\rho(r_L)]\big|\le\Delta_L .
\]

\lead{Proof.}
Compare any action to an affordable risk closest in the directed
distance. This gives $E_X(\rho)-\rho(x)\le D_X(x)$. Subtract the
penalty and maximize. For equality take a maximizing action
$(c_0,x_0)$ for $\Delta_L$ and use $\rho(z)=d(z,x_0)$. Its hard
value is $D_X(x_0)$ and its penalized value is at most $L v(c_0)$.
An affordable action contributes zero to the maximized difference,
so this also covers $\Delta_L=0$. The supremum identity follows
from Theorem~\ref{th:hardprice}. Applying the bound to coordinate
losses places both $E_X-J_L$ and $\rho(r_X)-\rho(r_L)$ in
$[0,\Delta_L]$. Subtraction proves the last inequality.\proofdone

\lead{A boundary check.}
For the actions $(t^2,1-t)$, $0\le t\le1$, and zero budget, the
only affordable loss is one. The worst penalty error is exactly
$\max_{0\le t\le1}(t-Lt^2)$, equal to $1/(4L)$ for $L\ge1/2$.
Even a convex loss witnesses the lack of a finite exact price.
Changing the charge to $t^p$ for $p>1$ makes the decay proportional
to $L^{-1/(p-1)}$ at large $L$. A usable stopping rule therefore
requires more information than compactness.

\clearpage
\topic{Measuring the gap}{Which comparisons survive a change of budget rule?}
Let $X,Y$ now be any nonempty compact sets of task losses. They
can describe different training algorithms, restrictions on sharing
or any two of the budget rules. Write
\[
 e(X,Y)=\max_{y\in Y}D_X(y),\quad g_X=D_X(r_X),\quad
 c=d(r_Y,r_X).
\]
The first quantity is the nonnegative part of the additive
epsilon indicator~\cite{epsindic}. The second is the distance
to the private ideal. The third measures a change of that ideal.
Use the class $\mathcal L$ of monotone 1-Lipschitz losses on
the cube with $\rho(0)=0$, in the sup norm.

\result{th:signedgap}{Theorem}{Exact worst changes in loss and in sharing cost}
\[
\begin{aligned}
 \max_{\rho\in\mathcal L}(E_X(\rho)-E_Y(\rho))&=e(X,Y),\\
 \max_{\rho\in\mathcal L}(\Gamma_X(\rho)-\Gamma_Y(\rho))
   &=\boxed{\min\{g_X,\ c+e(X,Y)\}} .
\end{aligned}
\]
Exchange the sets for the reverse direction. The same aggregate
is always used for both systems and both private baselines.

\lead{Proof.}
For $y$ minimizing $\rho$ on $Y$, choose $x\in X$ with
$d(x,y)=D_X(y)$. Then $\rho(x)-\rho(y)\le e(X,Y)$.
Conversely choose $y$ maximizing $D_X$ on $Y$. The aggregate
$d(\,\cdot\,,y)$ attains this bound. Also
$\rho(r_Y)-\rho(r_X)\le c$ and $\Gamma_X\le g_X$, by comparison
with an action closest to $r_X$. For equality use the same
maximizing $y$ and define
\[
          \rho(z)=\min\{d(z,r_X),\ c+d(z,y)\}.
\]
Both pieces are monotone and 1-Lipschitz, as is their minimum.
The value at zero and $r_X$ is zero. Since $r_Y\le y$,
the values at $r_Y$ and $y$ are both $c$, so $\Gamma_Y=0$.
Minimizing over $X$ yields exactly the claimed expression.\proofdone

When $X\subseteq Y$, the worst decrease of the sharing cost is
$\min\{g_X,e(X,Y)\}$. Its worst increase is
$\min\{g_Y,d(r_X,r_Y)\}$. Enlarging the menu can raise the price
only through a change in the private ideal. For $Y=\conv X$
the increase is zero and the greatest decrease is $e(X,Y)$,
since every $y\in Y$ dominates $r_X$.

\clearpage
\stephead{Convex losses and two task prices}
A common policy may improve one task and harm another. We now
allow any two compact menus, even when neither contains the other.
Let $\mathcal C$ be the convex members of $\mathcal L$, set
$u=r_X$, $v=r_Y$ and write $z_t=(1-t)u+t y$.

\result{th:segmentgap}{Theorem}{A priced segment between the two benchmarks}
For arbitrary nonempty compact $X,Y\subset[0,1]^m$,
\[
 \boxed{\displaystyle
 \max_{\rho\in\mathcal C}(\Gamma_X(\rho)-\Gamma_Y(\rho))
 =\max_{\substack{y\in Y,\ w\in P\\|\operatorname{supp}w|\le2}}
   \min_{\substack{x\in X\\0\le t\le1}}
    \{d(x,z_t)+w^\top(v-z_{1-t})\}.}
\]
One may take $w=0$ if $v\le u$, in particular if $X\subseteq Y$.
Only the auxiliary price at the private ideal needs two coordinates.
The loss itself may use every coordinate.

\lead{Proof.}
Extend $\rho$ to all of $\R^m$ by
$\min_{a\in[0,1]^m}\{\rho(a)+d(z,a)\}$. This convex function
agrees on the cube by the directed Lipschitz inequality. It remains
monotone and 1-Lipschitz. Choose a supporting slope $w$ at $v$,
necessarily in $P$, and minimize $\rho$ on $Y$ at $y$. For each
$x,t$, convexity and the supporting plane give
\[
\begin{aligned}
 \rho(x)-\rho(u)-\rho(y)+\rho(v)
 &\le d(x,z_t)+\rho(v)-t\rho(u)-(1-t)\rho(y)\\
 &\le d(x,z_t)+w^\top(v-z_{1-t}).
\end{aligned}
\]
For the reverse bound fix $y,w$ and take
\[
        F(z)=\min_{0\le t\le1}\{d(z,z_t)+w^\top z_t\}.
\]
It is convex by joint convexity before minimization, monotone
and 1-Lipschitz. Since $d(z,z_t)\ge w^\top(z-z_t)$, it dominates
$w^\top z$ and agrees at both endpoints $u,y$. Use $\rho=F-F(0)$.
Bounding $E_Y(F)$ by $F(y)$ and $F(v)$ below by $w^\top v$
gives the required reverse inequality after minimizing over $X$.

For fixed $y$ the price enters only through
$(w^\top(v-u),w^\top(v-y))$. These pairs form the convex hull
of zero and the $m$ coordinate pairs. The minimum is nondecreasing
in both entries. It has a maximizer on an edge or vertex, using
at most two generating points, also if the hull is a segment.
If $v\le u$ both entries are nonpositive and zero is best.
\proofdone

\clearpage
\stephead{Computing the sharp difference}
\lead{Two prices can be necessary.}
Measure losses in thirds. Before dividing all coordinates by
three, take
\[
        X=\{(0,1),(2,0)\},\quad Y=\{(2,3),(3,1)\}.
\]
Here $u=(0,0)$ and $v=(2,1)$. Write $w=(p,q)$. For $y=(3,1)$
the inner minimum in Theorem~\ref{th:segmentgap} is
\[
   \min\{1-p,\ p+2q/3\}.
\]
Indeed the two distances are $1-t$ and $(2-3t)_+$.
Adding $-p+(3p+q)t$ and testing $0,2/3,1$ gives the expression.
For $y=(2,3)$ take $x=(0,1)$ and $t=1/3$ to bound the
minimum by $2p/3-q\le2/3$. Under $p+q\le1$ the first expression
reaches $3/4$ at $(1/4,3/4)$. A single coordinate gives at most
$2/3$ and attains it. Returning to unit losses gives $1/4$
against $2/9$.

\lead{A finite algorithm.}
For each pair $x,y$ the distance is the maximum of $m+1$ affine
functions of $t$, including zero. Its breakpoints do not depend
on $w$. Test the endpoints and all pairwise crossings in $[0,1]$.
For each $y$, maximize a scalar bounded above by every resulting
affine function of $w$ over $P$. This is a linear program with
$m+1$ variables and at most
$|X|(2+\binom{m+1}{2})+m+1$ inequalities. Use the best of
$|Y|$ answers. Alternatively enumerate pairs of price generators
and maximize a lower envelope of lines on each edge, without
needing to find the hull. For rational data both procedures have
polynomial bit cost in the explicit lists.

\lead{Convexity can change the answer.}
For $X=\{(1,1/2),(1/2,1)\}$ and $Y=X\cup\{(0,1)\}$,
Theorem~\ref{th:signedgap} gives $1/2$. For the added point $y$
the unpriced segment is $(1/2-t/2,1/2+t/2)$. With $x=(1/2,1)$
the two excesses are $t/2$ and $(1-t)/2$. The other action costs
at least $1/2$. Thus the convex answer is $1/4$.

\lead{When ordinary prices suffice.}
Linear task prices recover $E_X$ for every convex member of
$\mathcal L$ precisely when $e(X,\conv X)=0$. Sufficiency follows
by domination and the formula for $H$. For necessity use
$d(\cdot,y)$ at a maximizer over $H$. For the mean budget the
same criterion is $e(X,M)=0$. Equality only of sharing costs
can require less, since private optima also change.

\clearpage
\topic{Joint allocation}{From compatible requests to a budget algorithm}
\label{sec:jointprice}
Let $a$ index finitely many complete plans, with resource vector
$c_a$. Plan $a$ observes a finite training message $u$ with law
$\pi_a$. For a menu of compatible task subsets $\mathcal F_a$
and known gains $g_{ai}(u)\in[0,1]$ define
\[
 P_a=\conv\{\ind_I:I\in\mathcal F_a\},\quad
 Y_a=\left\{\ind-\sum_u\pi_a(u)\,g_a(u)\odot z_u:z_u\in P_a\right\}.
\]
Here $\odot$ is coordinatewise multiplication. The plan is fixed
before the message, the common set can depend on it, and the
task index is revealed last. Include the empty set. Suppose every
risk of plan $a$ is dominated by a point of $Y_a$ up to $\delta$,
and conversely every point of $Y_a$ by one actual risk up to
$\epsilon$, uniformly in the plans. Domination means lower loss.
These hypotheses allow limits.

\result{th:pricedplan}{Theorem}{One calculation for all three purchasing rules}
For $E^*$ with the losses of Theorem~\ref{th:twoprices}, the
model with sets $Y_a$ gives a value $V$ satisfying
$V-\delta\le E^*\le V+\epsilon$. Its sharing cost is accurate
within $\delta+\epsilon$. For the mean budget evaluate the price
formula with
\[
 L(w,p)=w^\top\ind-\max_a\left\{
 \sum_u\pi_a(u)\max_{I\in\mathcal F_a}\sum_{i\in I}w_i g_{ai}(u)
                    -p^\top(c_a-b)\right\}.
\]
For a hard lottery filter affordable plans and use $p=0$.
For one plan take the best affordable plan \emph{after} solving
its own convex risk problem. In every case rerun the private
optimizations over the full allowed menu.

\lead{Proof.}
At given prices, minimization within $Y_a$ separates across messages
and a linear function reaches an extremum on a listed set. This
gives $L$. For one plan apply the hard lottery calculation within
each convex $Y_a$ before taking the minimum. Substituting risks
at unchanged cost in either direction preserves the applicable
lottery constraints. Monotonicity and the Lipschitz bound give
the error interval, including each private coordinate. The same
interval applies to the baseline difference, proving the claim
by subtraction.\proofdone

\clearpage
\stephead{An implementable finite optimization}
For a polyhedral aggregate, use masses $\theta_a$ on plans and
variables $t_{auI}\ge0$ with $\sum_I t_{auI}=\theta_a$ at
\emph{every} message. Constrain $\sum_a\theta_a=1$ and
$\sum_a\theta_a c_a\le b$. Minimize the aggregate by linear
epigraph inequalities at the vector
\[
        \ind-\sum_{a,u,I}\pi_a(u)t_{auI}
                      (g_a(u)\odot\ind_I).
\]
For a positive-mass plan use $t_{auI}/\theta_a$ at message $u$.
Filtering plans gives the hard lottery. Solving once per affordable
plan gives the deterministic purchase. The linear programs have
polynomial cost in the explicit rational tables. To generate a
missing column at task prices $w$ one must still maximize the
covered weight at the selected message. When the compatibility
sets are implicit this can be the expensive step.

\lead{How a common layout supplies the hypotheses.}
In the product-table model of~\cite{tg}, Theorem 10 and its
row-prefix construction, use a separate plan for each hardware
and training choice. The compatible sets fit one division of the
address bits. At a message, the gain is the probability of observing
the two required inputs times the scalar sign gain. For posterior
bias $h$ the latter is $h^2$ for real outputs and $(2h-1)_+$ for
integer outputs. The support bound supplies $\delta=O(d^{-\nu})$.
Assigning $l$ row bits to distinguish layouts supplies
$\epsilon=(m+1)2^{-l}$, $l\to\infty$, $l=o(\log d)$. This is a
deterministic implementation \emph{within} a plan, using widths
up to subpolynomial factors. It does not mix memory budgets or
training procedures. The comparison assumes finitely many types
and plans and inherits the geometric hypotheses of that model.
The theorem above also applies without this example.

\lead{Why the order of optimization matters.}
Suppose plan one can serve either task but not both, at cost
zero, and plan two can serve both at cost two. Take $b=1$,
full gains and maximum risk. Equal sharing within plan one gives
loss $1/2$ and each private risk is zero. A mean budget buys plan
two half the time and gives loss $1/4$. The prices $w=(1/2,1/2)$
and $p=1/4$ tie the two plans and certify that no further decrease
is possible. A hard cap forbids this improvement.

\partpage{Prior work}{Relation to prior work on interactions and decisions}\label{sec:workbounds}
\lead{Dividing a joint effect.}
The inclusion-exclusion formula and the average over orders
come from cooperative games~\cite{setgame}. Commonality
analysis partitions explained regression variance~\cite{commonality}.
Owen and Prieur~\cite{owen} study the allocation of explained
variance under dependent inputs. Proposition~\ref{th:account}
identifies the quantity to divide when each task can be fitted
again at every budget. Dividing the joint optimum already counts
sharing. Dividing the private baseline leaves sharing separate.

\lead{Computing contributions.}
Bell, Devanathan and Boyd~\cite{lsallocation} accelerate sampling
for least-squares attribution. Skibski et al.~\cite{myerson} compute
Shapley and Myerson values for graph-restricted games. Uribarri and Matakos
\cite{exactshapley} study the number of measurements needed when
interactions have bounded order. Here an interaction can involve
every constraint. Corollary~\ref{th:charges} uses the spectrum to
bound the effect of the terms we have not measured.

\lead{Subspaces, spectra and paths.}
Regression subset selection has spectral approximation guarantees
based on submodularity ratios~\cite{submodular}. We compare
with the best fit after imposing the constraints.
Theorem~\ref{th:walks} combines principal angles~\cite{angles}
with an expansion of the inverse matrix over walks~\cite{walksum}.
One example attains the bounds for every set of visited vertices
at once. Theorem~\ref{th:localfits} recovers entries of the target
Gram matrix by fitting short paths. It uses the relative directions
of the equation normals.

\lead{Approximation from moments.}
Moment bounds on matrix forms~\cite{quadmm}, decay of inverse
entries~\cite{demko}, and locality of spectral projectors
\cite{spectraldecay} explain why polynomials are useful here.
Wu and Yang~\cite{wuyang}, for example, use polynomial approximation
and matching moments to study the size of a distribution's support.
In Theorems~\ref{th:ambiguity} and~\ref{th:cheb}, the design is
fixed. Our two targets agree on the losses for all smaller
systems and on all short products of projections. We compute
the exact remaining difference even when one equation requires
two tasks to share a coefficient.

\lead{Making a decision.}
Prior work studies minimax regret for partially known utilities
\cite{elicit} and for randomized choices~\cite{regret}.
Corollary~\ref{th:robust} needs only one feasible table per option
to compute worst-case regret. In Theorem~\ref{th:purchase} a
reflection reverses the preferred option without changing the
measurements. Proposition~\ref{th:allocate} applies variable
elimination~\cite{bucket}. The degree of the polynomial limits
how many preceding variables we need to remember.

\lead{Selecting columns.}
Sestok~\cite{sestok} and Wei, Sestok and Oppenheim~\cite{wei}
exploit separated runs in banded quadratic selection. The exact
path comparison on page~\pageref{sec:buyexample} uses that structure.
The column selection rule after Theorem~\ref{th:physical} bounds
the loss from using a low-degree polynomial even in one large
connected component. For a nonlinear network, the cost of
justifying that approximation remains a separate issue.

\topic{Scope and provenance}{What is specific to the common design?}
Theorem~\ref{th:box} realizes one record across options, including mixed
refits. Two output columns suffice for the continuous box.
Theorem~\ref{th:dimension} concerns near attainment of all corners.
Only the two-option construction also fixes the private benchmark
and implements each option by removing one equation.

\lead{Which conclusion belongs to which paper?}
The arguments for results 1, 7 and 9 also appear in TG,
Section 13 (results 23--25). Theorem~\ref{th:localfits} shares
the shortest-path proof of T7, Proposition 3. We allow several
outputs with a positive definite Gram matrix. T7 allows dependent
columns for one output. Here Theorems~\ref{th:box}--\ref{th:prices}
realize the competing choices together and price the decision.
We include the single-option proofs for completeness.
\lead{Reproducibility.}
The accompanying scripts \texttt{allocation.py} and
\texttt{verify\_unified.py} reproduce the subset examples and
check finite instances of the earlier bounds.
\texttt{check\_menu.py} tests the common design by direct refits
and compares randomized decisions with finite linear programs.
\texttt{joint.py} solves the allocation problems and
\texttt{verify\_joint.py} checks them by separate calculations.
\texttt{training.py} and \texttt{verify\_training.py} cover the
finite-step models. These tests do not certify the general proofs. OpenAI Codex assisted
with mathematical development, writing, code and checks.

\topic{Transfers and purchases}{What the additional reports change}
Risk comparison by simulation is central to the comparison of
experiments, including feature learning~\cite{deficiency}.
Feasibility of lower expectations via linear inequalities is also
well established~\cite{natural}. Here the coordinates are task risks.
The weights probe different optima over a set of decisions, and
the sets themselves are linked by directed, capped transfers.
For one node the witness test is just finite lower-envelope
consistency. The new issue in Section~\ref{sec:joint} is how to
impose the promises along every path and still attain the common
and private endpoints jointly. The graph obstruction uses a
known colored path problem~\cite{colorpath}. The use of duality
to randomize against regret follows standard decision theory
\cite{regret}.

Multi-task training may choose a direction by negotiating among
objectives~\cite{bargain}. Our weights are fixed before optimization.
We compare the best single purchase to private purchases at the
same total allowance. The conditional price in~\eqref{eq:frontier}
depends on simultaneous attainability of risk sets, even if no
gradient algorithm is specified.

Section~\ref{sec:machine} uses the author's earlier block rounding,
Gaussian count construction, Walsh routing example, grid obstruction
and law resampling~\cite{taskone,tasktwo,taskthree,taskfour,taskfive}.
We have included their needed arguments. The additional step is
to charge the final bilinear maps against an arbitrary mixed sensor,
attain the two resource ceilings together for square widths, and
optimize over the same delivery plan. The two applications of
linearity are different. The first concerns a sensor on Gaussian
data. The second concerns probabilities of delivery conditional on
an independent context. A controller reading the Gaussian targets
would invalidate this factorization.

\topic{Training and spectra}{Which parts of the training argument are classical?}
The finite-state recursion is ordinary dynamic programming.
Comparisons of rewards and transition laws are standard in
reinforcement learning~\cite{simulate,tightmdp}. The common-mass
argument here concerns a terminal risk rather than a discounted
sum. We use the same uncertainty cell for both optimizations
in a difference of risks. Optimizing the learner's actions also
has a precedent in machine teaching~\cite{teaching}. Our
population experiment offers a directional moment update,
whereas examples for an actual learner must be realizable by its
data stream.

\lead{Spectral ingredients.}
The singular-value problem for products with prescribed spectra
is classical~\cite[Section~5]{hornsurvey}. The factors in
Lemma~\ref{th:logsteps} each have a single contracting direction.
A rotation at the end of a product does not change its singular
values. Orthogonal factors between successive diagonal contractions
can be moved to the end by conjugation. Thus the logarithmic
allocation has a direct connection to the multiplicative Horn
problem. Our proof gives the directions themselves by real
rank-one subtractions. Interlacing constructions and the
prescribed-length frame problem in the proof of
Theorem~\ref{th:orientation} are closely related to
\cite{eigensteps}. The least concentrated frame spectrum is a
special case of optimal completion by majorization~\cite{majorframe}.
We make no priority claim for those matrix
principles.

The scalar optimization after the spectrum has been characterized
is reverse water filling, familiar from Gaussian rate distortion
\cite{gaussrate}. In the training problem the available amount
comes from a determinant, and at most $\min(W,T)$ modes can
participate. The substantive question is whether the continuous
optimum is achieved by whole feasible steps and whether one such
schedule can serve the weighted tasks. Sections~\ref{sec:rotate}
and~\ref{sec:hybrid} answer this for a specified update and
exhibit a change of the optimal purchase. Quantizer design,
feedback during stochastic updates and general nonlinear training
are separate questions.

\topic{Learning the allocation}{What is specific to the finite-sample problem?}
\lead{Estimated directions.}
Reiß and Wahl~\cite{pcarisk} study excess reconstruction risk
for empirical principal components. We use the simpler uniform
trace bound because the rank, number of updates and sensor can
all change at once. The exact trace multiplier in
Theorem~\ref{th:pilot} accounts for partial contractions.
Its concentration estimate need not be rate optimal for a
particular covariance.

\lead{Stochastic updates.}
Least-squares moment propagation and the choice of batch size
have a substantial literature~\cite{minibatch,adaptbatch}.
The shift in Theorem~\ref{th:noisecurve} uses a known quadratic
term. The ordinary gradient calculation retains fourth moments
and the order of the directions. It would be incorrect to apply
that shift to every training algorithm. The video test uses the
moment calculation to rank six short lists.

\lead{Testing before training.}
The fixed and sequential testing exponents are classical
\cite{chernoff,wald,sequential}. Stopped likelihood comparisons
also underlie best-arm lower bounds~\cite{change}, and simple
regret under a prior is studied in~\cite{simplebayes}. Our
calculation identifies the cost induced by a smaller final
training batch. It is nonlinear in the pilot length, with
initial marginal cost asymptotic to $c/N^2$. This explains
the factor two in both logarithmic constants. The same
calculation recovers the price paid by sharing the head,
including the part that remains under perfect decisions.

\lead{Reproduction.}
\texttt{sampling.py} evaluates both decisions.
\texttt{verify\_sampling.py} checks them on independent finite
instances. The paired runs in \texttt{pb\_trial.log} are produced
by \texttt{pb\_trial.py} using the P-C modules. The archive includes the paired data. The pilot and \texttt{verify\_sampling.py} require separate P-C code and are not bundled.

\topic{Prices and comparisons}{What does a price certificate measure?}

\lead{Acknowledgment.}
I thank Muhammad Maaz for his essay~\cite{maaz} interpreting
Strassen duality through conic optimization. His account of dual
certificates prompted the question of when prices can replace
budget constraints. Here the prices act on task risks and resource
costs. We derive the formulas in Section~\ref{sec:resourceprices}
directly from the feasible choices under each budget rule.

\lead{Resource prices.}
A distribution over models can convexify a finite list of costs and
risks. Sparse mixtures also arise in classification with rate
constraints~\cite{cotter}. Other routes to strong duality exploit
structure of the underlying probability space, including nonatomicity
and decomposability~\cite{strong}. Theorem~\ref{th:twoprices} uses
ordinary finite-dimensional separation on attainable outcomes. It
allows no sample-dependent splicing of models. Its second equation
keeps the correction from optimizing each private budget separately.

\lead{One feasible run.}
The penalty in Theorem~\ref{th:hardprice} belongs to the tradition
of nonlinear Lagrangians~\cite{rockpen}. Compactness suffices here
because the penalty coefficient may diverge. The finite grid
quantifies the cost of approximating a monotone aggregate with
joint tolerance tests. It does not turn a difficult training problem
into a tractable linear program.

\lead{Moving benchmarks.}
The additive epsilon indicator~\cite{epsindic} measures a directed
loss in approximating a set. Maximum utility loss compares decisions
across preferences~\cite{morl}. Our first comparison in
Theorem~\ref{th:signedgap} is this familiar distance for monotone
Lipschitz utilities. The second comparison changes both the
attainable set and the private ideal under the same aggregate.
The segment in Theorem~\ref{th:segmentgap} accounts for the
further restriction to convex preferences. It can halve the
answer even on three points.

\lead{Reproduction.}
\texttt{prices.py} solves the explicit menu problems and the
corresponding price programs. \texttt{verify\_prices.py}
compares the two, enumerates small risk sets, and checks the
change in sharing cost by optimizing over values of the aggregate
at finitely many points. The checks concern the finite statements,
not asymptotic realization or training on a video corpus.

\partpage{Finite training decisions}{Which training run should we buy?}\label{sec:stopping}
Suppose two upgrades each leave a loss uncertain by a quarter.
If either could be best, a fair coin can cost an eighth. If
one simply continues the same training run for free, choose
the longer run and lose nothing to uncertainty. What matters
is which errors can move independently on the same target.

\lead{A finite menu.}
Keep the $k\ge2$ purchases that meet the hard budget.
Option $j$ supplies a known real feature matrix $A_j$, a positive
step size $\eta_j$, a horizon $T_j\ge1$ and an optional additive
charge $c_j$. Use a unit target $q$ and zero initial coefficients.
For full gradient descent on half the squared residual, put
$L_j=\eta_j A_j A_j^\top\preceq I$. The residual update is
$r\mapsto(I-L_j)r$, so the final squared error is
\[
 F_j=q^\top f_j(L_j)q,\qquad f_j(x)=(1-x)^{2T_j}.
\]
The record contains all individual products through length $h\ge1$
of the column outer products, evaluated quadratically at $q$,
including repetitions and cross-option words. It also contains
the squared residual after exact fitting on each set of at most
$h$ pooled columns. Column lengths are known and can vary.
The training operator uses these lengths even if the measurements
are made with unit normals. Zero columns may be discarded.
No signed target correlations are supplied.

\lead{Two endpoints.}
Write $C_j$ for all $(l,u)$ with $l\le u$ of the form
$(\int f_j\,d\mu,\int f_j\,d\nu)$, for probability measures
on $[0,1]$ with equal moments through degree $h$.
The spectral law of each $L_j$ at $q$ has masses given by the
squared norms of its eigenprojections applied to $q$.
Expanding the moments into measured words shows that any
two compatible losses in increasing order belong to $C_j$.
All sets $C_j$ are compact by taking the convex hull of
$(x,\ldots,x^h,f_j(x))$ and imposing equality of the first $h$
coordinates across two copies. At most $h+2$ atoms per law suffice.

Richt\'arik \cite{richtarik} motivates the finite horizon.
T7 \cite[Theorem~8]{tmsteps} matches two targets for continuous
scores. Here the scores come from training runs. We need one
record admitting all $2^k$ endpoint patterns. TG, Appendix J,
illustrates the two-option case after one step.
\lead{Two purchases or two checkpoints?}
At $h=1$ the following worst cases follow from the results below.
All losses are squared errors relative to a unit target.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Menu with no surcharge & Fixed decision & Randomized decision\\
\midrule
Two feature sets, one step each & $1/4$ & $1/8$\\
Three feature sets, one step each & $1/4$ & $1/6$\\
One feature set, one or two steps & $0$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
For a single step let $m$ be the mean of $1-x$ under the
spectral law. The loss ranges from $m^2$ to $m$ by Jensen's
inequality and the point and Bernoulli laws. The largest width
is $1/4$, at $m=1/2$.

\clearpage
\topic{A common record}{One hidden target, many possible winners}
\result{th:stepbox}{Theorem}{All corners for finite training}
Choose any $(l_j,u_j)\in C_j$ independently. In unrestricted finite
dimension there are fixed matrices and one pooled record admitting
every corner of $\prod_j[l_j,u_j]$ with a single real output.
The widths can all be maximal. If they are, the compatible
coordinate intervals have exactly these endpoints.

\lead{Proof.}
For one option form a diagonal contraction $L$ from both atomic
laws on disjoint coordinate sets. Their square-root mass vectors
$p_+,p_-$ are orthogonal unit targets yielding the two losses.
Put $e=(p_++p_-)/\sqrt2$, $z=(p_+-p_-)/\sqrt2$.
Then $z\perp\operatorname{span}\{e,Le,\ldots,L^he\}$.

We describe a factor $L=BB^\top$ in coordinates starting at $e$
and including $z$. Orthogonalize $e,Le,\ldots,L^he$ in that
order. If these vectors are independent, number the resulting
coordinates $0,\ldots,h$ and start the remaining basis with $z$.
By symmetry, for $i<h$ column $i$ of $L$ is supported on
$i-1,i,i+1$ within range. In positive semidefinite elimination
the first $h$ factor columns therefore touch only sites $i,i+1$.
A zero pivot has a zero remaining row by positivity and can be
skipped. Factor the remaining block on sites $h$ and beyond
arbitrarily. If the sequence stopped earlier, its span is
invariant and can be factored separately from its orthogonal
complement containing $z$. In either case no chain of $h$ or
fewer factor columns with overlapping supports joins $e$ to $z$.

Now reserve one coordinate for each vertex of the binary $k$-cube.
For option $j$ pair vertices differing in bit $j$, orient from
even to odd parity, and insert one such factor on each pair with
$e,z$ at its ends. Give each copy fresh interior coordinates.
Use the resulting columns divided by $\sqrt{\eta_j}$ as $A_j$.
Within each option the copies are disjoint, so $L_j\preceq I$.
To go between distinct vertices, even across options, requires
at least one full crossing. In any collection of at most $h$
columns every connected support component therefore contains at
most one vertex.

\clearpage
For $s\in\{0,1\}^k$ put $q_x=2^{-k/2}(-1)^{s\cdot x}$
at vertex $x$ and zero elsewhere. On each small component
changing $s$ can only reverse the target sign. This preserves
each refit by orthogonality of components. It preserves each
measured word since successive columns in a nonzero product
must overlap. In option $j$ each pair has relative sign
$(-1)^{s_j}$ and squared mass $2^{1-k}$. Summing over the pairs
gives $l_j$ for $s_j=0$ and $u_j$ otherwise. No coordinate can
extend beyond a maximum-width pair, by the necessary moment
condition.\proofdone

\topic{Exact regret}{Choosing under a hard budget and known charges}
\result{th:stepgame}{Theorem}{Sharp regret for fixed prices and horizons}
For a fixed charge vector $c$, define the matrix
\[
 B_{ij}=u_i+c_i-l_j-c_j\quad(i\ne j),\qquad B_{jj}=0 .
\]
The sharp worst expected regret over designs and records, with
the target chosen before the draw, is
\[
 \boxed{\quad \max_{(l_j,u_j)\in C_j\ \forall j}
          \ \min_{p\in\Delta_k}\max_j (p^\top B)_j .\quad}
\]
Restrict $p$ to vertices for deterministic regret. For equal
horizons $T$ and equal charges the two answers, randomized and
deterministic respectively, are
\[
 (1-1/k)D,\qquad D,\qquad
 D=2\min_{\deg P\le h}\max_{0\le x\le1}|(1-x)^{2T}-P(x)|.
\]

\lead{Proof.}
For an observed design enclose each coordinate by its smallest
and largest possible loss. They exist by compactness of the
compatible unit targets. Even the larger intervals obtained by
fixing only that option's measured moments have endpoints in
$C_j$. Solve the displayed inner game for these intervals.
To compete against $j$ the worst corner makes $j$ cheap and
every other option expensive, giving exactly column $j$
\cite{regret}. This proves the upper bound. For any maximizing
tuple, Theorem~\ref{th:stepbox} permits every such corner on
one record. Continuity of the finite game value gives attainment.

\clearpage
The largest width in $C_j$ is twice the uniform approximation
error for $f_j$ \cite{wuyang}. Indeed moment cancellation gives
the upper bound. At $h+2$ consecutive alternating extrema of
a best residual, the signed weights
$1/\prod_{r\ne i}(x_i-x_r)$ annihilate degree $h$ by interpolation.
Their positive and negative parts, normalized to unit mass, attain
the bound. The zero-error case needs no construction. For equal
horizons repeat a widest pair in every coordinate. The lower
bounds now follow by making the least likely option cheap.
For the upper bounds use Theorem~\ref{th:many}'s interval argument.
The smallest upper endpoint gives deterministic regret at most
$D$, and matching the adversary's distribution $p$ gives expected
regret at most $\sum_j Dp_j(1-p_j)$ in the dual game.\proofdone

\lead{Certified computation.}
Restrict the laws to $x=i/N$, $0\le i\le N$. This gives a lower
bound on the outer maximum. Replacing each atom $x$ by the law of
$\operatorname{Bin}(N,x)/N$ preserves moment matching since each
new moment is a polynomial of no higher degree. Each endpoint
moves by at most $\delta=\max_j 2T_j(2T_j-1)/(8N)$ by Taylor's
inequality and the variance bound $1/(4N)$. Sorting the two
endpoints preserves this tolerance. Hence the true value is at
most the grid answer plus $2\delta$ under either decision rule.
For rational prices, a threshold on the randomized grid answer is
a finite polynomial feasibility test. Use a column distribution
$r$ with $Br\ge v\ind$ for a candidate lower value $v$ by minimax.
For deterministic rules require some column in each row to reach
$v$. The outer maximization is not generally a linear program.

\lead{How many measurements?}
For equal horizons and charges, fixed $k\ge2$ and fixed regret
tolerance in $(0,1/8]$, the sharp order is $\Theta(\sqrt T)$.
For the upper bound expand $(1-x)^{2T}$ at $1-x=\cos\theta$
as the expectation of $\cos(S\theta)$ with $S$ a sum of $2T$
independent fair signs \cite{sachdeva}. Dropping $|S|>h$ costs
at most $2e^{-h^2/(4T)}$ by the exponential moment bound.
Conversely the tolerance requires $D\le1/4$. An approximant
within $1/8$ drops by at least $3/4-e^{-1}$ by $x=1/(2T)$.
Markov's inequality bounds its slope by $2h^2(9/8)$, forcing
$h^2>T/3$. There is no claim that reading all those entries or
solving the decision problem takes only $\sqrt T$ operations.

\clearpage
\topic{Stopping times}{Two budgets on exactly the same features}
\result{th:stepstop}{Corollary}{The price of stopping early}
Keep one $L$ and consider $1\le T<U$ steps. The longer run costs
an extra $c\ge0$. Put $g(x)=(1-x)^{2T}-(1-x)^{2U}$.
For a given record let $a,b$ be the extreme compatible values
of $q^\top g(L)q$. When $a<c<b$, sharp deterministic and
randomized regrets for that record are
\[
 \min(c-a,b-c),\qquad \frac{(c-a)(b-c)}{b-a}.
\]
Both vanish otherwise. Over all designs, records and surcharges
these two regrets have respective maxima
\[
 \frac12 D_h(g),\qquad \frac14 D_h(g),\qquad
 D_h(g)=2\min_{\deg P\le h}\norm{g-P}_{\infty,[0,1]} .
\]

\lead{Proof.}
If we continue with probability $p$, the adverse regrets at the
two ends are $p(c-a)$ and $(1-p)(b-c)$ when the price is inside.
Equalizing them gives the randomized value. Either pure choice
suffices outside. Both maxima over $c$ occur at the midpoint.
The moment argument of Theorem~\ref{th:stepgame} applies to the
single improvement function $g$. The one-pair factor construction
of Theorem~\ref{th:stepbox} realizes its extremal laws without
changing the operator between runs. The midpoint charge is
nonnegative since $g\ge0$.\proofdone

\lead{One extra step.}
When $U=T+1$, the improvement $x(1-x)^{2T}$ peaks at
$x=1/(2T+1)$, so $D_h(g)\le1/(2T+1)$ even without any
measurements. At zero surcharge, continuation always weakly
dominates. A square-root requirement for independent designs
would give a misleading prescription here.

\lead{Limits of the experiment.}
The lower construction lets different purchases use different
feature matrices. It does not establish the same regret for
nested features or changing network weights. The stopping rule
compares two complete runs before observing any new residual.
Sequential monitoring would supply additional data.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\label{sec:refs}
\markboth{References}{References}
\begingroup
\makeatletter
\renewcommand\section{\@ifstar{\@gobble}{\@gobble}}
\makeatother

\endgroup

\end{document}